\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cO}{\mathcal{O}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\codim}{codim}

\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\LG}{LG}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newtheorem{introtheorem}{Theorem}

\crefname{introtheorem}{Theorem}{Theorems}
\Crefname{introtheorem}{Theorem}{Theorems}

\begin{document}

\title[Zilber--Pink for non-complete curves in $\mathcal{A}_g$]{The Zilber--Pink conjecture\\ for non-complete curves in $\texorpdfstring{\boldsymbol{\mathcal{A}_g}}{A\_g}$}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{December 13, 2026}
\hypersetup{pdftitle={The Zilber–Pink conjecture for non-complete curves in A\_g},pdfauthor={Manvir Jaswal},pdfkeywords={Zilber–Pink conjecture, unlikely intersections, abelian varieties, degenerations, Galois orbits, point counting, Dirichlet L-functions}}

\begin{abstract}
Let $C\subset\mathcal{A}_g$, $g\ge3$, be a curve over $\overline{\mathbb{Q}}$ that lies in no proper special subvariety and is not complete. We show that only finitely many points of $C$ lie on proper special subvarieties. The proof combines a count of these points by Mumford--Tate discriminant, which bounds the degree of such a point by a power of the logarithm of its height, with the Galois orbits of torsion points near an end of $C$. It uses no input from $L$-functions except at points with real multiplication by a real quadratic or a totally real cubic field. At those points we use that the $L$-functions of the even Dirichlet characters of order two and three have no zeros in a half-plane $\operatorname{Re}s>\theta$ with $\theta<1$. This holds for $\theta=1/2$ by a Lean theorem of Alp\"oge with Claude and by a preprint of OpenAI.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}
\enlargethispage{2pt}

Let $\cA_g$ be the moduli space of principally polarized abelian varieties of dimension $g$ over $\Qbar$, and for $s\in\cA_g(\Qbar)$ let $A_s$ be the abelian variety that $s$ represents. The proper special subvarieties of $\cA_g$ parametrize abelian varieties with more Hodge classes than the general one, for instance non-simple ones or ones with extra endomorphisms, and for $g\ge3$ each has codimension at least two. A curve $C\subset\cA_g$ is Hodge-generic if it is geometrically irreducible and lies in no proper special subvariety. For $g\ge3$ a point of such a curve on a proper special subvariety is then an unlikely intersection. The conjecture of Zilber \cite{Zilber02}, Bombieri, Masser and Zannier \cite{BMZ99} and Pink \cite[Conj.~1.3]{Pink05} predicts that $C$ has only finitely many of them. When it does, we say that $C$ satisfies \emph{full Zilber--Pink}, as opposed to finiteness for one class of points.

Let $\cA_g^*$ be the Baily--Borel compactification of $\cA_g$, whose boundary is the union of the strata $\cA_{g-1},\dots,\cA_0$. We call $C$ complete if its Zariski closure in $\cA_g$ is proper over $\Qbar$, that is, if its closure $\overline{C}$ in $\cA_g^*$ does not meet the boundary, and non-complete otherwise. The points of the normalization of $\overline{C}$ that map to the boundary are the \emph{ends} of $C$. After a finite cover, the abelian varieties over $C$ extend to a semiabelian scheme near each end. Its fiber at the end is an extension of an abelian variety of dimension $g-r$ by a torus of dimension $r$, with $1\le r\le g$, and $r$ is the torus rank of the end. The end maps to the stratum $\cA_{g-r}$, so torus rank $g$ means that $\overline{C}$ meets $\cA_0$. \Cref{ex:pencil} is a Hodge-generic curve in $\cA_3$ all of whose ends, the images of $28$ points, have torus rank one.

\begin{introtheorem}\label{thm:A}
Let $g\ge3$, and let $C\subset\cA_g$ be a non-complete Hodge-generic curve over $\Qbar$. Then only finitely many points of $C$ lie on proper special subvarieties of $\cA_g$.
\end{introtheorem}

Alpöge has announced a proof of the Zilber--Pink conjecture for all mixed Shimura varieties, released as statements in Lean without proofs \cite{Alpoge26}. OpenAI has since posted a proof of an effective form of the conjecture \cite[Thm~1.1]{OpenAIZP}, which contains \cref{thm:A}; the proof here is by other means: a count of points by their Mumford--Tate discriminant, the Galois orbits of torsion points near an end and, for real multiplication, a zero-free half-plane. We deduce \cref{thm:A} from two ineffective theorems. The first uses no input from $L$-functions, and the second needs the half-plane.

\begin{introtheorem}\label{thm:main}
Let $g\ge3$, and let $C\subset\cA_g$ be a non-complete Hodge-generic curve over $\Qbar$. Then for all but finitely many points $s\in C(\Qbar)$ on proper special subvarieties of $\cA_g$, the abelian variety $A_s$ is simple, and $\End(A_s)\otimes\Q$ is either a real quadratic field, with $g$ even, or a totally real cubic field, with $g=3$. Moreover, only finitely many points of $C$ lie on proper special subvarieties in each of the following cases.
\begin{enumerate}
\item\label{thm:main-a} Some end of $C$ has torus rank at least two.
\item\label{thm:main-b} The dimension $g$ is odd and at least five.
\end{enumerate}
\end{introtheorem}

If $A_s$ is simple and $\End(A_s)\otimes\Q$ is as in the first assertion, we call $s$ a point with \emph{small real multiplication}. For $\theta<1$ let $H(\theta)$ be the statement that $L(s,\chi)\ne0$ for $\operatorname{Re}s>\theta$ for every primitive even Dirichlet character $\chi$ of exact order two or three.

\begin{introtheorem}\label{thm:C}
Let $g\ge3$, let $C\subset\cA_g$ be a non-complete Hodge-generic curve over $\Qbar$, and suppose that $H(\theta)$ holds for some $\theta<1$. Then only finitely many points $s\in C(\Qbar)$ have $\End(A_s)\otimes\Q$ a real quadratic or a totally real cubic field.
\end{introtheorem}

\Cref{thm:main,thm:C} give \cref{thm:A} under $H(\theta)$ for any $\theta<1$, and $H(1/2)$ holds by a Lean theorem of Alp\"oge with Claude \cite{AlpogeLean} and by a preprint of OpenAI \cite[Thm~1.1]{OpenAIERH} (\cref{sec:prime-lean}).

\subsection{The idea}\label{sec:intro-idea}

Let $s\in C(\Qbar)$ lie on a proper special subvariety, with degree $d$ over a field of definition $K$ of $C$ and height $h(s)$ (\cref{sec:intro-count}). Applied to the conjugates of $s$, \cref{thm:count} bounds $d$ by a power of $\log h(s)$, as polylogarithmic counts do in Schmidt's argument \cite{Schmidt19}, \cite[\S10.1]{Binyamini22}, \cite[Thm~1]{BSY23}; this is~\eqref{eq:degree}, with exponent $A$. It is then enough that $d$ grow faster than $(\log h(s))^A$, far less than the bound $h(s)\le c\,d^{\kappa}$ that the strategy of Pila and Zannier asks for. We get this lower bound from an end of $C$.

Near an end $P$ we compare torsion points of $A_s$ with roots of unity in the torus at $P$. A \emph{marking} of level $m$ is a point of exact order $m$ or, at an end of torus rank at least two, a pair of points that span an isotropic subgroup $(\Z/m)^2$. When $h(s)$ is large compared with a power of $m$, every marking of level $m$ is very close, at some place, to a unit multiple of a fixed marking of the torus of the same kind. At a finite place outside a fixed finite set this means that $A_s$ reduces to the fiber at $P$ and the marking reduces into its torus. At each of the $O(d)$ remaining places, the markings very close to these multiples form at most one class under Galois conjugation and units. So the markings that reduce into the torus nowhere fall into at most $Cd$ classes under Galois conjugation and units (\cref{prop:proximity}). For single points the classes are Galois orbits of cyclic subgroups, and this gives \cref{thm:orbits} when $A_s$ reduces nowhere to the fiber at an end of torus rank one.

We need more than $Cd$ such classes, and endomorphisms provide them. Where $A_s$ reduces to the fiber at $P$, the toric part of $T_\ell(A_s)$, for $\ell$ prime to the residue characteristic, is isotropic, stable under the endomorphisms, and contains every marking of level $\ell$ that reduces into the torus. An endomorphism therefore gives algebraic conditions on markings of level $\ell$, invariant under Galois conjugation and units, that these markings satisfy, and we call such a condition a \emph{test} at $\ell$ if some markings fail it. For instance, if $f$ is an endomorphism with $f\ne f^\dagger$ for the Rosati involution, the quadratic form $\psi(v,(f-f^\dagger)v)$, with $\psi$ the Weil pairing, vanishes on the toric part and gives a test at every large prime. A marking $y$ of level $m$ \emph{fails} at $\ell\mid m$ if $[m/\ell]y$ fails the test at $\ell$.

A test says nothing at a place above $\ell$, where a root of unity of order $\ell$ reduces to $1$. But a marking that fails at two primes cannot reduce into the torus anywhere, since a place has one residue characteristic. Choosing at which of $b$ primes a marking fails gives $2^b$ markings in distinct classes under Galois conjugation and units, and the $2^b-b-1$ of them that fail at least twice fall into at most $Cd$ classes, at an end of any torus rank (\cref{prop:frames}). With $b$ a large enough multiple of $\log\log h(s)$, the level, the product of the first $b$ allowed primes, stays below a power of $h(s)$, while $2^b-b-1$ exceeds $Cd$ once $h(s)$ is large.

So the points with a test at every large prime have bounded height and, by~\eqref{eq:degree}, bounded degree. Tests exist also when $A_s$ is not simple, from an idempotent at an end of torus rank one, and when $\End(A_s)=\Z$ but the Mumford--Tate group is smaller than $\GSp_{2g}$, from a quartic form given by its Lie algebra. At an end of torus rank at least two, $\psi(v_1,fv_2)$ gives a test on pairs for a suitable $f$ whenever $A_s$ has an endomorphism that is not a scalar (\cref{lem:tests}). What escapes, at an end of torus rank one, is real multiplication, where every endomorphism $f$ is fixed by the Rosati involution and $\psi(v,fv)$ vanishes identically. Our earlier result \cite[Cor.~1.6]{JasAg}, proved by the strategy of Pila and Zannier \cite[Thm~1.8]{JasAg}, removes the totally real fields of degree at least three when $g\ge4$, and this proves \cref{thm:main}.

Let $s$ have real multiplication by a field $F$. As we show after \cref{thm:orbits}, $A_s$ then reduces to the fiber at an end of torus rank one at no finite place outside a fixed set, so the orbit bound covers all its points of order $m$. The factor $d$ in that bound counts the conjugates of $s$ that may be very close to the end. For real multiplication only boundedly many are, at each place of the fixed set, by a count of the kind of \cref{thm:count-general} on discs of radius a negative power of the height (\cref{thm:disc}). For all but finitely many such $s$ the cyclic subgroups of $A_s$ of order $m\le h(s)^c$ thus fall into boundedly many Galois orbits. A prime $\ell$ with at least two places in $F$, that is, with $F\otimes\Q_\ell$ not a field, gives more orbits, as one factor of $F\otimes\Q_\ell$ cuts out a Galois-stable summand of $T_\ell(A_s)\otimes\Q_\ell$, and the cyclic subgroups of order $\ell^j$ fall into at least $j+1$ orbits. For a fixed large $j$, no prime $\ell\le h(s)^\eta$ can therefore have two places in $F$ (\cref{cor:one-place}).

It remains to find such a prime below a power of $\log h(s)$, with one Dirichlet character. When $F$ is real quadratic it is the quadratic character of $F$, and when $F$ is a cyclic cubic field of discriminant $D$ a cubic character of conductor $D^{1/2}$; the primes found then split completely. When $F$ is a non-Galois cubic field of discriminant $D$ it is the quadratic character of $\Q(\sqrt D)$, as a prime $\ell\nmid 2D$ inert in $\Q(\sqrt D)$ has a transposition as Frobenius and so exactly two places in $F$. Asking for two places rather than complete splitting matters in this case, where complete splitting would bring in the Artin $L$-function of the two-dimensional representation of $S_3$. Under $H(\theta)$ a sum over primes twisted by the character gives such a prime $\ell\le c_\varepsilon(\log 2D)^{1/(1-\theta)+\varepsilon}$ for every $\varepsilon>0$. As $D$ is at most a power of $h(s)$, this prime is far below $h(s)^\eta$ once $h(s)$ is large, and the contradiction proves \cref{thm:C}.

\subsection{Counting distinct points}\label{sec:intro-count}

The count behind the upper bound for the degree concerns a curve over a number field and the period map of an abelian scheme over it (\cref{sec:count}). Fix a constructible incidence between the Zariski closure of the period map and a projective space of parameters, whose fibers have codimension at least two. Then the number of points of the curve that meet a rational parameter of height at most $T$ is bounded by a power of $\log T$, neighborhoods of the punctures included. On a curve in $\cA_g$ the parameter is the Lie algebra of the Mumford--Tate group. For $s\in\cA_g(\Qbar)$ let $L_s=\Lie\MT(A_s)\cap\End(H_1(A_s,\Z))$, let $\Delta(s)=\lvert\disc(L_s,\Tr)\rvert$ be its Mumford--Tate discriminant \cite[(1.1)]{JasMT}, and let $\langle s\rangle$ be the smallest special subvariety containing $s$.

\begin{theorem}\label{thm:count}
Let $C\subset\cA_g$ be a Hodge-generic curve defined and geometrically irreducible over a number field. There are $c,A>0$ such that for every $T\ge1$,
\[
\#\{s\in C(\Qbar):\codim\langle s\rangle\ge2,\ \Delta(s)\le T\}\le c\,(1+\log T)^A.
\]
\end{theorem}

Let $K$ be a number field over which $C$ is defined and geometrically irreducible, and $h$ the absolute logarithmic height of a projective embedding of $\overline{C}$ defined over $K$, a Weil height attached to an ample line bundle, with $h\ge0$ and $h(\sigma(s))=h(s)$ for $\sigma\in\Gal(\Qbar/K)$. We bound the Mumford--Tate discriminant of a point polynomially in its degree and its Faltings height \cite[Thm~1.1]{JasMT} (as do Baldi, Binyamini, Daw and Urbanik for integral Hodge tensors \cite[Thm~1.5]{BBDU26}). Applied to the conjugates of a point with this bound, \cref{thm:count} gives (\cref{sec:count-degree})
\begin{equation}\label{eq:degree}
[K(s):K]\le c\,\bigl(1+\log(2+h(s))\bigr)^A\qquad\text{for every }s\in C(\Qbar)\text{ with }\codim\langle s\rangle\ge2,
\end{equation}
with $c$ depending on $C$, $K$ and $h$. \Cref{thm:count} replaces the bound $c\,T^{\varepsilon}$ of \cite[Thm~1.2]{JasMT}, a count of the kind Urbanik proved for atypical special points \cite[Thm~1.10]{Urbanik25b}, by a power of $\log T$.

For $Y\subseteq\R^n$ definable in a sharply o-minimal structure with sharp derivatives and $0\le k<n-\dim Y$, Binyamini, Hirata-Kohno, Kawashima and Salant bound by a polynomial in $1+\log T$ the number of points of $Y$ outside $Y^{\mathrm{alg}(k)}$ that lie on $k$-dimensional varieties over $\Q$ of bounded degree and logarithmic height at most $\log T$ \cite[Thm~2]{BHKS26}. Binyamini and Novikov conjecture that the structure generated by $Q$-functions, which contains the period integrals, is sharply o-minimal \cite[Conj.~33]{BN23}. On a fixed compact chart the zero bound we need is Binyamini's \cite[Thms~1 and~6]{Binyamini19}, whose proof we adapt, and at nonsingular centers we give a different proof of the multiplicity bound of Bertrand and Beukers \cite[Thm~1]{BB85}. Near a puncture, we adapt the discs, annuli and dominant terms of Binyamini and Masser \cite[\S4]{BM21}, Binyamini and Novikov \cite[Lemmas~17 and~18]{BN19} and Binyamini, Schmidt and Yafaev \cite[Lemma~11 and~(23)]{BSY23}. The points we count may come arbitrarily close to a puncture, and to keep the rate there we follow them on discs centered at algebraic points that move towards it, with zero bounds polynomial in the height of the center.

\subsection{Galois orbits at an end of torus rank one}\label{sec:intro-orbits}

Let $k$ be a number field and $X$ a smooth projective geometrically irreducible curve over $k$. Let $\cA\to X$ be a semiabelian scheme whose restriction to a dense open subset $X^\circ\subseteq X$ is a principally polarized abelian scheme of relative dimension $g$, and suppose that the image $C$ of the moduli map $X^\circ\to\cA_g$ is a Hodge-generic curve. At $P\in X(\Qbar)$ outside $X^\circ$ the fiber $\cA_P$ is an extension of an abelian variety by a torus, whose dimension is the torus rank of $\cA_P$. Fix a proper model of $X$ over the ring of integers of $k$. For $P\in X(k)$, a point $t\in X^\circ(\Qbar)$ reduces to $P$ at a finite place $w$ of $k(t)$ if $t$ and $P$ have the same image in the fiber of the model at $w$.

\begin{theorem}\label{thm:orbits}
Let $g\ge1$, let $X$ and $\cA$ be as above, let $P\in X(k)$ be a point at which $\cA_P$ has torus rank one, and let $h$ be a Weil height on $X$ attached to an ample line bundle. There are a finite set $S$ of places of $k$, a positive integer $m_0$ and $c,C>0$ with the following property. Let $t\in X^\circ(\Qbar)$ with $h(t)\ge C$ reduce to $P$ at no finite place of $k(t)$ above a place outside $S$, put $d=[k(t):\Q]$, and let $L\supseteq k(t)$ be the field of definition of the endomorphisms of $\cA_t$. Then for every $m\le h(t)^c$ prime to $m_0$, the cyclic subgroups of order $m$ of $\cA_t$ fall into at most $Cd$ orbits under $\Gal(\Qbar/L)$.
\end{theorem}

Equivalently, on the curve that parametrizes the fibers of $\cA$ with a marked cyclic subgroup of order $m$, the points over $t$ fall into at most $Cd$ Galois orbits over $L$. The hypothesis on reduction holds whenever $\End(\cA_t)\otimes\Q$ contains a field other than $\Q$. If $t$ reduced to $P$ at a place outside $S$, the pullback along $t$ of the group scheme extending $\cA$ near $P$ (\cref{sec:orbits-proof}) would be a smooth model of $\cA_t$ whose closed fiber is an extension of an abelian variety by a torus of rank one. It would then be the identity component of the Néron model of $\cA_t$, also over every finite extension \cite[Prop.~3.2, Cor.~3.3]{SGA7IX}. Every endomorphism of $\cA_t$ would then act on the character group of that torus, and a field other than $\Q$ has no unital map to $\Q$, as in André's argument \cite{Andre89} and \cite[Lemma~5.1]{Papas24}.

\subsection{Earlier results}\label{sec:intro-print}

On curves whose closure meets $\cA_0$, André's $G$-function method gives height bounds \cite{Andre89}. For Hodge-generic curves over $\Qbar$ in $\cA_g$, $g\ge3$, through $\cA_0$, Daw and Orr proved the PEL type large Galois orbits conjecture for the points with unlikely endomorphisms. They deduced finiteness of the simple points whose endomorphism algebra is a totally real field other than $\Q$ or a quaternion algebra of type~II \cite[Thm~1.1, Cor.~1.3]{DO-LGO}, and Bhatta extended it to all simple points with $\End(A_s)\ne\Z$ \cite[Cor.~1.6]{Bhatta25}. Papas proved that for odd $g$ such curves in the Torelli locus have only finitely many points with non-simple Jacobian \cite[Thm~1.1]{Papas23}. From the height bound of Daw and Orr \cite[Thm~6.5]{DO-LGO}, we showed that every Hodge-generic curve over $\Qbar$ through $\cA_0$ has only finitely many points with $\End(A_s)\ne\Z$, for every $g\ge3$ \cite[Cor.~1.5]{JasMT}. This gives full Zilber--Pink on these curves when $g$ is odd, since then an abelian variety with endomorphism ring $\Z$ has Mumford--Tate group $\GSp_{2g}$, by Tankeev for prime $g$ \cite{Tankeev83} and by Ribet in general \cite{Ribet83} (see \cite[(2.15)(i), (2.16)]{Moonen99}). By Pink's theorem it does so also for every $g\ge3$ such that $2g$ is neither a $j$-th power nor $\binom{2j}{j}$ for an odd $j>1$ \cite[Thm~5.14]{Pink98}, which leaves out a sparse set of $g$ beginning $4,10,16,32$. A curve through $\cA_0$ has an end of torus rank $g$, so \cref{thm:main}\labelcref{thm:main-a} contains these finiteness results.

Papas calls a point strongly exceptional when, roughly, its endomorphism algebra is large for the torus rank of an end and, at every finite place, does not embed in the endomorphism algebra of the reduction of the fiber at the end \cite[Defs~4.4 and~7.1]{Papas24}. At ends of torus rank at least two he proved finiteness of the strongly exceptional simple points of Albert types~I and~II \cite[Thm~1.4]{Papas24}, and \cite[Cor.~1.3]{JasMT} with his height bound \cite[Thm~1.2]{Papas24} gives all strongly exceptional points \cite[\S1.3]{JasMT}. Urbanik proved finiteness of the points with an isogeny factor with complex multiplication on Hodge-generic curves in the moduli space of curves of genus $g\ge2$ whose closure meets the locus of stable curves with smooth components and $\delta-\ell\ge1$, where $\delta$ is the number of nodes and $\ell$ the number of components \cite[Thm~1.1]{Urbanik25}. He proved it also for degenerating Hodge-generic families of abelian varieties of dimension $g\ge3$ over a complex curve under a condition on vanishing cycles \cite[Thm~1.3]{Urbanik25}. In the first case the Jacobians degenerate to torus rank $\delta-\ell+1\ge2$, so for $g\ge3$ and curves over $\Qbar$ it is contained in \cref{thm:main}\labelcref{thm:main-a}. In $\cA_3$, Daw and Papas proved finiteness of the points isogenous to the cube of an elliptic curve on Hodge-generic curves through a point isogenous to a product of three suitable elliptic curves, assuming the Lang--Trotter conjecture for pairs \cite[Thm~1.1]{DawPapas26}. Their theorem covers complete curves as well; on a non-complete curve these points are not simple, and \cref{thm:main} gives their finiteness.

In a companion paper \cite{P51} we prove, by a height bound, that if a Hodge-generic curve $C\subset\cA_g$, $g\ge3$, is traced by a semistable family over a curve over a number field with a fiber of torus rank one, and the first step of the Harder--Narasimhan filtration of the Hodge bundle of the family is a sum of copies of one line bundle, as it always is over $\PP^1$, then all but finitely many points of $C$ have endomorphism ring $\Z$ \cite[Thm~1.1(a)]{P51}. For such curves this gives full Zilber--Pink when $g$ is odd, and when $g$ is even and outside that sparse set \cite[Cor.~1.2]{P51}. \Cref{sec:close} uses its integral models and period bounds at a fiber of torus rank one \cite[\S2]{P51}.

Two kinds of results hold on complete curves too. For Hodge-generic curves in $\cA_g$, $g\ge3$, that cannot be defined over $\Qbar$, full Zilber--Pink is known, by Barroero and Dill \cite[Thm~1.1]{BD26} and by Klingler and Tayou \cite[Cor.~1.7]{KT25}. On every Hodge-generic curve over $\Qbar$, finiteness is known for the special points, by Tsimerman's proof of the André--Oort conjecture for $\cA_g$ \cite[Thm~5.2]{Tsimerman18}, for the points of one isogeny class \cite[Thm~1.2]{Orr15} and of one hybrid orbit \cite[Thm~1.4]{RY26}, and for the points of each endomorphism type outside an explicit list \cite[Thms~1.2 and~1.3]{JasAg}.

\subsection{Outline}\label{sec:intro-outline}

\Cref{sec:setting} sets up ends and torus rank and shows that the moduli map does not extend at a fiber of positive torus rank. \Cref{sec:count} proves \cref{thm:count} and~\eqref{eq:degree}. \Cref{sec:orbits} proves the orbit bound at an end of any torus rank, \cref{prop:proximity}, and \cref{thm:orbits}, and \cref{sec:tests} gives the four tests. \Cref{sec:albert} shows that proper special subvarieties have codimension at least two and that all but finitely many of the simple points with real multiplication have small real multiplication, and \cref{sec:proof} proves \cref{thm:main}. \Cref{sec:close} bounds the number of conjugates of a point with real multiplication that are very close to an end of torus rank one, by the method of \cref{sec:count} on discs of small power radius, and with \cref{prop:proximity} bounds its Galois orbits. At a finite place it uses Madapusi Pera's log Dieudonné crystal \cite{MP19}, whose normalization \cref{app:crystal} fixes, with the analytic uniformization it needs. \Cref{sec:prime} finds, under $H(\theta)$, a prime with at least two places in the field of real multiplication, and proves \cref{thm:C} and \cref{thm:A}.

\section{Ends, torus rank and non-completeness}\label{sec:setting}

In this section a curve in $\cA_g$ is an irreducible locally closed subvariety $C$ of dimension one over $\Qbar$, not necessarily Hodge-generic. As in \cref{sec:intro}, $\overline{C}$ is its closure in $\cA_g^*$, and we write $\nu\colon\widetilde{C}\to\overline{C}$ for its normalization, a smooth projective curve; the ends of $C$ are the points of $\widetilde{C}$ over the boundary. The closure of $C$ in $\cA_g$ is $\overline{C}\cap\cA_g$, so $C$ is complete exactly when it has no ends, and it can be closed in $\cA_g$ and still non-complete. Let $\cA_{g,3}$ be the fine moduli scheme over $\Qbar$ of principally polarized abelian varieties of dimension $g$ with a symplectic level-$3$ structure, for a fixed primitive cube root of unity. The map $\cA_{g,3}\to\cA_g$ that forgets the level structure is finite.

\subsection{Families tracing a curve}\label{sec:setting-families}

Let $k$, $X$, $X^\circ$ and $\cA$ be as in \cref{sec:intro-orbits}, except that the image of the moduli map need not be Hodge-generic. We say that $(X,\cA)$ traces $C$ if the image of $X^\circ(\Qbar)$ under the moduli map is Zariski dense in $C^\circ=\overline{C}\cap\cA_g$; it then contains all but finitely many points of $C$. The moduli map, followed by the inclusion $C^\circ\subset\overline{C}$, is a dominant rational map from the smooth projective curve $X_{\Qbar}$ to $\overline{C}$. It lifts to $\widetilde{C}$ and extends to a finite surjective morphism $\varphi\colon X_{\Qbar}\to\widetilde{C}$, and $\nu\circ\varphi$ agrees with the moduli map on $X^\circ_{\Qbar}$, which takes values in $\cA_g$, so no point of $X^\circ$ maps to an end.

Fix a smooth arithmetic toroidal compactification $\cA_g^{\mathrm{tor}}$ of the moduli stack of principally polarized abelian varieties of dimension $g$, with its universal semi-abelian scheme \cite[Ch.~IV, Thm~5.7(1), (3)]{FaltingsChai}, and let $\bar\pi\colon\cA_g^{\mathrm{tor}}\to\cA_g^*$ be the morphism of \cite[Ch.~V, Thm~2.3(1)]{FaltingsChai}, after base change from $\Z$ to $\Qbar$; over $\C$, its target is the Baily--Borel compactification \cite[Ch.~V, Rem.~2.4(ii)]{FaltingsChai}. Let $(X,\cA)$ trace $C$. By \cite[Ch.~IV, Thm~5.7(5)]{FaltingsChai}, whose condition on cones is automatic over the completed local rings at closed points of the curve $X_{\Qbar}$, which are complete discrete valuation rings with residue field $\Qbar$ \cite[Ch.~IV, Prop.~5.1 and Rem.~5.3]{FaltingsChai}, the semiabelian scheme $\cA$ over $X_{\Qbar}$, with the principal polarization of its generic fiber, is the pull-back of the universal one along a morphism $f\colon X_{\Qbar}\to\cA_g^{\mathrm{tor}}$. On $X^\circ_{\Qbar}$ both $\bar\pi\circ f$ \cite[Ch.~V, Thm~2.3(6)]{FaltingsChai} and $\nu\circ\varphi$ are the moduli map, so $\bar\pi\circ f=\nu\circ\varphi$, as $\cA_g^*$ is separated and $X_{\Qbar}$ is reduced. Hence, by \cite[Ch.~V, Thm~2.3(3)--(5)]{FaltingsChai} (see also \cite[Lemma~7.1]{Papas24}), for every $P\in X(\Qbar)$,
\begin{equation}\label{eq:stratum}
\begin{gathered}
\nu(\varphi(P))\ \text{lies in the stratum}\ \cA_{g-r},\ \text{where $r$ is the torus rank of}\ \cA_P,\\
\text{and classifies the abelian part of}\ \cA_P.
\end{gathered}
\end{equation}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:rank-welldef}
Let $(X,\cA)$ and $(X',\cA')$ trace $C$, with morphisms $\varphi$ and $\varphi'$ to $\widetilde{C}$, and let $P\in X(\Qbar)$ and $P'\in X'(\Qbar)$ satisfy $\varphi(P)=\varphi'(P')$. Then $\cA_P$ and $\cA'_{P'}$ have the same torus rank.
\end{lemma}

\begin{proof}
By~\eqref{eq:stratum}, applied to both families, the point $\nu(\varphi(P))=\nu(\varphi'(P'))$ lies in $\cA_{g-r}$ and in $\cA_{g-r'}$, where $r$ and $r'$ are the torus ranks of $\cA_P$ and $\cA'_{P'}$. The strata are disjoint, so $r=r'$.
\end{proof}

\begin{proposition}\label{prop:families}
Let $C\subset\cA_g$ be a curve, and $C^\circ=\overline{C}\cap\cA_g$ its closure in $\cA_g$. There are $k$, $X$, $X^\circ$ and $\cA$ as above, without requiring Hodge genericity, such that $(X,\cA)$ traces $C$, the image of $X^\circ(\Qbar)$ under the moduli map is $C^\circ$, every point of $X\setminus X^\circ$ lies in $X(k)$, and $X^\circ_{\Qbar}=(\nu\circ\varphi)^{-1}(C^\circ)$. In particular every end of $C$ is $\varphi(P)$ for some $P\in X(k)\setminus X^\circ$, and every such $\varphi(P)$ is an end.
\end{proposition}

\begin{proof}
Let $C_3$ be an irreducible component of the preimage of $C^\circ$ in $\cA_{g,3}$ that maps onto $C^\circ$; the map $C_3\to C^\circ$ is finite. Everything here is defined over a number field $k$, over which $C_3$ is geometrically irreducible. Let $Y$ be the smooth projective curve over $k$ with function field $k(C_3)$, and $Y^\circ\subseteq Y$ the normalization of $C_3$, an open subset. The morphism $Y^\circ_{\Qbar}\to C^\circ$ is finite, hence proper. So if a point $y\in Y_{\Qbar}$ outside $Y^\circ$ mapped into $C^\circ$, then $Y^\circ_{\Qbar}$ would be proper over $C^\circ$, hence closed in $Y^\circ_{\Qbar}\cup\{y\}$, though it is dense there. Thus $Y^\circ_{\Qbar}$ is the preimage of $C^\circ$ in $Y_{\Qbar}$. Pulling back the universal abelian scheme over $\cA_{g,3}$ gives a principally polarized abelian scheme $\mathcal{B}$ over $Y^\circ$. By the semistable reduction theorem \cite[Thm~3.6]{SGA7IX} there is a finite Galois extension $K'$ of $k(Y)$ such that $\mathcal{B}_{K'}$ has semistable reduction on the normalization $X$ of $Y$ in $K'$. That is, the identity component $\cA$ of the Néron model of $\mathcal{B}_{K'}$ over $X$ is a semiabelian scheme \cite[Prop.~3.2, Def.~3.4]{SGA7IX}. Over the preimage $X^\circ$ of $Y^\circ$, the pullback of $\mathcal{B}$ is an abelian scheme prolonging $\mathcal{B}_{K'}$, so it is the restriction of $\cA$ by \cite[Prop.~3.2]{SGA7IX}, and $\cA$ is a principally polarized abelian scheme over $X^\circ$. The curve $X$ is regular and projective over $k$, and geometrically irreducible over its field of constants $H^0(X,\cO_X)$. We regard $X$ over this field, embedded in $\Qbar$ over $k$, and then over a finite extension over which the finitely many points of $X\setminus X^\circ$ are rational, and call it $k$ again. The moduli map of $(X,\cA)$ is the composite $X^\circ\to Y^\circ\to C_3\to C^\circ$, which is surjective, and $X^\circ_{\Qbar}$ is the preimage of $Y^\circ_{\Qbar}$, hence of $C^\circ$. The last assertion follows, as $\varphi$ is surjective and $C^\circ=\overline{C}\cap\cA_g$.
\end{proof}

By \cref{prop:families} every end $Q$ of $C$ is $\varphi(P)$ for a family $(X,\cA)$ tracing $C$ and a point $P$, and by \cref{lem:rank-welldef} the torus rank of $\cA_P$ depends only on $Q$. It is the torus rank of $Q$.

\needspace{6\baselineskip}
\subsection{Points of positive torus rank}\label{sec:setting-nonext}

\begin{proposition}\label{prop:nonext}
Let $(X,\cA)$ trace $C$, and let $P\in X(\Qbar)$ be a point at which $\cA_P$ has torus rank $r\ge1$. Then the moduli map does not extend to a morphism $X^\circ_{\Qbar}\cup\{P\}\to\cA_g$. So $\varphi(P)$ is an end of $C$, of torus rank $r$, and $C$ is non-complete.
\end{proposition}

\begin{proof}
By~\eqref{eq:stratum}, $\nu(\varphi(P))$ lies in the stratum $\cA_{g-r}$ with $r\ge1$, hence not in $\cA_g$. So $\varphi(P)$ is an end, of torus rank $r$ by definition, and $C$ is non-complete. A morphism $\mu\colon X^\circ_{\Qbar}\cup\{P\}\to\cA_g$ extending the moduli map, followed by the inclusion of $\cA_g$ in $\cA_g^*$, would agree with $\nu\circ\varphi$ on $X^\circ_{\Qbar}$, hence at $P$, as $\cA_g^*$ is separated, and $\nu(\varphi(P))=\mu(P)$ would lie in $\cA_g$. So the moduli map does not extend.
\end{proof}

\begin{example}\label{ex:pencil}
Let $X=\PP^1$ over $\Q$, with coordinates $(s:t)$. By \cite[Prop.~9.6]{P51} there are $f_0,f_1,f_2\in\Z[x]$ of degree eight such that the genus-three curves
\[
w^2=f_0(x)s^2+f_1(x)st+f_2(x)t^2
\]
are smooth outside $28$ points of $X$, and over their complement $X^\circ$ the Jacobians form a principally polarized abelian scheme whose moduli map has Hodge-generic image $C\subset\cA_3$. It extends to a semiabelian scheme $\cA$ over $X$ with fibers of torus rank one at the $28$ points. By \cref{prop:nonext} the $28$ points map to ends of $C$ of torus rank one, and $C$ is non-complete. But $C$ is closed in $\cA_3$, as $\nu\circ\varphi$ maps $X_{\Qbar}$ onto $\overline{C}$, so $C=\overline{C}\cap\cA_3$, and the images of the $28$ points are all the ends of $C$. The curve $C$ satisfies the hypotheses of \cref{thm:main,thm:C}.
\end{example}

\section{Counting distinct points}\label{sec:count}

We bound the number of points of a curve at which its period map meets a fixed algebraic family of subvarieties of codimension at least two with a rational parameter of height at most $T$ (\cref{thm:count-general}). \Cref{thm:count} and inequality~\eqref{eq:degree} follow in \cref{sec:count-siegel,sec:count-degree}.

\subsection{The statement}\label{sec:count-statement}

Let $k\subset\C$ be a number field, $X$ a smooth geometrically irreducible curve over $k$ with smooth projective completion $\overline{X}$, and $\cA\to X$ a polarized abelian scheme of relative dimension $g$. Let $\mathcal{H}=H^1_{\mathrm{dR}}(\cA/X)$, with the Gauss--Manin connection and the Hodge subbundle $F^1\subset\mathcal{H}$ of rank $g$. On a simply connected open subset of $X(\C)$ a frame of horizontal sections identifies the fibers of $\mathcal{H}$ with $\C^{2g}$, and the Plücker coordinates of $F^1$ in this frame form a holomorphic map $z$ to $\PP^{N_0}=\PP(\wedge^g\C^{2g})$. A \emph{chart} is one of the following.
\begin{enumerate}
\item An open set $U\subseteq X(\C)$ whose closure is compact and contained in a simply connected open set on which a horizontal frame is fixed.
\item A sector at a point $p\in\overline{X}\setminus X$. Let $u\in k(X)$ be a uniformizer at $p$. The local monodromy of $\mathcal{H}$ at $p$ is quasi-unipotent \cite[Thm~14.1]{Katz70}; fix $e\ge1$ such that it is unipotent in the variable $v$ with $v^e=u$. Fix $\varepsilon>0$ so small that $u$ maps a neighborhood $N_p$ of $p$ in $\overline{X}(\C)$ isomorphically onto the disc $\lvert u\rvert<(2\varepsilon)^e$, that $N_p\setminus\{p\}\subseteq X(\C)$, and that the frames, the matrices $A$ and the vectors $r$ fixed at $p$ in \cref{sec:count-conv} are regular for $0<\lvert v\rvert<2\varepsilon$. A sector is the set of $v$ with $0<\lvert v\rvert<\varepsilon$ and $\theta_0\le\arg v\le\theta_1$, for fixed $\theta_0<\theta_1$, taken in the universal cover of the punctured disc $0<\lvert v\rvert<2\varepsilon$ so that $\log v$ is single-valued on it, with a horizontal frame fixed on it. Its point $v$ lies over the point of $N_p$ with $u=v^e$.
\end{enumerate}
Finitely many charts cover $X(\C)$, one sector with $\theta_1-\theta_0=2\pi$ at each puncture, and each point of $X(\C)$ lies under boundedly many points of each sector. For a chart let $Z\subseteq\PP^{N_0}$ be the Zariski closure of its image under $z$. For $m\in\PP^N(\Q)$ let $H(m)$ be the largest absolute value of its coordinates when these are coprime integers.

\begin{theorem}\label{thm:count-general}
Fix a chart, with $z$ and $Z$ as above, and a constructible set $I\subseteq Z\times\PP^N$ over $\C$ such that $\dim I_m\le\dim Z-2$ for every $m\in\PP^N(\C)$, where $I_m=\{x\in Z:(x,m)\in I\}$. There are $c,A>0$ such that for every $T\ge1$ at most $c(1+\log T)^A$ points $x$ of the chart satisfy $(z(x),m)\in I$ for some $m\in\PP^N(\Q)$ with $H(m)\le T$.
\end{theorem}

The constants depend on $I$ only through $N$, the number of locally closed pieces in a presentation of $I$ and a bound for the degrees of the forms that define them, and not on their coefficients (\cref{prop:induction}). Of these, the number of pieces must enter, since for $\dim Z\ge2$ a union of $e$ points of the image of $z$, times one rational parameter of height $1$, is cut out piece by piece by linear forms and gives at least $e$ points at $T=1$. The fibers must also have codimension at least two, and in $Z$ itself: on a chart of the modular curve on which $z=[\tau:1]$, the incidence $m_0\ne0$, $m_0\tau=m_1+im_2$ has all its nonempty fibers of codimension one in $Z=\PP^1$, and it holds with $H(m)\le T$ at every $\tau=a+ib$ with $a,b\in\Q$ of multiplicative height at most $T^{1/2}$ in a fixed rectangle, hence at $\gg T$ points, while if $Z$ has codimension at least two in $\PP^{N_0}$, the incidence $Z\times\PP^N$ has fibers of codimension at least two in $\PP^{N_0}$ and holds at every point.

The proof is an induction on the dimension $k$ of a subvariety $W\subseteq\PP^N$ containing the witnesses $m$ (\cref{prop:induction}). The monomials of degree $L$ in a witness $m$ of $x$ satisfy the linear conditions that the closure of $I\cap(Z\times W)$ imposes at $z(x)$. As $\dim I_m\le\dim Z-2$, these leave, at a general point, a space of dimension $r=O(L^{k-2})$ by~\eqref{eq:kernel-dim}, two powers of $L$ below the span of the monomials on $W$. On each of polynomially many sets $\Omega$, \cref{lem:subspace} puts their unit vectors within $e^{-D}$ of a space of dimension $\le Cr(1+D)$, $D=O(L\log2T)$, which costs one power; the other absorbs $\log2T$, and \cref{lem:determinant} puts the witnesses of $\Omega$ on a hypersurface section of $W$, whose components carry the induction down to $k\le1$, where the points counted are zeros of forms in $z$. \Cref{lem:sector} counts these and gives the sets $\Omega$, from the multiplicity bound of \cref{lem:jets}, uniform in the center, the growth bounds of \cref{lem:growth}, also near a puncture, and the covers of small projective image of \cref{lem:cover}.

\subsection{Conventions}\label{sec:count-conv}

We fix the chart, $N$, a presentation of $I$ as a union of $e_0$ sets $A_i\setminus B_i$ with $A_i,B_i$ closed, and a bound $\delta_0$ for the degrees of bihomogeneous forms that define the $A_i$ and $B_i$. We write $\operatorname{poly}(B)$ for a quantity at most $c(2+B)^c$, where $c$ depends only on $X$, $\cA$, the chart, $N$, $e_0$ and $\delta_0$, and on the functions, sections and frames fixed below and the bound $B_0$ of \cref{lem:jets}, uniformly in the centers that satisfy the stated bounds. A fixed number of such bounds may be composed. Heights of algebraic numbers are absolute logarithmic Weil heights. For a finite set $A$ of algebraic numbers, $h(A)=\sum_vn_v\log\max\bigl(1,\max_{a\in A}\lvert a\rvert_v\bigr)$, with $n_v$ the local degree divided by the global degree, and $h(A\cup A')\le h(A)+h(A')$.

A \emph{center} is a point $c\in X(\Qbar)$ with a local coordinate $x=w-w(c)$, for a rational function $w\in k(X)$ from a fixed finite list that is étale at $c$, or a puncture $p$ with the coordinate $x=v$; there $X$ is replaced near $p$ by the curve with function field $k(X)(v)$. A center may also be a point $c\ne p$ of this curve above $X$ at which $v$ is étale, with $x=v-v(c)$; we then count $v$ among the functions $w$. We fix finitely many sections $\omega$ of $\wedge^gF^1$ over Zariski open subsets of these curves, and for each a frame $e_1,\dots,e_n$ of $\wedge^g\mathcal{H}$ near its centers, $n=N_0+1$, as follows. Write $D=x\,d/dx$. At a center other than a puncture the frame is regular, and $\nabla_De=e\,A$ with $A$ regular and $A(c)=0$, since $D$ vanishes at $c$. At a puncture, the connection has a regular singular point with unipotent monodromy, so its exponents are integers \cite[Thm~14.1, Rem.~(12.3)]{Katz70}, and after a finite extension of $k$ there is a frame of a lattice over the local ring at $p$ in which $\nabla_De=e\,A$ with $A$ regular and $A(p)$ nilpotent \cite[Thm~(12.0), Rem.~(12.1)]{Katz70}. Multiplying $\omega$ by a power of $x$ we may take its coordinates $r=(r_1,\dots,r_n)$ in this frame regular at the center. The rational functions $r_i$ and the entries of $A$ then have pole divisors of degree $O(1)$ on the completed curve, uniformly in the center.

Let $\varphi$ be a horizontal section of $(\wedge^g\mathcal{H})^\vee$ on the chart and $y_i=\langle e_i,\varphi\rangle$. Then $Dy=A^{\mathsf t}y$, and $\langle\omega,\varphi\rangle=r\cdot y$. For a homogeneous polynomial $Q$ of degree $a$ in $n$ variables with complex coefficients, let $\hat z$ be the vector of coordinates of $\omega$ in the horizontal frame. Then $Q(\hat z)$ is a pairing of $\omega^{\otimes a}$ with a horizontal section of $\operatorname{Sym}^a(\wedge^g\mathcal{H})^\vee$, so
\begin{equation}\label{eq:evaluation}
Q(\hat z)=r_a\cdot y_a,\qquad Dy_a=A_ay_a,
\end{equation}
where $r_a$ is the vector of monomials of degree $a$ in $r$, of length $s_a=\binom{n+a-1}{a}=\operatorname{poly}(a)$, and $A_a$ is the matrix of $\operatorname{Sym}^aA^{\mathsf t}$ acting as a derivation. Every horizontal section $y_a$ occurs for some $Q$. We call the functions~\eqref{eq:evaluation} the evaluations of degree $a$ at the center; where $\omega$ is regular and does not vanish, the zeros of $Q(\hat z)$ are the points $x$ with $Q(z(x))=0$. The coordinates of a vector of evaluations of degree $a$ are evaluations of degree $a$ in one of the fixed sections $\omega$. The residue $A_a(c)$ is zero at a point of $X$ and nilpotent at a puncture, with nilpotence index $O(a)$. A fundamental matrix is $Y_a=\operatorname{Sym}^a(Y)$ with
\[
Y(x)=P(x)\exp\bigl(A^{\mathsf t}(c)\log x\bigr),\qquad P(0)=1,
\]
where $P$ is a power series converging on a disc whose radius may depend on the center. Its coefficients are given by the recursion $(j-\operatorname{ad}A^{\mathsf t}(c))P_j=\sum_{i=1}^jA^{\mathsf t}_iP_{j-i}$, in which $j-\operatorname{ad}A^{\mathsf t}(c)$ is inverted by a finite geometric series, as $A^{\mathsf t}(c)$ is nilpotent. An evaluation of degree $a$ has an expansion $\sum_{j\ge0}x^jq_j(\log x)$ with polynomials $q_j$ of degree $O(a)$, and no logarithms at a point of $X$. Its order at $c$ is the least $j$ with $q_j\ne0$.

\subsection{Jets}\label{sec:count-jets}

\begin{lemma}\label{lem:jets}
Let $a\ge1$.
\begin{enumerate}
\item\label{lem:jets-a} There is $K=\operatorname{poly}(a)$ such that at every center every nonzero evaluation of degree $a$ has order at most $K$.
\item\label{lem:jets-b} Let the center be a puncture, or a point of degree at most a fixed $B_0$ over $k$ with $h(w(c))\le B$. If an evaluation $f$ of degree $a$ has all coefficients of $x^j(\log x)^i$, $j\le K$, of modulus at most $1$, then $f=r_aY_a\lambda$ for some $\lambda\in\C^{s_a}$ with $\lvert\lambda\rvert\le\exp(\operatorname{poly}(a+B))$.
\end{enumerate}
\end{lemma}

For~\labelcref{lem:jets-a} compare \cite[Thm~1]{BB85}; we need it uniformly in the center and with logarithms at the punctures.

\begin{proof}
\labelcref{lem:jets-a} Put $\rho_0=r_a$ and $\rho_{j+1}=D\rho_j+\rho_jA_a$, so that $D^j(r_a\cdot y)=\rho_j\cdot y$ for every horizontal $y$. Let $s\le s_a$ be the least index such that $\rho_s$ lies in the span of $\rho_0,\dots,\rho_{s-1}$ over the function field. The vector field $D$ and the entries of $A_a$ have pole divisors of degree $O(1)$, uniformly in the center, so the entries of $\rho_j$ have pole divisors of degree $O(a+j)$, and a nonzero $s\times s$ minor of the matrix with rows $\rho_0,\dots,\rho_{s-1}$ has at most $O(s(a+s))$ zeros. Let $\mathcal{M}$ be the free module of rank $s_a$ over the local ring at $c$ with the connection $\nabla_Dm=Dm-A_am$, so that $y$ is horizontal, and let $\rho\colon\mathcal{M}\to\cO^s$ be $m\mapsto(\rho_j\cdot m)_{j<s}$. Since $D(\rho_j\cdot m)=\rho_{j+1}\cdot m+\rho_j\cdot\nabla_Dm$ and $\rho_s$ is a combination of the earlier rows, the kernel $\mathcal{M}'$ of $\rho$ is stable under $\nabla_D$, and it is saturated. The quotient $\mathcal{M}''=\mathcal{M}/\mathcal{M}'$ is free of rank $s$, with a connection whose residue is nilpotent, and $\rho$ induces an injective map $\rho''\colon\mathcal{M}''\to\cO^s$. Every $s\times s$ minor of $\rho$ is $\det\rho''$ times a minor of the projection $\mathcal{M}\to\mathcal{M}''$, so $\det\rho''$ has order at most $K=O(s_a(a+s_a))$ at $c$.

Suppose that $f=r_a\cdot y$ has order greater than $K$. As $D$ does not lower orders, every $\rho_j\cdot y=D^jf$ has order greater than $K$, and so the image $\bar y$ of $y$ in $\mathcal{M}''$, multiplied by $\det\rho''$, has order greater than $K$. Then $\bar y$ is a horizontal section of $\mathcal{M}''$ of positive order. If it were nonzero, its first term $x^bq(\log x)$, $b\ge1$, would satisfy $bq+q'=A''(c)q$, where $\nabla_Dm=Dm-A''m$ in a basis of $\mathcal{M}''$, so that $A''(c)$ is nilpotent; comparing the coefficients of the highest power of $\log x$ in $q$ gives an eigenvector of the nilpotent $A''(c)$ with eigenvalue $b$. So $\bar y=0$, $y$ lies in $\mathcal{M}'$, and $f=\rho_0\cdot y=0$.

\labelcref{lem:jets-b} Let $J$ be the linear map taking $\lambda\in\C^{s_a}$ to the coefficients of $x^j(\log x)^i$, $j\le K$, of $r_aY_a\lambda$. By~\labelcref{lem:jets-a}, $J\lambda=0$ exactly when $r_aY_a\lambda$ is the zero function. The map $J$ need not be injective, since the forms that vanish on $Z$ give such $\lambda$, on the Lagrangian Grassmannian already in degree one for $g\ge2$. The entries of $J$ lie in a field of degree $O(1)$ over $k(c)$, and each row of $J$ has height $\operatorname{poly}(a+B)$ as a set.

We first bound Taylor coefficients. The points of $X$ at which a function $w$ of the list is étale and the data are regular are covered by finitely many affine open sets, with coordinate rings $k[y_1,\dots,y_q]/\mathfrak{p}$, $y_1=w$, the $y_i$ including the $r_i$ and the entries of $A/x$, on which $d/dw$ is a derivation with $(d/dw)y_i=\Phi_i(y)$ for fixed polynomials $\Phi_i$. Then $(d/dw)^jy_i=\Phi_{ij}(y)$ with $\Phi_{i0}=y_i$ and $\Phi_{i,j+1}=\sum_l(\partial\Phi_{ij}/\partial y_l)\Phi_l$, so $\deg\Phi_{ij}=O(1+j)$, and measuring coefficients at the archimedean places by the sum of their absolute values shows that the coefficients of the $\Phi_{ij}$, $j\le K'$, form a set of height $O((1+K')\log(2+K'))$. At a center $c$ in one of these sets, $h(y_i(c))=O(1+B)$: $y_i(c)$ is a root of $F_i(Y,w(c))$ for a fixed nonzero $F_i\in k[Y,W]$ with $F_i(y_i,w)=0$, and a root of a polynomial has height at most that of the set of its coefficients plus $\log2$; the finitely many $c$ at which the leading coefficient of $F_i$ in $Y$ vanishes are fixed. The Taylor coefficients $\Phi_{ij}(y(c))/j!$, $j\le K'$, of the $r_i$ and of the entries of $A/x$ form a set of height $O((1+K')(\log(2+K')+B))$. At a puncture the same holds with $B=0$, on the curve with function field $k(X)(v)$, with $w=v$ and the entries of $A$ in place of those of $A/x$.

Let $L$ be the set of these Taylor coefficients for $K'=K$, the entries of $A^{\mathsf t}(c)$, the numbers $1/j'$, $j'\le K$, and the numbers $1/i!$, $i<n$; it has $\operatorname{poly}(a)$ elements and height $\operatorname{poly}(a+B)$. By the recursion for $P$, in which $(j'-\operatorname{ad}A^{\mathsf t}(c))^{-1}=\sum_{l<2n}(\operatorname{ad}A^{\mathsf t}(c))^l/j'^{\,l+1}$, each entry of $P_j$, $j\le K$, is a sum of at most $\exp(O(1+j))$ products of $O(1+j)$ elements of $L$, with integer multipliers of modulus $\exp(O(1+j))$. As $Y_a=\operatorname{Sym}^a(Y)$ with $Y=P\exp(A^{\mathsf t}(c)\log x)$, and $r_a$ has degree $a$ in $r$, the coefficient of $x^j(\log x)^i$, $j\le K$, of each entry of $r_aY_a$ is a sum of at most $\exp(\operatorname{poly}(a))$ products of $\operatorname{poly}(a)$ elements of $L$, with integer multipliers of modulus $\exp(\operatorname{poly}(a))$. At each place such a sum is at most $\max(1,\lvert L\rvert_v)$ to the number of factors, times the number of terms and the largest multiplier at the archimedean places only. Summing over the places bounds the height of each row of $J$ by $\operatorname{poly}(a+B)$.

Choose a maximal set of linearly independent columns of $J$, and as many rows on which these columns have a nonsingular minor. By the product formula this minor has determinant of modulus at least $\exp(-\operatorname{poly}(a+B))$, and its cofactors have modulus at most $\exp(\operatorname{poly}(a+B))$. Write $f=r_aY_a\lambda_0$, and solve the selected equations of $J\lambda=J\lambda_0$ with the entries of $\lambda$ outside the selected columns equal to $0$. The right side has entries of modulus at most $1$, so $\lvert\lambda\rvert\le\exp(\operatorname{poly}(a+B))$. The selected columns span the image of $J$ and the selected rows are independent on it, so $J\lambda=J\lambda_0$, and $r_aY_a\lambda=f$ by~\labelcref{lem:jets-a}.
\end{proof}

At the puncture, with $s=-\log x$, a normalized evaluation of degree $a$ is therefore
\begin{equation}\label{eq:cusp-expansion}
f=\sum_{j\ge0}e^{-js}p_j(s),\qquad\deg p_j\le b=O(a),\qquad\lVert p_j\rVert\le\exp(B_a+Cj),
\end{equation}
with $B_a=\operatorname{poly}(a)$, $C$ fixed and $\lVert\cdot\rVert$ the largest modulus of a coefficient; one coefficient of $p_0,\dots,p_K$ has modulus $1$. The bound on $p_j$ follows from \cref{lem:jets}\labelcref{lem:jets-b}, applied to a representative $\lambda$ of $f$ chosen there, and Cauchy's estimate for $P$ on a fixed circle.

\subsection{Growth on discs}\label{sec:count-growth}

For a disc $\Delta$ of radius $\rho$ in a coordinate, write $t\Delta$ for the concentric disc of radius $t\rho$, and for a function $f$ holomorphic and not identically zero on $8\Delta$ put
\[
G_\Delta(f)=\log\frac{\sup_{6\Delta}\lvert f\rvert}{\sup_{\Delta/4}\lvert f\rvert}.
\]
Write $s=-\log v$ on a sector, so that it becomes a half-strip $\Re s\ge R_0$, $\lvert\Im s\rvert\le C_0$.

\begin{lemma}\label{lem:growth}
Let $a,M\ge1$.
\begin{enumerate}
\item\label{lem:growth-a} A compact chart is covered by a fixed finite number of discs $\Delta$, with $8\Delta$ in the open set on which its frame is fixed, and for each $\Delta$ a section $\omega$ regular on $8\Delta$, such that $G_\Delta(f)\le\operatorname{poly}(a)$ for every nonzero evaluation $f$ of degree $a$ in $\omega$.
\item\label{lem:growth-b} For a sector and $R_*=\operatorname{poly}(a+M)$, the part $\Re s\le R_*$ is covered by $\operatorname{poly}(a+M)$ discs $\Delta$ in the coordinate $v$, with $0\notin8\Delta$, such that $G_\Delta(f)\le\operatorname{poly}(a+M)$ for every nonzero evaluation $f$ of degree $a$.
\item\label{lem:growth-c} There is $R_a=\operatorname{poly}(a)$ such that $G_\Delta(f)\le\operatorname{poly}(a)$ for every nonzero evaluation $f$ of degree $a$ and every disc $\Delta$ of radius $1$ in the coordinate $s$ whose center $s_0$ has $\Re s_0\ge R_a$ and $\lvert\Im s_0\rvert\le C_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{lem:growth-a} Algebraic points are dense, so we may cover the closure of the chart by finitely many discs $\Delta$ of a common radius $\rho$ centered at fixed algebraic points $c$, in coordinates $x=w-w(c)$, with $8\Delta$ inside the open set, and for each $\Delta$ a section $\omega$ among those fixed, regular on $8\Delta$, in which we take the evaluations; local generators of $\wedge^gF^1$ suffice. On $8\Delta$ an evaluation $f$ is of the form $r_aY_a\lambda$, with $Y_a$ the fundamental matrix at $c$. We scale $f$ so that the coefficients of $x^j$, $j\le K$, have largest modulus $1$, and by \cref{lem:jets}\labelcref{lem:jets-b} we choose $\lambda$ with $\lvert\lambda\rvert\le\exp(\operatorname{poly}(a))$. Then $\lvert r_aY_a\rvert\le C^a$ on $8\Delta$, since $r_aY_a$ is formed by products of degree $a$ from fixed bounded matrices. Then $\sup_{6\Delta}\lvert f\rvert\le\exp(\operatorname{poly}(a))$, while $\sup_{\Delta/4}\lvert f\rvert\ge(\rho/4)^K$ by Cauchy's estimate.

\labelcref{lem:growth-b} The part with $\Re s\le R_*$ lies in the annuli $2^{-l-1}\le\lvert v\rvert\le2^{-l}$ with $l_0\le l\le l_*=O(R_*)$. The part of each in $\lvert v\rvert<\varepsilon$ is covered by a bounded number of discs of radius $2^{-l-5}$ centered at points $v=2^{-l}\xi$ of the annulus with $\lvert v\rvert\le\frac{17}{16}\varepsilon$, with $\xi$ in a fixed finite subset of $\Q(i)^\times$. Then $8\Delta$ lies in $2^{-l-2}\le\lvert v\rvert<2\varepsilon$, where the data at $p$ are regular. Such a center is a point of the curve with function field $k(X)(v)$ at which $v$ is étale, of degree over $k$ at most the degree of $v$ times $[k(i):k]$, and we take $B_0$ at least this; $h(v(c))=O(1+l)$, and we use the coordinate $x=v-v(c)$. In this coordinate $\nabla_{d/dx}=\nabla_{d/dv}$ has matrix $O(\lvert v\rvert^{-1})=O(2^l)$ in the frame at the puncture, so by Gronwall's inequality over distances at most $2^{-l-2}$ the fundamental matrix normalized at $c$ is bounded on $8\Delta$, and so is $r$. The argument of~\labelcref{lem:growth-a}, with \cref{lem:jets}\labelcref{lem:jets-b} at $B=O(1+l)$ and the cost $O(K(1+l))$ of Cauchy's estimate at radius $2^{-l-7}$, gives $G_\Delta(f)\le\operatorname{poly}(a+l)$.

\labelcref{lem:growth-c} Normalize $f$ as in~\eqref{eq:cusp-expansion}, put $R=\Re s_0$ and $s=s_0+z$. The head of $f$ is
\[
H(z)=\sum_{j=0}^Ke^{-js_0}e^{-jz}p_j(s_0+z)=\sum_{j=0}^K\sum_{i=0}^bc_{ji}z^ie^{-jz}.
\]
Let $\Lambda=\max\lvert c_{ji}\rvert$. If a coefficient of $p_{j_0}$ has modulus $1$, recovering the coefficients of $p_{j_0}$ from those of $p_{j_0}(s_0+z)$ by a translation gives $\Lambda\ge e^{-KR}(C(1+R))^{-C(b+1)}$. The functions $z^ie^{-jz}$, $j\le K$, $i\le b$, are a basis of the solutions of the linear differential equation with characteristic polynomial $\prod_{j\le K}(X+j)^{b+1}$, so the square matrix of their derivatives at $0$ of orders below $(K+1)(b+1)$ is invertible. Its entries are integers of modulus $\exp(\operatorname{poly}(a))$, so by Cramer's rule and Cauchy's estimate $\sup_{\lvert z\rvert\le1/4}\lvert H\rvert\ge\Lambda\exp(-\operatorname{poly}(a))$. Clearly $\sup_{\lvert z\rvert\le6}\lvert H\rvert\le\Lambda\exp(\operatorname{poly}(a))$. By~\eqref{eq:cusp-expansion} the tail $f(s_0+z)-H(z)$ is at most
\[
\Lambda\exp\bigl(-R+\operatorname{poly}(a)+C(b+1)\log(2+R)\bigr)
\]
on $\lvert z\rvert\le6$, which is less than half the lower bound for $H$ once $R\ge R_a$ for a suitable $R_a=\operatorname{poly}(a)$.
\end{proof}

By Jensen's formula, \cref{lem:growth} bounds the zeros. A function with $G_\Delta(f)\le B$ has at most $7B$ zeros in $4\Delta$, counted with multiplicity.

\subsection{Small projective images}\label{sec:count-cover}

For nonzero $p,q$ in a Hermitian space let $d([p],[q])$ be the least distance between $p/\lvert p\rvert$ and $\theta q/\lvert q\rvert$ over $\lvert\theta\rvert=1$. The \emph{enlargement} of a disc $\{\lvert z-z_0\rvert<\rho\}$ is the disc of radius $2\rho$; that of an annulus $\{\rho<\lvert z-z_0\rvert<\rho'\}$, $0\le\rho$, is $\{\rho/2<\lvert z-z_0\rvert<2\rho'\}$. Fix an absolute constant $\eta>0$, small enough for the proof of \cref{lem:subspace}.

\begin{lemma}\label{lem:cover}
Let $P$ be a holomorphic map from the disc $8\Delta$, $\Delta=\{\lvert z\rvert<1\}$, to a Hermitian space, whose values span a space of dimension $b_0\ge1$, and suppose that $G_\Delta(\ell\circ P)\le B$ for every linear form $\ell$ with $\ell\circ P\ne0$. Then, apart from $\operatorname{poly}(B+b_0)$ points, $\Delta$ is covered by $\operatorname{poly}(B+b_0)$ discs and annuli on whose enlargements $P$ has no zero and $[P]$ has diameter at most $\eta$.
\end{lemma}

Here $\operatorname{poly}$ involves only absolute constants.

\begin{proof}
Choose orthonormal coordinates $P_1,\dots,P_{b_0}$ on the span; each is a nonzero function of the form $\ell\circ P$. Fix one, $f$, scaled so that $\sup_{\Delta/4}\lvert f\rvert=1$, attained at $z_1$. By Jensen's formula on the disc of radius $5$ about $z_1$, $f$ has at most $7B$ zeros $a_i$ in $\lvert z\rvert\le4$. Write $f=g\prod(z-a_i)$. On $\lvert z\rvert=5$ each factor has modulus at least $1$, so $\log\lvert g\rvert\le B$ on $\lvert z\rvert\le5$, and $\log\lvert g(z_1)\rvert\ge-O(1+B)$. Harnack's inequality and the gradient estimate for the positive harmonic function $1+B-\log\lvert g\rvert$ on $\lvert z\rvert<4$ give
\begin{equation}\label{eq:logderiv}
\lvert g'/g\rvert\le C(1+B)\qquad(\lvert z\rvert\le2).
\end{equation}
Let $\mathcal{Z}$ be the set of all these zeros, for all coordinates, together with $0$; it has $\operatorname{poly}(B+b_0)$ elements. Let $F\le7Bb_0$ be the total number of factors, and $J=C_\eta(1+B+F+b_0)$, where $C_\eta$ is an absolute constant, depending on $\eta$ and on the constant of~\eqref{eq:logderiv}, large enough for the estimates below; so $J=\operatorname{poly}(B+b_0)$.

Let $z\in\Delta\setminus\mathcal{Z}$, let $a\in\mathcal{Z}$ be a nearest point and $r=\lvert z-a\rvert$. The radii with $r\ge1/J$, or with $J^{-1}\lvert a-a'\rvert\le r\le J\lvert a-a'\rvert$ for some $a'\in\mathcal{Z}\setminus\{a\}$, form $\operatorname{poly}(B+b_0)$ dyadic ranges $r\asymp r_0$ for each $a$. For each, cover the points with nearest point $a$ by $O_\eta(J^2)$ discs of radius $c_\eta r_0/J$ centered at such points. All zeros are at distance $\gg r_0$ from the doubled discs, so by~\eqref{eq:logderiv} and the logarithmic derivatives of the factors each coordinate varies by a small relative amount on them, and $[P]$ has diameter at most $\eta$.

The remaining radii about $a$ form intervals, on each of which every zero is at distance $<r/J$ or $>Jr$ from $a$, with the same zeros on each side throughout. On the annulus of these radii, and as $r<1/J$,
\[
P_i(z)=c_i(z-a)^{k_i}\bigl(1+\varepsilon_i(z)\bigr),\qquad\lvert\varepsilon_i(z)\rvert<\eta/100,
\]
where $k_i$ is the number of near zeros of $P_i$, and $c_i$ is the product of $g_i(a)$ and the far factors at $a$. Each factor costs a relative error $O(1/J)$, and $g_i$ costs $O(r(1+B))=O((1+B)/J)$ by~\eqref{eq:logderiv}, so the total is $O((F+1+B)/J)$, less than $\eta/100$ by the choice of $J$. Group the coordinates by $k_i$ and put $C_k=(\sum_{k_i=k}\lvert c_i\rvert^2)^{1/2}$. For each pair of nonempty groups $k\ne l$, the radii with $J^{-1}\le C_kr^k/(C_lr^l)\le J$ form an interval of $O(1+\log J)$ dyadic ranges, covered by discs as before. Off these intervals one group dominates, and $[P]$ is within $\eta/2$ of the constant direction of that group once $J$ is large enough. The rest of the annulus, with collars of ratio $2$ at its ends covered by discs, consists of $\operatorname{poly}(B+b_0)$ annuli whose enlargements lie in the original one, and an interval running to $r=0$ gives a punctured disc, on which $[P]$ extends across $a$. The points of $\mathcal{Z}$ are the exceptional points.
\end{proof}

The same holds, with $\operatorname{poly}(b+b_0)$, for a polynomial map $P$ of degree at most $b$ in one variable on the whole Riemann sphere. Cover it by the discs $\lvert s\rvert\le1$ and $\lvert1/s\rvert\le1$, on which $G_\Delta\le O(1+b)$ for every nonzero coordinate of the homogenized map by Cauchy's estimates.

\subsection{Sectors}\label{sec:count-sectors}

\begin{lemma}\label{lem:sector}
Let $P$ be a nonzero vector of evaluations of degree $a$ in a section $\omega$ on a chart, with any complex coefficients, and $M\ge1$. Apart from $\operatorname{poly}(a+M)$ points, the chart is covered by $\operatorname{poly}(a+M)$ sets $\Omega$, each contained in a disc or annulus $\Delta'$ in a coordinate, such that on $\Omega$ the map $[P]$ is within $e^{-M}$ of $[Q]$ for a holomorphic map $Q$ on the enlargement of $\Delta'$, with no zero there and with $[Q]$ of diameter at most $\eta$ there. In particular a nonzero evaluation of degree $a$ has $\operatorname{poly}(a)$ zeros on the chart.
\end{lemma}

\begin{proof}
The span of the values of $P$ has dimension $b_0\le s_a=\operatorname{poly}(a)$, and every nonzero linear form of $P$ is an evaluation of degree $a$ in $\omega$. We first change the section. On a disc of \cref{lem:growth}\labelcref{lem:growth-a} let $\omega'$ be the section that this lemma attaches to it, on a sector the section fixed at its puncture, and let $P'$ be the vector of the same forms evaluated in $\omega'$. Then $\omega=\chi\,\omega'$ for one of finitely many fixed nonzero rational functions $\chi$, so $P=\chi^aP'$, the values of $P'$ span a space of dimension $b_0$, and $[P]=[P']$ away from the $O(1)$ zeros and poles of $\chi$, which we add to the exceptions. An evaluation in $\omega$ vanishes only at the zeros of $\chi$ and of the same form evaluated in $\omega'$, and we may replace $P$ by $P'$. On a compact chart, and on the part $\Re s\le R_*$ of a sector, we then take $Q=P$ and apply \cref{lem:growth}\labelcref{lem:growth-a,lem:growth-b} and \cref{lem:cover} on each disc. Let $R_*=\operatorname{poly}(a+M)$, to be chosen at least $R_a+10$.

For $\Re s>R_*$ choose orthonormal coordinates on the span and normalize their expansions~\eqref{eq:cusp-expansion} together, so that the largest coefficient of all the $p_j$, $j\le K$, of all coordinates has modulus $1$. Then each coordinate satisfies the bounds of~\eqref{eq:cusp-expansion}, by \cref{lem:jets}\labelcref{lem:jets-b}. Let $P_j(s)$ be the vector of the polynomials $p_j$ of the coordinates, so that $P=\sum_je^{-js}P_j$. For every root $\beta$ of a nonzero coordinate of $P_0,\dots,P_K$, exclude the band $\lvert\Re s-\Re\beta\rvert\le c_0(1+b)(1+C_0)$, where $c_0\ge4$ is a large absolute constant. There are $\operatorname{poly}(a)$ bands of width $\operatorname{poly}(a)$. Off the bands, factoring into linear factors shows two things about the logarithm of the modulus of each such polynomial. It changes by at most $1/c_0$ between $R$ and $R+i\theta$, $\lvert\theta\rvert\le C_0$, and its derivative along the real axis has modulus at most $1/c_0$. It is also at least $-C(b+1)\log(2+R)$ for the polynomial carrying the coefficient of modulus $1$, since a polynomial with a coefficient of modulus $1$ has leading coefficient of modulus at least $\prod_\beta(1+\lvert\beta\rvert)^{-1}$. The largest head term $\lvert e^{-js}p\rvert$ is at least $e^{-KR}(C(1+R))^{-C(b+1)}$, and, as in \cref{lem:growth}\labelcref{lem:growth-c}, the tail $\sum_{j>K}e^{-js}P_j$ is at most $e^{-M-c_0}$ times it, for a suitable $R_*$.

For two nonzero head terms with exponents $j\ne j'$, the logarithm of the ratio of their moduli at real $R$ has derivative within $2/c_0$ of $j'-j$ off the bands. On each interval between bands it has modulus at most $M+c_0+2\log((b_0+1)(K+1))$ on a set of length $O(M+\log(2+a))$, and we exclude these sets as well. The excluded bands and sets, times $\lvert\Im s\rvert\le C_0$, are covered by $\operatorname{poly}(a+M)$ discs of radius $1$ in $s$ with centers beyond $R_a$, and there we take $Q=P$ and apply \cref{lem:growth}\labelcref{lem:growth-c} and \cref{lem:cover}. At any other point $s$ with $\Re s>R_*$, let $e^{-j_0s}p$ be a largest head term. Every head term with $j\ne j_0$ is smaller by a factor $e^{-M-c_0+1}((b_0+1)(K+1))^{-2}$, so
\[
\bigl\lvert P(s)-e^{-j_0s}P_{j_0}(s)\bigr\rvert\le2e^{-M-c_0+1}\bigl\lvert e^{-j_0s}P_{j_0}(s)\bigr\rvert,
\]
and $[P(s)]$ is within $e^{-M}$ of $[P_{j_0}(s)]$. For each $j\le K$ with $P_j\ne0$, apply the polynomial form of \cref{lem:cover} to $P_j$ on the sphere, and take as sets $\Omega$ the points with $j_0=j$ in each of its pieces, with $Q=P_j$.

For a single evaluation, $b_0=1$, take $M=1$. At the points of the last kind $f$ does not vanish, and on the discs its zeros are bounded by Jensen's formula and \cref{lem:growth}.
\end{proof}

On a compact chart the zero bound of \cref{lem:sector} is \cite[Thm~1]{Binyamini19}, which applies by \cite[Thm~6]{Binyamini19}.

\subsection{Subspaces and integral determinants}\label{sec:count-subspaces}

\begin{lemma}\label{lem:subspace}
Let $P$ be a nonzero vector of evaluations of degree $a$ with values in $\wedge^r\C^n$, $1\le r<n$, such that away from its zeros $[P(x)]$ is the Plücker point of an $r$-plane $\Pi(x)\subseteq\C^n$. Let $D\ge1$. Apart from $\operatorname{poly}(a+D)$ points, the chart is covered by $\operatorname{poly}(a+D)$ sets $\Omega$, for each of which there is a subspace $S\subseteq\C^n$ of dimension at most $Cr(1+D)$ such that every unit vector of $\Pi(x)$, $x\in\Omega$, is within $e^{-D}$ of $S$.
\end{lemma}

The bound does not depend on $n$.

\begin{proof}
Apply \cref{lem:sector} with $M=D+20$, and fix a set $\Omega$ with its $Q$ on the enlargement $\Delta''$ of $\Delta'$. After a unitary change of coordinates, $\Pi(x_0)$ is spanned by the first $r$ basis vectors for one $x_0\in\Omega$. As $[Q]$ has diameter at most $\eta$ on $\Delta''$ and is within $e^{-M}$ of $[P(x_0)]$ at $x_0$, the first Plücker coordinate $Q_1$ of $Q$ satisfies $\lvert Q_1\rvert\ge\lvert Q\rvert/2$ on $\Delta''$. Let $G$ be the $(n-r)\times r$ matrix of the Plücker coordinates of $Q$ obtained by replacing one of the first $r$ indices by one of the last $n-r$, with the signs of a graph, divided by $Q_1$. It is holomorphic on $\Delta''$ with Frobenius norm at most $2$. For $x\in\Omega$ the same ratios for $P(x)$ form the matrix $G_x$ with $\Pi(x)=\{(y,G_xy)\}$, and since $[P(x)]$ is within $e^{-M}$ of $[Q(x)]$ we get $\lVert G_x-G(x)\rVert\le10e^{-M}$. By Cauchy's estimates on $\Delta''$, the Taylor polynomial of $G$ of degree $C(1+D)$, or the Laurent polynomial with exponents between $\pm C(1+D)$ on an annulus, approximates $G$ within $e^{-D}/2$ on $\Delta'$; on a punctured disc $G$ extends across the center. Let $S$ be spanned by the first $r$ basis vectors and the vectors $(0,\gamma)$ for the columns $\gamma$ of the coefficients of this polynomial. A unit vector $(y,G_xy)$ of $\Pi(x)$ has $\lvert y\rvert\le1$, and it is within $\lVert G_x-G(x)\rVert+e^{-D}/2<e^{-D}$ of the vector of $S$ obtained by replacing $G_x$ by the polynomial.
\end{proof}

\begin{lemma}\label{lem:determinant}
Let $E\ge2$ and $1\le h_0\le n$. If nonzero vectors of $\Z^n$ of norm at most $E$ have directions within $e^{-D}$ of a subspace of dimension at most $h_0/2$, with $D=10(1+\log E)$, then they span a space of dimension less than $h_0$.
\end{lemma}

\begin{proof}
Otherwise take $h_0$ independent ones, and write each as its projection to the subspace plus a remainder of norm at most $Ee^{-D}$. Expanding their wedge product, every nonzero term contains at least $h_0/2$ remainders, so the wedge has norm at most $2^{h_0}E^{h_0}e^{-Dh_0/2}<1$. It is a nonzero integral vector.
\end{proof}

\subsection{Proof of the count}\label{sec:count-proof}

Fix the chart, with $z$ and $Z$. The finitely many points of the chart at which a fixed section $\omega$ vanishes or has a pole are counted separately, and elsewhere $Q(z(x))=0$ if and only if the evaluation $Q(\hat z)$ in $\omega$ vanishes at $x$. All evaluations below are in $\omega$. For $m\in\PP^N(\Q)$ we use its primitive integral coordinates.

\begin{proposition}\label{prop:induction}
Let $W\subseteq\PP^N$ be an irreducible closed subvariety over $\C$ of dimension $k$ and degree $\delta$. For $T\ge1$, the number of points $x$ of the chart with $(z(x),m)\in I$ for some $m\in W(\C)\cap\PP^N(\Q)$ with $H(m)\le T$ is at most $\operatorname{poly}(\delta+\log2T)$, with constants depending on $k$ but not on $W$.
\end{proposition}

\Cref{thm:count-general} is the case $W=\PP^N$. No field of definition or height of $W$ enters, which allows the induction below.

\begin{proof}
We argue by induction on $k$. Write $I$ as the union of the $e_0$ sets $A_i\setminus B_i$ fixed in \cref{sec:count-conv}, and let $V$ be the union of the components of the sets $A_i\cap(Z\times W)$ not contained in $B_i$. Then $V$ is the closure of $I\cap(Z\times W)$, it has dimension at most $\dim Z+k-2$ by the hypothesis on the fibers, and by Bézout's theorem, summed over the $e_0$ pieces, its degree in the Segre embedding is $\operatorname{poly}(\delta)$. An irreducible projective variety of degree $e$ is cut out set-theoretically by forms of degree at most $e$. For a point outside it, a general linear projection onto a space of dimension one more than the variety keeps the image of the point off the image of the variety, which is a hypersurface of degree at most $e$, and its equation pulls back. Multiplying such forms over the components of $V$ and by linear forms to equalize degrees, we obtain forms $F_\nu(z,m)$ of bidegree $(d_0,d_0)$, $d_0=\operatorname{poly}(\delta)$, with common zero set $V$ in $\PP^{N_0}\times\PP^N$.

If $k=0$, then $W=\{m\}$, $V$ is $V_m\times\{m\}$ with $V_m\ne Z$, and some $F_\nu(\cdot,m)$ does not vanish on $Z$. The points counted are zeros of this evaluation of degree $d_0$, and there are $\operatorname{poly}(\delta)$ of them by \cref{lem:sector}.

Let $k\ge1$, let $L>d_0$ be an integer and $n=\binom{L+N}{N}$. For a point $z$ of $Z$, let $M_L(z)$ be the matrix whose rows are the coefficient vectors, in the $n$ monomials of degree $L$ in $m$, of the products of the $F_\nu(z,m)$ with the monomials of degree $L-d_0$. Its entries are forms of degree $d_0$ in $z$, and if $(z(x),m)\in I$ with $m\in W$, the vector $\mu_L(m)$ of monomials of degree $L$ in $m$ lies in the kernel of $M_L(z(x))$. Let $r$ be the dimension of the kernel at the generic point $\zeta$ of $Z$. We claim that for $L>J=(N+1)(d_0-1)$,
\begin{equation}\label{eq:kernel-dim}
r=0\ \ (k=1),\qquad r\le\tbinom{J+N}{N}\tbinom{L-J+k-2}{k-2}\ \ (k\ge2).
\end{equation}
The kernel is dual to the degree-$L$ part of $S/\mathfrak{a}$, where $S$ is the polynomial ring in $m$ over an algebraic closure of $\C(Z)$ and $\mathfrak{a}$ is generated by the forms $F_\nu(\zeta,m)$. Their common zeros form a projective set of dimension at most $k-2$, or the empty set. Add $k-1$ general linear forms $\ell_j$, so that $\mathfrak{a}+(\ell_1,\dots,\ell_{k-1})$ has no projective zeros. Its part of degree $d_0$ then contains $N+1$ forms without common zeros, and these are a homogeneous system of parameters of $S$, hence a regular sequence, since $S$ is Cohen--Macaulay. The quotient by them has Hilbert series $(1+x+\dots+x^{d_0-1})^{N+1}$, which vanishes in degrees above $J$. For $L>J$ the degree-$L$ part of $S/\mathfrak{a}$ is spanned by the products of the $\ell_j$ with its degree-$(L-1)$ part, and~\eqref{eq:kernel-dim} follows by iterating down to degree $J$.

Choose $n-r$ rows of $M_L$ independent at $\zeta$. The Plücker vector of their row space, carried to $\wedge^r\C^n$ by the duality given by the volume form, is a vector $P$ of forms of degree $a=(n-r)d_0=\operatorname{poly}(\delta+L)$ in $z$. It does not vanish identically on the chart, as $Z$ is the Zariski closure of its image. At the points of the chart where $P$ does not vanish, of which there are $\operatorname{poly}(\delta+L)$ exceptions by \cref{lem:sector}, the kernel of the chosen rows is an $r$-plane $\Pi(x)$ with Plücker point $[P(x)]$, and it contains every witness vector $\mu_L(m)$. If $r=0$ there are no other points, so let $r\ge1$ and $k\ge2$.

The span of $\mu_L(W)$ has dimension at least $h_0=\binom{L+k}{k}$, since a linear projection of $W$ onto $\PP^k$ is surjective and pulls back nonzero forms of degree $L$ to forms not vanishing on $W$. For $m$ with $H(m)\le T$ we have $\lvert\mu_L(m)\rvert\le E=\sqrt{n}\,T^L$. Put $D=10(1+\log E)$, so $D=O(L\log2T)$. By~\eqref{eq:kernel-dim} we may choose $L=\operatorname{poly}(\delta+\log2T)$ with $Cr(1+D)\le h_0/2$, where $C$ is the constant of \cref{lem:subspace}. That lemma, applied to $P$, gives, apart from $\operatorname{poly}(\delta+\log2T)$ points, $\operatorname{poly}(\delta+\log2T)$ sets $\Omega$ on each of which all witness vectors are integral vectors of norm at most $E$ whose directions are within $e^{-D}$ of a space of dimension at most $h_0/2$. By \cref{lem:determinant} they span less than $h_0$ dimensions, so there is a form of degree $L$ vanishing at the witnesses $m$ of all points of $\Omega$ but not on $W$. Its zeros on $W$ consist of at most $L\delta$ components of dimension $k-1$ and degree at most $L\delta$, and every point of $\Omega$ that is counted has a witness on one of them. The induction hypothesis for these components completes the proof, since at each of the at most $N$ steps the number of sets, of components and their degrees are polynomial in the previous bounds.
\end{proof}

\subsection{The Siegel case}\label{sec:count-siegel}

Let $C$ be as in \cref{thm:count}, over a number field $k$. By \cref{prop:families}, after enlarging $k$ there is a family $(X,\cA)$ tracing $C$ such that every point of $C$ is the image of a point of $X^\circ$. We apply \cref{thm:count-general} to the abelian scheme over $X^\circ$, with every horizontal frame an integral symplectic basis of the first homology of the fibers. Write $\mathbb{H}_g$ for the Siegel space, $\tau(x)\in\mathbb{H}_g$ for the period matrix of the fiber at $x$ in the frame of a chart, and $\LG\subseteq\PP^{N_0}$ for the Lagrangian Grassmannian, the compact dual of $\mathbb{H}_g$, in its Plücker embedding.

\begin{lemma}\label{lem:monodromy}
For any family as in \cref{sec:intro-orbits} and any embedding of $k$ in $\C$, the monodromy group of $\cA$ over $X^\circ$ is Zariski dense in $\Sp_{2g}$, and for every chart the Zariski closure $Z$ of the image of $z$ is $\LG$.
\end{lemma}

\begin{proof}
The Mumford--Tate group of the generic fiber is $\GSp_{2g}$, as $C$ is Hodge-generic, and so is its conjugate by the embedding: a proper special subvariety containing the conjugate would be carried, by the inverse of an automorphism of $\C$ extending the embedding, to one containing $C$ \cite[\S2.5]{JasMT}. By André's theorem \cite[\S5, Thm~1]{Andre92}, the identity component of the Zariski closure of the monodromy group is then a normal subgroup of $\Sp_{2g}$. If it were trivial, the monodromy would be finite, and on a finite étale cover of $X^\circ_\C$ the period map would lift to a bounded holomorphic map to $\mathbb{H}_g$, which extends over the punctures and is therefore constant; but $C$ is a curve. As $\Sp_{2g}$ is almost simple, the identity component is $\Sp_{2g}$. A polynomial vanishing on $z$ of the chart vanishes on its analytic continuation along every loop, which is the image of $z$ under the monodromy. As the monodromy group is Zariski dense in $\Sp_{2g}$, the variety $Z$ is an irreducible subvariety of $\LG$ stable under $\Sp_{2g}(\C)$, which acts transitively on $\LG$.
\end{proof}

For a point $s\in\cA_g(\C)$ let $M_s$ be its Mumford--Tate group, $\mathfrak{m}_s=\Lie M_s\subseteq\End(V)$ with $V=H_1(A_s,\Q)$, $L_s=\mathfrak{m}_s\cap\End(H_1(A_s,\Z))$, and $\Delta(s)=\lvert\det(\operatorname{Tr}(b_ib_j))\rvert$ for a $\Z$-basis $(b_i)$ of $L_s$, as in \cite{JasMT}. We use the usual Hodge conventions, in which an element of $\End(V_\C)$ of type $(p,q)$ maps $V^{a,b}$ into $V^{a+p,b+q}$ for $V_\C=V^{-1,0}\oplus V^{0,-1}$, and a point $z$ of $\LG$ is a Lagrangian subspace of $\C^{2g}$, which for $z=z(x)$ with $x$ over $s$ is $F^0V_\C=V^{0,-1}$ in the frame of the chart. The polarization $\psi$ identifies $V$ with $H^1(A_s,\Q)$ by $v\mapsto\psi(v,\cdot)$, and $F^0V_\C$, which is Lagrangian, with $F^1$; so $z$ is the map of \cref{sec:count-statement}, and \cref{sec:close} uses the same identification. In these conventions $\mathfrak{sp}^{-1,1}$ consists of the elements that map $V^{0,-1}$ into $V^{-1,0}$ and kill $V^{-1,0}$, and $T_{z(x)}\LG=\mathfrak{sp}_{2g}/F^0_{z(x)}\mathfrak{sp}_{2g}$ is identified with $\mathfrak{sp}^{-1,1}$. For $1\le a\le4g^2$ let $\PP_a=\PP(\wedge^a\End(\C^{2g}))$, and for $z\in\LG$ let $F^\bullet_z$ be the Hodge filtration that $z$ induces on $\wedge^a\End(\C^{2g})$. Let $I_a\subseteq\LG\times\PP_a$ be the set of pairs $(z,[w])$ with $w\in F^0_z$ such that the linear map
\[
\delta_{z,w}\colon T_z\LG=\mathfrak{sp}_{2g}/F^0_z\mathfrak{sp}_{2g}\longrightarrow\wedge^a\End(\C^{2g})/F^0_z,\qquad\xi\longmapsto\xi\cdot w,
\]
has rank at least $2$. It is constructible.

\begin{lemma}\label{lem:incidence}
\begin{enumerate}
\item\label{lem:incidence-a} For every $[w]\in\PP_a$ the fiber of $I_a$ over $[w]$ has dimension at most $\dim\LG-2$.
\item\label{lem:incidence-b} Let $x$ be a point of a chart over $s\in C$, let $a=\dim\mathfrak{m}_s$, and let $u\in\wedge^a\End(\Z^{2g})$ be the wedge of a $\Z$-basis of $L_s$ in the frame of the chart. Then $u$ is primitive, $u\in F^0_{z(x)}$, and $\delta_{z(x),u}$ has rank $\codim\langle s\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{lem:incidence-a} Let $Y_w=\{z\in\LG:w\in F^0_z\}$, a closed subvariety. Since $F^0_{\exp(\xi)z}=\exp(\xi)F^0_z$, the tangent space at $z$ of the scheme $Y_w$ is the kernel of $\delta_{z,w}$. So at a point of the fiber every component of $Y_w$ through it has dimension at most $\dim\LG-2$.

\labelcref{lem:incidence-b} The lattice $L_s$ is saturated, so $u$ is primitive. As $\mathfrak{m}_s\otimes\C$ is a sub-Hodge structure of $\End(V_\C)$ of weight $0$ with Hodge numbers symmetric about $0$, the line $\wedge^a\mathfrak{m}_s$ has type $(0,0)$, so $u\in F^0_{z(x)}$. Identify $T_{z(x)}\LG$ with $\mathfrak{sp}^{-1,1}$. For $\xi$ there, $\xi\cdot u$ has type $(-1,1)$, so it lies in $F^0$ only if it is $0$, that is, only if $\xi\cdot u\in\C u$, that is, only if $[\xi,\mathfrak{m}_s]\subseteq\mathfrak{m}_s$. The grading element $Y$ of the Hodge decomposition lies in $\mathfrak{m}_s\otimes\C$ and $[Y,\xi]=\pm\xi$, so then $\xi\in\mathfrak{m}_s^{-1,1}$. Conversely $\mathfrak{m}_s^{-1,1}$ normalizes $\mathfrak{m}_s$. So the kernel of $\delta_{z(x),u}$ is $\mathfrak{m}_s^{-1,1}$, which is the tangent space at $z(x)$ of its orbit under $M_s(\R)^+$, of dimension $\dim\langle s\rangle$ as the map from this orbit to $\cA_g$ is locally finite, and the rank is $\dim\cA_g-\dim\langle s\rangle$.
\end{proof}

\begin{lemma}\label{lem:siegel-charts}
The charts can be chosen so that for each of them the set $\{\tau(x)\}$ lies in $\delta S\tau_0$ for a Siegel set $S$ in the sense of \cite[\S5.1]{JasMT} and some $\delta\in\Sp_{2g}(\Z)$.
\end{lemma}

\begin{proof}
We first write out the condition. Use the basis $e_1,\dots,e_g,f_g,\dots,f_1$ of \cite[\S5.1]{JasMT}, with $e_i$ and $f_i$ of indices $i$ and $\bar\imath=2g+1-i$. Let $\tau=X+iY$ and write $Y=\nu\Delta\nu^{\mathsf t}$ with $\nu$ upper unitriangular and $\Delta=\operatorname{diag}(\delta_1,\dots,\delta_g)$. In the blocks of $(e_1,\dots,e_g;f_1,\dots,f_g)$ put $n(X)=\left(\begin{smallmatrix}1&X\\0&1\end{smallmatrix}\right)$ and $m(\nu)=\left(\begin{smallmatrix}\nu&0\\0&\nu^{-\mathsf t}\end{smallmatrix}\right)$, and let $\alpha$ be diagonal with $\alpha_i=\delta_i^{1/2}$ and $\alpha_{\bar\imath}=\delta_i^{-1/2}$. Then $\gamma=n(X)m(\nu)\alpha$ carries $\tau_0=i\cdot1$ to $\tau$. In the order $e_1,\dots,e_g,f_g,\dots,f_1$ the matrices $n(X)$ and $m(\nu)$ are upper unitriangular, since $\nu^{-\mathsf t}$ is lower unitriangular in the order $f_1,\dots,f_g$. For $i\le j\le g$ we have $\alpha_i/\alpha_j=(\delta_i/\delta_j)^{1/2}$ and $\alpha_{\bar\jmath}/\alpha_{\bar\imath}=(\delta_i/\delta_j)^{1/2}$, and $\alpha_i/\alpha_{\bar\jmath}=(\delta_i\delta_j)^{1/2}$ for all $i,j\le g$. Then $\tau\in S\tau_0$ for the Siegel set $S$ of \cite[\S5.1]{JasMT} given by $c_0$ and a compact set of unitriangular matrices containing $n(X)m(\nu)$, as soon as $X$ and $\nu$ are bounded, $\delta_i\ge c_0^2\delta_j$ for $i\le j$, and $\delta_i\delta_j\ge c_0^2$ for all $i,j$.

On a compact chart $\{\tau(x)\}$ has compact closure in $\mathbb{H}_g$, so $X$, $\nu$, $\Delta$ and $\Delta^{-1}$ are bounded on it, and the inequalities hold for a small $c_0$.

On a sector at a puncture, let $N=T_p-1$ for the unipotent monodromy $T_p$ in the variable $v$, the matrix by which a positive loop about $p$ transports the frame, so that it moves the point $z$ of $\LG$ by $T_p^{-1}$; then $N^2=0$ \cite[Thm~14.1]{Katz70}, as $H^1$ has two nonzero Hodge numbers, and the image of $N$ is isotropic, with $\ker N$ its orthogonal. Choose the integral symplectic basis $e_1,\dots,e_g,f_1,\dots,f_g$ so that $e_1,\dots,e_r$ span the saturation of the image of $N$. Then $T_p=\left(\begin{smallmatrix}1&B'\\0&1\end{smallmatrix}\right)$ with $B'=\left(\begin{smallmatrix}B_1&0\\0&0\end{smallmatrix}\right)$ and $B_1$ integral, symmetric and invertible, and
\[
\tau(v)=\frac{B'\log v}{2\pi i}+H(v)
\]
with $H$ single-valued and holomorphic on the punctured disc. For a real vector $w$, the harmonic function $\Im(w^{\mathsf t}Hw)$ is bounded below by $-C\log(1/\lvert v\rvert)-C$, as $\Im\tau$ is positive definite. By Bôcher's theorem it is $c\log(1/\lvert v\rvert)$ plus a harmonic function on the disc, and $c$ must vanish because $w^{\mathsf t}Hw$ is single-valued; so $w^{\mathsf t}Hw$, and with $w=e_i,e_j,e_i+e_j$ every entry of $H$, is holomorphic at $0$. With $R=\log(1/\lvert v\rvert)$, $\Im\tau=B'R/2\pi+\Im H$, so $B'\ge0$ and $B_1$ is positive definite, and $\Im H(0)$ is positive definite on $\ker B'$ by the minimum principle. Write $\Im\tau=\left(\begin{smallmatrix}Y_{11}&Y_{12}\\Y_{21}&Y_{22}\end{smallmatrix}\right)$ in blocks of sizes $r$ and $g-r$. Then $Y_{22}$ is bounded and bounded below, $Y_{11}'=Y_{11}-Y_{12}Y_{22}^{-1}Y_{21}=B_1R/2\pi+O(1)$, and \[
\Im\tau=\begin{pmatrix}1&Y_{12}Y_{22}^{-1}\\0&1\end{pmatrix}\begin{pmatrix}Y_{11}'&0\\0&Y_{22}\end{pmatrix}\begin{pmatrix}1&0\\Y_{22}^{-1}Y_{21}&1\end{pmatrix}.
\]
Writing $Y_{11}'/R=\nu_1\Delta_1'\nu_1^{\mathsf t}$ and $Y_{22}=\nu_2\Delta_2\nu_2^{\mathsf t}$ in the same form gives $\Im\tau=\nu\Delta\nu^{\mathsf t}$ with $\nu$ upper unitriangular and bounded and $\Delta=\operatorname{diag}(R\Delta_1',\Delta_2)$, where $\Delta_1'$ and $\Delta_2$ are bounded and bounded below. Then $\delta_i\ge c_0^2\delta_j$ for $i\le j$ and $\delta_i\delta_j\ge c_0^2$, as $R$ is bounded below on the sector, and $\Re\tau$ is bounded there, so the sector lies in $S\tau_0$ for a Siegel set $S$.
\end{proof}

\begin{proof}[Proof of \cref{thm:count}]
Take charts as in \cref{lem:siegel-charts}. Let $s\in C(\Qbar)$ with $\codim\langle s\rangle\ge2$ and $\Delta(s)\le T$, and $x$ a point of a chart over $s$. As the periods in the frame of the chart are $(1,\tau(x))$, the point $z(x)$ is the column space of $\left(\begin{smallmatrix}-\tau(x)\\1\end{smallmatrix}\right)$. With $\tau(x)=X+iY$ and $\nu$, $\alpha$ as in the proof of \cref{lem:siegel-charts}, $n(-X)m(\nu)\alpha$ carries the corresponding plane for $\tau_0$ to $z(x)$; it differs from $\gamma=n(X)m(\nu)\alpha$ only in its unipotent factor, which stays in a compact set. With $a$ and $u$ as in \cref{lem:incidence}\labelcref{lem:incidence-b}, the coordinates of $u$ are integers of modulus at most $c\Delta(s)$, by \cite[Lemma~5.1]{JasMT} for the Hodge metric transported by $n(-X)m(\nu)\alpha$, so $m=[u]\in\PP_a(\Q)$ has $H(m)\le cT$ and $(z(x),m)\in I_a$. By \cref{lem:monodromy,lem:incidence}, $I_a$ satisfies the hypotheses of \cref{thm:count-general} with $Z=\LG$, and the theorem, for each of the finitely many charts and values of $a$, gives the bound.
\end{proof}

\subsection{The degree}\label{sec:count-degree}

Let $C$ be defined and geometrically irreducible over $K$ and $h$ as in \cref{sec:intro-count}. We prove~\eqref{eq:degree}, following the proof of \cite[Cor.~1.3]{JasMT} with \cref{thm:count} in place of \cite[Thm~1.2]{JasMT}. Let $s\in C(\Qbar)$ with $\codim\langle s\rangle\ge2$ and $d=[K(s):K]$. Its $d$ conjugates over $K$ have the same degree, the same height and the same dimension of special closure \cite[\S2.5]{JasMT}. By \cite[Lemma~2.4]{JasMT}, through Pazuki's comparison with the theta height \cite[Cor.~1.3(1)]{Pazuki12}, $h_{\mathrm{Fal}}(A_{s'})\le c\max(1,h(s))$ at each of them, and $[\Q(s'):\Q]\le[K:\Q]d$, so \cite[Thm~1.1]{JasMT} gives $\Delta(s')\le T=c\,(d\max(1,h(s)))^\kappa$. All $d$ conjugates then lie in the set of \cref{thm:count} for this $T$, and $d\le c(1+\log T)^A\le c'(1+\log d+\log(2+h(s)))^A$, which gives~\eqref{eq:degree}, as in \cite[Thm~1, Cors.~1 and~3]{Schmidt19}.

\section{Galois orbits of markings at an end}\label{sec:orbits}

We prove an orbit bound for tuples of torsion points near an end of any torus rank, \cref{prop:proximity}, and deduce \cref{thm:orbits} from it. Let $X$ and $\cA$ be as in \cref{sec:intro-orbits}, let $h$ be a Weil height on $X$ attached to an ample line bundle, and let $P\in X(k)$ be a point at which $\cA_P$ has torus rank $a\ge1$. We assume that the torus of $\cA_P$ is split over $k$. This holds after a finite extension of $k$, which changes the degrees $[k(t):\Q]$ by a bounded factor, and the end of the proof of \cref{thm:orbits} removes the assumption. We fix a basis $\chi_1,\dots,\chi_a$ of the cocharacters of this torus. Fix an integer $\sigma$ with $1\le\sigma\le a$. Let $\cA^\sigma$ be the $\sigma$-fold fiber product of $\cA$ over $X$, a semiabelian scheme over $X$, and let
\[
\delta=(\chi_1,\dots,\chi_\sigma)\colon\mathbb{G}_m\longrightarrow\cA^\sigma_P ,
\]
a closed immersion of group schemes, as the $\chi_i$ are part of a basis. Its image is the \emph{central torus}. Let $\psi$ be the symplectic form on torsion points given by the principal polarization.

For $t\in X^\circ(\Qbar)$ and $m\ge1$, a \emph{marking} of level $m$ of $\cA_t$ is a $\sigma$-tuple $y=(y_1,\dots,y_\sigma)$ of points of $\cA_t[m]$ that generate a subgroup isomorphic to $(\Z/m)^\sigma$ on which $\psi$ vanishes. It is a point of $\cA^\sigma$ over $t$, and for $\sigma=1$ it is a point of exact order $m$. Two markings are \emph{equivalent} if one is $[i]$ of the other for a unit $i$ of $\Z/m$; for $\sigma=1$ the classes are the cyclic subgroups of order $m$. For a prime $\ell$ dividing $m$, the \emph{$\ell$-component} of $y$ is the marking $[m/\ell]y$ of level $\ell$. For a primitive $m$-th root of unity $\zeta$, the point $\mathbf{c}=\delta(\zeta)$ of the central torus is a \emph{central marking} of level $m$. In this section $C_1,C_2,\dots$ and $c_1$ denote positive constants depending only on $X$, $\cA$, $P$, $h$, $\sigma$ and the fixed choices below.

\subsection{The marking curve}\label{sec:orbits-marking}

\begin{lemma}\label{lem:marking}
There is $m_1\ge1$ such that for every $m$ prime to $m_1$ the markings of level $m$ of the fibers of $\cA$ over $X^\circ$ form a geometrically irreducible curve $Y^\circ_m\subset\cA^\sigma$, finite and étale over $X^\circ$. Its closure in $\cA^\sigma$ contains every central marking of level $m$.
\end{lemma}

\begin{proof}
The $\sigma$-tuples of points of $\cA[m]$ form a finite étale cover of $X^\circ$, and the markings are a union of connected components of it. Over $\C$ these components correspond to the orbits of the monodromy group $\Gamma\subseteq\Sp_{2g}(\Z)$ on the $\sigma$-tuples in $(\Z/m)^{2g}$ that span a free isotropic submodule of rank $\sigma$. By \cref{lem:monodromy} $\Gamma$ is Zariski dense in $\Sp_{2g}$, so its closure in $\Sp_{2g}(\widehat{\Z})$ is open \cite{MVW84} (see \cite[Thm~3.1]{Rapinchuk14}). An open subgroup contains $\prod_{p\nmid m_1}\Sp_{2g}(\Z_p)$ for some $m_1$, so $\Gamma$ maps onto $\Sp_{2g}(\Z/m)$ for $m$ prime to $m_1$. This group is transitive on such tuples, each being part of a symplectic basis of $(\Z/m)^{2g}$: by the Chinese remainder theorem we may take $m$ a prime power, and for a tuple $(v_1,\dots,v_\sigma)$ there is $w_1$ with $\psi(v_1,w_1)=1$ and $\psi(v_j,w_1)=0$ for $j\ge2$, after which we pass to the orthogonal of $v_1$ and $w_1$.

Multiplication by $m$ is étale on the semiabelian scheme $\cA^\sigma$, so the kernel of $[m]$ is étale over $X$ and has one branch through a central marking $\mathbf{c}=\delta(\zeta)$. Over the henselian local ring of $X_{k(\zeta)}$ at $P$, which suffices as closures commute with this base change, the coordinates $y_1,\dots,y_\sigma$ of this branch are the torsion points that lift $\chi_1(\zeta),\dots,\chi_\sigma(\zeta)$. Specialization is injective on such lifts \cite[2.2.3, 2.2.4]{SGA7IX}, and the $\chi_i(\zeta)$ generate a group isomorphic to $(\Z/m)^\sigma$, as the $\chi_i$ are part of a basis; so the $y_i$ do. They lie in the toric part, on which $\psi$ vanishes \cite[2.3, Thm~2.4, (2.5.2)]{SGA7IX}. The generic point of the branch is then a marking, and $\mathbf{c}$ lies in the closure of $Y^\circ_m$.
\end{proof}

\subsection{Height from one marked point}\label{sec:orbits-height}

Fix a projective embedding of a compactification of $\cA^\sigma$ over a neighborhood of $P$, an affine open $W\subseteq\cA^\sigma$ meeting the central torus in the complement of finitely many points, and coordinates $[1:w_1:\dots:w_M]$ on $W$ that include affine coordinates of an affine chart of $X$ at $P$, a uniformizer $x$ of $X$ at $P$ among them. A point of finite order of the central torus outside $W$ has bounded order, so there is $C_1$ such that every central marking of level $m\ge C_1$ lies in $W$. For a place $v$ of a number field containing the points, let $\lambda_v(y,y')=-\log\bigl(\max_{i,j}\lvert y_iy'_j-y_jy'_i\rvert_v/(\lVert y\rVert_v\lVert y'\rVert_v)\bigr)$, plus $\log 2$ at the archimedean places, where $\lVert\cdot\rVert_v$ is the largest absolute value of the coordinates, and let $n_v$ be the local degrees divided by the global degree. Heights of finite sets of algebraic numbers are as in \cref{sec:count-conv}; the height of a polynomial, or of a finite set of polynomials, is that of the set of its coefficients \cite[(1.4)]{KPS01}, and the height of a point of projective space is that of its coordinates scaled so that one of them is $1$.

We use the following bounds of effective elimination in a fixed number $n$ of variables. They are not stated in this form in \cite{KPS01}, which bounds the degree and height of the zero set and gives the arithmetic Nullstellensatz for polynomials without common zeros; we derive them from it, with constants that do not depend on the number field of definition, which we enlarge.

\begin{lemma}\label{lem:effective}
There is $\kappa\ge2$, depending only on $n$, with the following property. Let $D\ge1$ and $H\ge0$, let $\mathfrak{a}$ be generated by at most $D$ forms in $n$ variables of degree at most $D$ and height at most $H$, and let $V\subseteq\Qbar^n$ be its zero set, a cone. Then the irreducible components of $V$ are at most $(1+D)^\kappa$ in number and of degree at most $(1+D)^\kappa$. Each is cut out by at most $(1+D)^\kappa$ forms of degree at most $(1+D)^\kappa$ and height at most $(1+D)^\kappa(1+H)$, and each of dimension one is the line through a point of $\PP^{n-1}$ of height at most $(1+D)^\kappa(1+H)$. If a form of degree at most $D$ and height at most $H$ vanishes on $V$, then a power of it with exponent at most $(1+D)^\kappa$ is a combination of the generators of $\mathfrak{a}$ with coefficients that are forms of degree at most $(1+D)^\kappa$, the set of whose coefficients has height at most $(1+D)^\kappa(1+H)$.
\end{lemma}
\begin{proof}
Replacing $D$ by its integer part, we may assume that $D$ is an integer. We work on affine cones, and with polynomials, in $n$ variables; a polynomial vanishing on a cone has all its homogeneous parts vanishing there. Let $f_1,\dots,f_s$, $s\le D$, be the generators, and $H'\le DH$ the height of the set $\{f_1,\dots,f_s\}$. By Bézout's inequality \cite[\S1.2.1]{KPS01}, applied as in the proof of \cite[Cor.~2.10]{KPS01}, $\deg V\le D^n$, and \mbox{$h(V)\le nD^n(H'+2\log(n+1))$} \cite[Cor.~2.10]{KPS01}. Degrees and heights of varieties are nonnegative and additive on components \cite[\S\S1.2.1, 1.2.4]{KPS01}, so each component $V'$ has degree and height bounded by these.

Let $f_{V'}$ be a Chow form of $V'$, in groups of variables $U_i=(U_{i0},\dots,U_{in})$ for $0\le i\le r$, where $r=\dim V'$, scaled so that one of its coefficients is $1$. It is multihomogeneous of degree $\deg V'$ in each group, and it vanishes at $(\nu_0,\dots,\nu_r)$ exactly when the hyperplanes $\nu_{i0}x_0+\dots+\nu_{in}x_n=0$ have a common point on the closure $\overline{V'}$ of $V'$ in $\PP^n$ \cite[\S1.2.2]{KPS01}. Substitute $U_{i0}=-\sum_{j\ge1}U_{ij}x_j$ for every $i\le r$, so that all $r+1$ hyperplanes pass through $[1:x]$, and take the coefficients of the result as a polynomial in the $U_{ij}$, $j\ge1$. They vanish at every $x\in V'$. If $x\notin V'$, then $[1:x]\notin\overline{V'}$, the projection from $[1:x]$ maps $\overline{V'}$ onto a closed subset of $\PP^{n-1}$ of dimension $r\le n-1$, and $r+1$ general hyperplanes through $[1:x]$ have no common point on $\overline{V'}$; so some coefficient does not vanish at $x$. These coefficients, and hence their homogeneous parts, cut out $V'$. They are at most $(1+\deg V')^{2(n+1)^2}$ in number and of degree at most $(r+1)\deg V'$. The set of coefficients of $f_{V'}$ has height at most $h(V')+(r+1)\log(n+2)\deg V'$, by the definition of $h(V')$ \cite[\S1.2.4]{KPS01} with \cite[(1.2), Lemma~1.1]{KPS01}, and the substitution raises it by $O(\deg V')$ \cite[Lemma~1.2(c)]{KPS01}. When $V'$ is a line, spanned by $\xi$, its Chow form is $U_{00}\sum_jU_{1j}\xi_j-U_{10}\sum_jU_{0j}\xi_j$, whose coefficients are the $\pm\xi_j$, so $h([\xi])\le h(V')+2\log(n+2)$.

Let $f$ be a form of degree at most $D$ and height at most $H$ vanishing on $V$. If $f=0$ there is nothing to prove, so let $f\ne0$. The polynomials $f_1,\dots,f_s,1-wf$ have no common zero in $\Qbar^{n+1}$. Applied to integral multiples of them, \cite[Thm~3.6]{KPS01} shows that
\[
1=\sum_ig_if_i+g\cdot(1-wf)
\]
has a solution with $\deg g_i,\deg g\le M=4(n+1)(D+1)^{n+1}$; we use that theorem only for this degree. The identity is a consistent linear system for the coefficients of the $g_i$ and $g$, with at most $(M+D+2)^{n+1}$ equations, whose entries and right side are $0$, $\pm1$ and coefficients of the $f_i$ and of $\pm f$. Choose $\rho$ independent equations, $\rho$ the rank, and $\rho$ columns on which they have a nonsingular minor, and set the other unknowns to $0$. The solution of the selected equations, given by Cramer's rule, solves the whole system. At each place $v$ a $\rho\times\rho$ minor of the augmented matrix is at most $\mu_v^\rho$, times $\rho!$ at the archimedean places, where $\mu_v$ is the largest of $1$ and the absolute values at $v$ of the coefficients of $f_1,\dots,f_s,f$; so the set of coefficients of the $g_i$ and $g$ has height at most $\rho(H'+H)+\log\rho!$, with no dependence on the field. Write $g_i=\sum_{k\le M}g_{ik}w^k$, so that $\deg g_{ik}\le M-k$. Substituting $w=1/f$ and multiplying by $f^M$ gives
\[
f^M=\sum_iG_if_i,\qquad G_i=\sum_{k\le M}g_{ik}f^{M-k},
\]
with $\deg G_i\le M(D+1)$, and the set of coefficients of the $G_i$ has height at most \mbox{$\rho(H'+H)+\log\rho!+M(H+D\log(n+1))+\log(M+1)$} \cite[Lemma~1.2]{KPS01}. Replacing each $G_i$ by its homogeneous part of degree $M\deg f-\deg f_i$ makes the coefficients forms. All these bounds are at most $(1+D)^\kappa(1+H)$ for a suitable $\kappa$ depending only on $n$.
\end{proof}

Fix finitely many affine charts of $\cA^\sigma$ near $P$ covering the fibers, with rational formulas for doubling and for adding a point, chart changes included, and let $e_0\ge2$ be the largest degree of these formulas.

\begin{proposition}\label{prop:height-mark}
There are $B,B_\infty\ge1$, depending only on $X$, $\cA$, $P$, $\sigma$ and the choices fixed above, with the following property. Let $m\ge C_1$ be prime to $m_1$ and $\mathbf{c}$ a central marking of level $m$. For every $t\in X^\circ(\Qbar)$ and every marking $y\in W$ of level $m$ of $\cA_t$,
\begin{equation}\label{eq:height-mark}
h(t)\le C_2m^B\Bigl(1+\sum_vn_v\lambda_v(y,\mathbf{c})\Bigr).
\end{equation}
The markings of level $m$ outside $W$ lie over points $t$ with $h(t)\le C_2m^{B_\infty}$.
\end{proposition}

\begin{proof}
In this proof a quantity is \emph{polynomial in $m$} if it is at most $Cm^C$, with $C$ depending only on $X$, $\cA$, $P$, $\sigma$ and the choices fixed above; a fixed number of such bounds are composed below, so each is again polynomial in $m$. Let $Y$ be the closure of $Y^\circ_m$ in the projective space; it contains $\mathbf c$ by \cref{lem:marking}. Compute $[m]$ on $\cA^\sigma$ by at most $2\log_2m+1$ doublings and additions with the fixed formulas, carrying a common denominator. For a finite set of forms let $h_1$ be defined as their height $h$, but with the largest absolute value of a coefficient replaced at each archimedean place by the sum of the absolute values of the coefficients. Then $h\le h_1$, and as this sum is submultiplicative, a step takes forms of degree $d'$ whose set has $h_1$ at most $h'$ to forms of degree at most $e_0(d'+1)$ whose set has $h_1$ at most $e_0h'+h_0$, with $h_0$ fixed. As $(e_0+1)^{\log_2m}=m^{\log_2(e_0+1)}$, the condition $[m]x=0$, with the open conditions of a chart path valid at the generic point of $Y^\circ_m$, is given by $C$ forms of degree and height polynomial in $m$. As $[m]$ is étale and $Y^\circ_m$ is open and closed in its kernel over $X^\circ$, $Y$ is a component of their zero set. By \cref{lem:effective}, $\delta=\deg Y$ is polynomial in $m$, and $Y$ has set-theoretic equations whose number, degrees and heights are polynomial in $m$. The central marking $\mathbf c$ has height $O(1)$. Let $z_0$ be the uniformizer at $P$ among the coordinates of the chart of $X$, and fix an integer $j_1$, polynomial in $m$, larger than $\delta$ plus the numbers of test points needed below. For each integer $0\le j\le j_1$ the points of $Y$ with $z_0=j$ are components of a zero set to which \cref{lem:effective} applies, so they have height polynomial in $m$; we call them \emph{test points}. As $z_0$ is nonconstant on $Y$, all but at most $\delta$ values of $j$ give a test point, so there are more than the numbers needed below.

Choose a linear form $L_1$ vanishing at $\mathbf c$ and not at $y$, among the cross products of the coordinates with $\mathbf c$. Choose $L_2$ vanishing at $\mathbf c$ and at no other point of $Y\cap\{L_1=0\}$, among the combinations of such cross products with integer coefficients at most $\delta+1$, and let $L_0=x_0$. Then $\mu=[L_0:L_1:L_2]$ has no base point on $Y$ and $\mathbf c$ is its only point over $o=[1:0:0]$. Its image is a plane curve with an equation $F$ of degree $e\le\delta$ and height polynomial in $m$. To see this, evaluate the monomials of degree $e$ in the $L_i$ at more than $e\delta$ test points, and take minors. The values at one test point form a row whose height as a set is polynomial in $m$, and a minor with $\rho$ rows is at most $\rho!$, at the archimedean places only, times the product of the largest entries of its rows; so the maximal minors together have height at most the sum of the heights of their rows plus $\log\rho!$. We bound every matrix below in this way, row by row; all of them have size polynomial in $m$. Let $a=3(e+1)^2$. The forms of degree $a$ on the plane curve form a space of dimension $ae+1-(e-1)(e-2)/2$, and the scheme $F=X_1^a=0$ has length $ae$, of which at least $a$ is at $o$. So some form $P_0$ of degree $a$, not a multiple of $X_1^a$ modulo $F$, vanishes on the part of this scheme away from $o$; as the ideal $(F,X_1^a)$ is saturated and a power $ae$ of the maximal ideal at $o$ vanishes in its local ring there,
\begin{equation}\label{eq:pole-form}
X_i^{ae}P_0\in(F,X_1^a)\qquad(i=1,2).
\end{equation}
Solving~\eqref{eq:pole-form} by linear algebra, in a number of unknowns polynomial in $m$, with rows whose entries are $0$, $\pm1$ and coefficients of $F$, gives such a $P_0$: the solutions given by Cramer's rule with the free unknowns set to standard basis vectors span all solutions, so one of them is not a multiple of $X_1^a$ modulo $F$. It comes with the coefficients of the two memberships, of height polynomial in $m$. The function $f=P_0(L)/L_1^a$ on $Y$ is nonconstant with poles only at $\mathbf c$.

Every cross product $J$ of the coordinates with $\mathbf c$ vanishes on $Y\cap\{L_1=L_2=0\}=\{\mathbf c\}$. By \cref{lem:effective} a power $J^b$, with $b$ polynomial in $m$, is a combination of the equations of $Y$, $L_1$ and $L_2$ with coefficients of degree and height polynomial in $m$. At a representative of $y$ of norm $1$ at $v$, this bounds $\lvert J(y)\rvert_v^b$ by a local constant times $\max_{i=1,2}\lvert L_i(y)\rvert_v$, and~\eqref{eq:pole-form} bounds $\lvert f(y)\rvert_v\max_{i=1,2}\lvert L_i(y)\rvert_v^{ae}$ by a local constant. The local constants are $1$ at all but finitely many places, and by the heights of the combinations the weighted sum of their logarithms, the first ones counted $ae$ times, is polynomial in $m$. Taking the largest $J$, and as $abe$ is polynomial in $m$ and $h(\mathbf c)=O(1)$,
\[
h(f(y))\le Cm^C\Bigl(1+\sum_vn_v\lambda_v(y,\mathbf c)\Bigr).
\]

For an affine coordinate $z$ of the chart of $X$, the monomials $f^iz^j$, $i,j\le b'$, give sections on $Y$ of degree at most $(a+1)b'$, whose restrictions span at most $\delta(a+1)b'+1$ dimensions. For $b'=2\delta(a+1)+2$ there is therefore a nonzero relation $R(f,z)=0$ on $Y$. A section of degree $(a+1)b'$ that vanishes at more than $\delta(a+1)b'$ test points vanishes on $Y$, so $R$ is a solution of a linear system in $(b'+1)^2$ unknowns, each of whose rows, the values of all these sections at one test point, has height polynomial in $m$ as a set, so $R$ can be taken of height polynomial in $m$. Let $u$ be the monic greatest common divisor of the coefficients of $R$ as a polynomial in $z$, and write $R=u(f)R'$. As $f$ is nonconstant on $Y$, $u(f)\ne0$ in the function field of $Y$, so $R'(f,z)=0$ on $Y$; we replace $R$ by $R'$. As $u$ is monic, $\lvert u\rvert_v\ge1$ at every place, so Gelfond's inequality \cite[Lemma~1.2(d)]{KPS01}, applied at each place to $u$ and $R'$, raises the height by at most $4b'\log3$. The coefficients of $R$ as a polynomial in $z$ now have no common zero, and $f(y)$ is finite, as $L_1(y)\ne0$; so one of them does not vanish at $f(y)$, and
\begin{align*}
h(z(y))&\le h(R)+b'\bigl(h(f(y))+\log2\bigr)+\log2\\
&\le Cm^C\Bigl(1+\sum_vn_v\lambda_v(y,\mathbf c)\Bigr).
\end{align*}
As the coordinates $z$ embed the chart, this gives~\eqref{eq:height-mark} for $t$ in it, for a suitable $B$, and the finitely many points of $X^\circ$ outside the chart have height $O(1)$.

For the last assertion, let $z=(z_1,\dots,z_q)$ be the coordinates of the chart of $X$ among the $w_i$, and $\Gamma\subseteq\PP^M\times\PP^q$ the closure of the set of points $(y,[1:z(y)])$ with $y\in Y\cap W$. In the Segre embedding it is a component of the zero set of the equations of $Y$ and the forms that express each $z_k$ as a coordinate of $W$, so by \cref{lem:effective} it has set-theoretic equations of degree and height polynomial in $m$. Let $t\in X^\circ(\Qbar)$ lie in the chart and $y\in\cA^\sigma_t\setminus W$ be a marking of level $m$. The graph of $Y^\circ_m\to X^\circ$ over the chart is irreducible by \cref{lem:marking}, and its part over $W$ is a nonempty open subset, as $Y\cap W$ is a nonempty open subset of $Y$, containing $\mathbf c$, and $Y^\circ_m$ is dense in $Y$. The point $(y,[1:z(t)])$ lies in $\Gamma$, outside $W\times\PP^q$. As $W$ is open in the compactification, the points of $\Gamma$ outside $W\times\PP^q$ are cut out on $\Gamma$ by fixed equations, and they are finitely many, so by \cref{lem:effective} again they have height polynomial in $m$.
\end{proof}

\subsection{Separation near the central torus}\label{sec:orbits-separation}

\begin{lemma}\label{lem:separation}
Let $S$ be a finite set of places of $k$. There is $C_3$ with the following property. Let $m\ge C_3$, let $y$ and $y'$ be markings of level $m$ of $\cA_t$ that lie in $W$, for some $t\in X^\circ(\Qbar)$, let $\mathbf{c}=\delta(\zeta)$ and $\mathbf{c}'=\delta(\zeta^i)$ be central markings of level $m$, and let $w$ be a place above $S$ of a number field containing $k(t)$, $\zeta$ and the coordinates of $y$ and $y'$, archimedean or of residue characteristic prime to $m$. If $\lambda_w(y,\mathbf{c})\ge C_3m^{C_3}$ and $\lambda_w(y',\mathbf{c}')\ge C_3m^{C_3}$, then $y'=[i]y$.
\end{lemma}

\begin{proof}
Compute $z=[i]y-y'$ in the group scheme $\cA^\sigma$ by $O(\log m)$ doublings and additions and one inversion, along the same charts as $[i]\mathbf{c}-\mathbf{c}'$, which is the identity of $\cA^\sigma_P$. The points $\delta(\zeta^j)$ of the central torus have bounded height and degree $O(m)$, so by the product formula every nonzero denominator or open condition of the formulas at them has $\log\lvert\cdot\rvert_w\ge-O(m)$, and their coordinates have $\log\lvert\cdot\rvert_w\le O(m)$. Hence points within $\exp(-C'm)$ of them stay in the domains of the formulas, and each step multiplies the distance to the central computation by at most $\exp(C'm)$. If $C_3$ is large, the proximity hypotheses, which give affine distances at most $\exp(-C_3m^{C_3}+O(m))$, imply that $z$ is within $\exp(-C_3m^{C_3}/2)$ of the identity, in the fiber over $t$, which is near $P$.

Fix local analytic coordinates at the identity section of $\cA^\sigma$ near $P$, over the completion of an algebraic closure of $k_{w_0}$ for each $w_0\in S$; in them the group law is $X+Y+O(\lVert X\rVert\lVert Y\rVert)$ uniformly in the base. At a finite place with $\lvert m\rvert_w=1$, a point $X\ne0$ near $0$ has $\lVert[m]X-mX\rVert<\lVert X\rVert=\lVert mX\rVert$, so $[m]X\ne0$. At an archimedean place, if $\lVert X\rVert<c'/m$ then by induction $\lVert[j]X\rVert\le2j\lVert X\rVert$ for $j\le m$ and $\lVert[m]X-mX\rVert\le C'm^2\lVert X\rVert^2<m\lVert X\rVert$ for small $c'$, so again $[m]X\ne0$. As $[m]z=0$, $z=0$, and $y'=[i]y$.
\end{proof}

\subsection{The orbit bound}\label{sec:orbits-proof}

Fix a proper model of $X$ over the ring of integers of $k$, as in \cref{sec:intro-orbits}, and a finite set $S$ of places of $k$, containing the archimedean ones, so large that the following hold over the ring $\cO_S$ of $S$-integers. The chart of $X$ at $P$ is the generic fiber of an affine open $\mathcal{U}$ of the model that contains the closure of $P$, and its affine coordinates generate the coordinate ring of $\mathcal{U}$. Over $\mathcal{U}$, $\cA$ extends to a smooth separated commutative group scheme of finite type with connected fibers, again written $\cA$, whose restriction to the closure of $P$ is an extension of an abelian scheme by a split torus of rank $a$, and $\delta$ extends to a closed immersion of $\mathbb{G}_m$ into the restriction of $\cA^\sigma$ to the closure of $P$. Finitely many affine opens $\mathcal{V}_j$ of $\cA^\sigma$, each with finitely many coordinates that generate its coordinate ring, cover the image of $\delta$. For each $j$, the intersection of $W$ with the generic fiber of $\mathcal{V}_j$ is covered by finitely many principal opens $\{G\ne0\}$ of $W$, on each of which every coordinate of $\mathcal{V}_j$ is a quotient $A/B$, where $G$, $A$ and $B$ are polynomials in $w_1,\dots,w_M$ over $\cO_S$ and $B$ is a power of $G$. Let $D$ run through the finite list of these polynomials $G$, $A$ and $B$, let $d_0$ be the largest of their degrees, and let $m_0$ be the product of $m_1$ and the residue characteristics of the finite places in $S$. Such an $S$ exists by spreading out.

Let $y$ be a marking of $\cA_t$, $\mathbf{c}$ a central marking of the same level, $K$ a number field containing $k(t)$ and the coordinates of $y$ and $\mathbf{c}$, and $v$ a finite place of $K$ above a place outside $S$, with valuation ring $\cO_v$. A root of unity is a unit, so $\mathbf{c}$ extends through $\delta$ to a point of $\cA^\sigma$ over $\cO_v$. We say that $y$ \emph{reduces to $\mathbf{c}$ at $v$} if $y$ extends to a point of $\cA^\sigma$ over $\cO_v$ whose reduction, a point over the residue field of $v$, is equal to that of $\mathbf{c}$. Then the point of $\mathcal{U}$ under it extends $t$ and has the closed point of $P$, so $t$ reduces to $P$ at $v$, and $y_1,\dots,y_\sigma$ extend to sections of the pullback of $\cA$ along this point, with reductions in the torus of its closed fiber.

\begin{proposition}\label{prop:proximity}
There are $c_1>0$ and $C_4$ with the following property. Let $t\in X^\circ(\Qbar)$ with $h(t)\ge C_4$, let $m\le h(t)^{c_1}$ be prime to $m_0$, and let $L\supseteq k(t)$ be a finite extension. Let $\mathcal{Y}$ be a set of markings of level $m$ of $\cA_t$, stable under $\Gal(\Qbar/L)$ and under units, none of which reduces to a central marking at a finite place above a place outside $S$. Then $\mathcal{Y}$ consists of at most $C_4+n$ classes under $\Gal(\Qbar/L)$ and units, where $n$ is the number of places $w$ of $L$ above $S$ such that $\lvert z(t)-z(P)\rvert_w\le\exp(-h(t)^{1/2}/2)$ for every affine coordinate $z$ of the chart of $X$ at $P$. In particular there are at most $C_4+\lvert S\rvert[L:k]$ classes.
\end{proposition}

\begin{proof}
There are boundedly many markings of level $m<\max(C_1,C_3)$, so let $m$ be at least this large. Write $h=h(t)$, fix a central marking $\mathbf{c}=\delta(\zeta)$ of level $m$, which lies in $W$, and a finite Galois extension $K$ of $L$ containing $\zeta$ and the coordinates of the markings in $\mathcal{Y}$. Write $\mathbf{c}$ and the points of $W$ with first coordinate $1$. The coordinates of $\mathbf{c}$ are the values at $\zeta$ of fixed rational functions, so $h(\mathbf{c})\le C_5$, and $h(D(\mathbf{c}))\le C_5$ for every $D$ in the list with $D(\mathbf{c})\ne0$. Let $y\in\mathcal{Y}$. By \cref{prop:height-mark} a marking of level $m$ outside $W$ lies over a point of height at most $C_2m^{B_\infty}\le C_2h^{c_1B_\infty}$, which is less than $h$ if $c_1B_\infty<1$ and $h$ is large; so $y\in W$.

\emph{A place outside $S$.} For a finite place $v$ of $K$ above a place outside $S$ put
\begin{equation}\label{eq:Ev}
E_v=(d_0+1)\log\lVert\mathbf{c}\rVert_v+\sum_{D(\mathbf{c})\ne0}\log^+\lvert D(\mathbf{c})\rvert_v^{-1},\qquad\varepsilon_v=\prod_{D(\mathbf{c})\ne0}\min\bigl(1,\lvert D(\mathbf{c})\rvert_v\bigr).
\end{equation}
By the product formula $\sum_vn_vE_v\le(d_0+1)h(\mathbf{c})+\sum_Dh(D(\mathbf{c}))\le C_6$. We claim that $\lambda_v(y,\mathbf{c})\le E_v$. Suppose not, and write $\lambda=\lambda_v(y,\mathbf{c})$ and $R=\lVert\mathbf{c}\rVert_v\ge1$. The minors with the first coordinate give $\lvert y_i-c_i\rvert_v\le\lVert y\rVert_vRe^{-\lambda}$ for all $i$. If $\lVert y\rVert_v>R$, a coordinate with $\lvert y_i\rvert_v=\lVert y\rVert_v$ has $\lvert y_i-c_i\rvert_v=\lVert y\rVert_v$, so $\lambda\le\log R\le E_v$, contrary to the assumption. Hence $\lVert y\rVert_v\le R$ and $\lvert y_i-c_i\rvert_v\le R^2e^{-\lambda}$. A polynomial $D$ of the list has $v$-integral coefficients and degree at most $d_0$, so
\[
\lvert D(y)-D(\mathbf{c})\rvert_v\le R^{d_0-1}\max_i\lvert y_i-c_i\rvert_v\le R^{d_0+1}e^{-\lambda}<\varepsilon_v .
\]
The closed point of the extension of $\mathbf{c}$ over $\cO_v$ lies in some $\mathcal{V}_j$. Then $\mathbf{c}$ lies in the generic fiber of $\mathcal{V}_j$, with $v$-integral coordinates, and in one of the principal opens $\{G\ne0\}$ attached to $\mathcal{V}_j$. As $\varepsilon_v\le\lvert G(\mathbf{c})\rvert_v$, we get $\lvert G(y)\rvert_v=\lvert G(\mathbf{c})\rvert_v$, and likewise $\lvert B(y)\rvert_v=\lvert B(\mathbf{c})\rvert_v$ for the denominators. Then $y$ lies in this open, and for each coordinate $A/B$ of $\mathcal{V}_j$,
\[
\frac{A(y)}{B(y)}-\frac{A(\mathbf{c})}{B(\mathbf{c})}=\frac{A(y)-A(\mathbf{c})-\frac{A(\mathbf{c})}{B(\mathbf{c})}\bigl(B(y)-B(\mathbf{c})\bigr)}{B(y)}
\]
has absolute value less than $\varepsilon_v/\lvert B(\mathbf{c})\rvert_v\le1$, as $\lvert A(\mathbf{c})/B(\mathbf{c})\rvert_v\le1$. The coordinates of $y$ in $\mathcal{V}_j$ are $v$-integral and congruent to those of $\mathbf{c}$ modulo the maximal ideal, and $y$ extends to a point of $\mathcal{V}_j$ over $\cO_v$ with the same reduction as $\mathbf{c}$ over the residue field: it reduces to $\mathbf{c}$ at $v$, which is excluded.

\emph{A place above $S$.} By the claim and~\eqref{eq:height-mark},
\[
\sum_{w\mid S}n_w\lambda_w(y,\mathbf{c})\ge\frac{h}{C_2m^B}-1-C_6 .
\]
The weights $n_w$ of the places of $K$ above $S$ have sum at most $\lvert S\rvert$, so one of these places has $\lambda_w(y,\mathbf{c})\ge(h/(C_2m^B)-1-C_6)/\lvert S\rvert$, which is at least $h^{1/2}$ if $c_1B\le1/4$ and $h$ is large. The coordinates of $\mathbf{c}$ have height at most $C_5$ and lie in $k(\zeta)$, of degree at most $[k:\Q]m$, so $\log\lVert\mathbf{c}\rVert_w\le C_7m$, and $h^{1/2}\ge\log(4\lVert\mathbf{c}\rVert_w)$ if $c_1<1/2$ and $h$ is large. Then the minors with the first coordinate give $\lVert y\rVert_w\le2\lVert\mathbf{c}\rVert_w$, as above and with the triangle inequality at an archimedean place, and $\lvert y_i-c_i\rvert_w\le4\lVert\mathbf{c}\rVert_w^2e^{-\lambda_w(y,\mathbf{c})}$ for all $i$. The coordinates of the chart of $X$ are among the $w_i$, with the values $z(t)$ at $y$ and $z(P)$ at $\mathbf{c}$. So \mbox{$\lvert z(t)-z(P)\rvert_w\le\exp(2C_7m+\log4-h^{1/2})\le\exp(-h^{1/2}/2)$}, and the place of $L$ under $w$ is one of the $n$ places counted.

\emph{The count.} Choose in each class of $\mathcal{Y}$ a marking $y$ and a place $w$ of $K$ above $S$ with $\lambda_w(y,\mathbf{c})\ge h^{1/2}$. Suppose that two classes, with $(y,w)$ and $(y',w')$, give the same place of $L$. Some $\tau\in\Gal(K/L)$ carries $w'$ to $w$, so $\lambda_w(\tau y',\tau\mathbf{c})=\lambda_{w'}(y',\mathbf{c})\ge h^{1/2}$. Here $\tau y'$ is a marking of $\cA_t$, as $\tau$ fixes $t$, and $\tau\mathbf{c}$ is a central marking, as $\delta$ is defined over $k$. The residue characteristic of $w$ is prime to $m$, as $m$ is prime to $m_0$, and $h^{1/2}\ge C_3m^{C_3}$ if $c_1C_3<1/2$ and $h$ is large. By \cref{lem:separation}, $\tau y'=[i]y$ for a unit $i$, so the two classes coincide. Hence there are at most $n$ classes, and a place of $k$ has at most $[L:k]$ places of $L$ above it.
\end{proof}

\begin{proof}[Proof of \cref{thm:orbits}]
Here $a=\sigma=1$, the markings of level $m$ are the points of exact order $m$, and their classes under units are the cyclic subgroups of order $m$. Take $S$ and $m_0$ as above and $c=c_1$, let $t$ be as in the theorem with $h(t)\ge C_4$, and let $m\le h(t)^{c_1}$ be prime to $m_0$. If a point of exact order $m$ of $\cA_t$ reduced to a central marking at a finite place $v$ above a place outside $S$, then $t$ would reduce to $P$ at $v$, hence at the place of $k(t)$ under $v$, which is excluded. By \cref{prop:proximity} the cyclic subgroups of order $m$ fall into at most $C_4+\lvert S\rvert[L:k]$ orbits under $\Gal(\Qbar/L)$. The action of $\Gal(\Qbar/k(t))$ on $\End(\cA_{t,\Qbar})$, a lattice of rank at most $4g^2$, factors through a finite group that embeds in $\mathrm{GL}_{4g^2}(\Z/3)$, as the kernel of reduction modulo $3$ is torsion-free; so $[L:k(t)]$ is bounded, and $[L:k]\le[L:k(t)]\,d$.

If the torus of $\cA_P$ is not split over $k$, let $k'$ be a finite extension of $k$ that splits it, and apply the above to the base changes of $X$, $\cA$ and the model of $X$ to $k'$ and $\cO_{k'}$. The conditions on $S$ in \cref{sec:orbits-proof} persist when $S$ is enlarged, so we may take for the set of places of $k'$ there the set $S'$ of all places above a finite set $S$ of places of $k$, and we take $m_0$, $c$ and $C$ as above for $S'$; the residue characteristics of $S'$ are those of $S$. Let $t$ be as in the theorem for this $S$, and $v$ a finite place, above a place of $k'$ outside $S'$, of a number field containing $k'(t)$. Then $v$ lies above a place of $k$ outside $S$, and if $t$ reduced to $P$ at $v$ for the model over $\cO_{k'}$, it would reduce to $P$ at the place of $k(t)$ under $v$ for the model over $\cO_k$, to which the first maps. The argument above therefore applies over $k'$ with $Lk'\supseteq k'(t)$ in place of $L$, and gives at most $C_4+\lvert S'\rvert[Lk':k']\le C_4+[k':k]\,\lvert S\rvert\,[L:k]$ orbits under $\Gal(\Qbar/Lk')$. Each orbit under $\Gal(\Qbar/L)$ is a union of these, so there are at most $C_4+[k':k]\,\lvert S\rvert\,[L:k(t)]\,d$ of them, with $[L:k(t)]$ bounded as above.
\end{proof}

\section{Four tests}\label{sec:tests}

We give four tests on markings of prime level $\ell$. A marking passes each of them if it reduces to a central marking at a place outside $S$ whose residue characteristic is not $\ell$; at a place above $\ell$ the tests give no such implication, as a primitive $\ell$-th root of unity reduces to $1$ there. We bound with \cref{prop:proximity} the classes of markings that fail at two primes. Keep the notation of \cref{sec:orbits}: $P\in X(k)$ is a point at which $\cA_P$ has torus rank $a\ge1$, with $S$ and $m_0$ as in \cref{sec:orbits-proof}, and $\sigma\in\{1,2\}$ with $\sigma\le a$.

\subsection{The toric part}\label{sec:tests-frames}

\begin{lemma}\label{lem:toric}
Let $A$ be a principally polarized abelian variety with semistable reduction over a finite extension $K_w$ of $\Q_p$, let $\ell\ne p$, let $T=T_\ell(A)$, and let $T^{\mathrm{tor}}\subseteq T$ be its toric part and $I$ the inertia group.
\begin{enumerate}
\item\label{lem:toric-a} $T^{\mathrm{tor}}=(T^I)^\perp\subseteq T^I$, and $T^{\mathrm{tor}}$ is saturated and isotropic.
\item\label{lem:toric-b} Every endomorphism of $A$ over $K_w$ preserves $T^{\mathrm{tor}}$.
\item\label{lem:toric-c} The image of $I$ in $\operatorname{Aut}(T)$ contains $1+N$ with $N^2=0$ and $N(T\otimes\Q_\ell)=T^{\mathrm{tor}}\otimes\Q_\ell$.
\item\label{lem:toric-d} A point of order $\ell$ of $A$ that extends, over the integers of a finite extension of $K_w$, to the identity component of the Néron model with reduction in its torus lies in $T^{\mathrm{tor}}/\ell T^{\mathrm{tor}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{lem:toric-a} The fixed part is $T^I$ \cite[Prop.~2.2.5]{SGA7IX}, the toric part is $T^I\cap(T^I)^\perp$ \cite[Thm~2.4(a), 2.1.11]{SGA7IX}, and semistability means $T^{\mathrm{tor}}=(T^I)^\perp$ \cite[Prop.~3.5]{SGA7IX}. As an intersection of saturated submodules $T^{\mathrm{tor}}$ is saturated, and $\psi(T^{\mathrm{tor}},T^{\mathrm{tor}})\subseteq\psi((T^I)^\perp,T^I)=0$. \labelcref{lem:toric-b} An endomorphism $f$ over $K_w$ and its Rosati adjoint commute with $I$, so they preserve $T^I$, and $f$ preserves $(T^I)^\perp$. \labelcref{lem:toric-c} By \cite[Cor.~3.5.2]{SGA7IX}, $I$ acts through a quotient isomorphic to $\Z_\ell(1)$, whose generator acts by $1+N$ with $N^2=0$, so $\ker N=T^I$. As $\ell\ne p$, inertia fixes the $\ell$-power roots of unity and preserves $\psi$, so $\psi(Nx,y)=0$ for $y\in T^I$, and $N(T)\otimes\Q_\ell\subseteq T^{\mathrm{tor}}\otimes\Q_\ell$, with equality by ranks. \labelcref{lem:toric-d} This is the definition of the toric part \cite[2.2, 2.3]{SGA7IX}, as the identity component of the Néron model commutes with finite extensions \cite[Cor.~3.3]{SGA7IX}.
\end{proof}

\subsection{The orbit bound for markings that fail twice}\label{sec:tests-orbits}

Let $t\in X^\circ(\Qbar)$, $d=[k(t):\Q]$, and $L\supseteq k(t)$ the field of definition of the endomorphisms of $\cA_t$. For a prime $\ell$, a set $\mathcal{T}_\ell$ of markings of level $\ell$ of $\cA_t$ is a \emph{test} if it is stable under $\Gal(\Qbar/L)$ and under units, and no marking in it has all its points in the toric part at a place of reduction to $P$. Here a place of reduction to $P$ is a finite place of a number field containing $L$ and the coordinates of the marking, above a place of $k$ outside $S$, of residue characteristic different from $\ell$, at which $t$ reduces to $P$. There $\cA_t$ has semistable reduction, the identity component of its Néron model is the pullback of $\cA$ along $t$ \cite[Prop.~3.2]{SGA7IX}, and its toric part has rank $a$. A marking of level $m$ \emph{fails} at $\ell\mid m$ if its $\ell$-component lies in $\mathcal{T}_\ell$.

\begin{proposition}\label{prop:frames}
There are $c,C>0$ with the following property. Let $t\in X^\circ(\Qbar)$ with $h(t)\ge C$, let $m\le h(t)^c$ be prime to $m_0$, and choose tests at the primes of $m$. Then the markings of level $m$ of $\cA_t$ that fail at two or more primes fall into at most $Cd$ classes under $\Gal(\Qbar/L)$ and units.
\end{proposition}

\begin{proof}
Take $c=c_1$ of \cref{prop:proximity}, and let $\mathcal{Y}$ be the set of markings of level $m$ of $\cA_t$ that fail at two or more primes; it is stable under $\Gal(\Qbar/L)$ and units, as the tests are. Suppose that some $y\in\mathcal{Y}$ reduces to a central marking at a finite place $v$, above a place outside $S$, of a number field containing $L$ and the coordinates of $y$. One of the two primes at which $y$ fails, say $\ell$, is not the residue characteristic of $v$. As $t$ reduces to $P$ at $v$, this is a place of reduction to $P$ for $\ell$. Each point of the $\ell$-component of $y$ extends to the identity component of the Néron model with reduction in its torus, so it lies in the toric part by \cref{lem:toric}\labelcref{lem:toric-d}, which contradicts the definition of a test. \Cref{prop:proximity} therefore applies to $\mathcal{Y}$ and gives at most $C_4+\lvert S\rvert[L:k]$ classes, with its constant $C_4$, and $[L:k]$ is at most a constant times $d$, as in the proof of \cref{thm:orbits}.
\end{proof}

\subsection{The tests}\label{sec:tests-tests}

\begin{lemma}\label{lem:no-square}
Let $\mathfrak{b}\subsetneq\mathfrak{sp}(V_\C)$ be a semisimple subalgebra acting irreducibly on $V_\C$, and for $u,w\in V_\C$ let $uw$ be $x\mapsto\psi(u,x)w$ and $u^2=uu$. Then $\mathfrak{b}$ contains no $u^2\ne0$.
\end{lemma}

\begin{proof}
Suppose $u^2\in\mathfrak{b}$ with $u\ne0$. The orbit of $u$ under the connected group of $\mathfrak{b}$ spans $V_\C$, pairs of orbit vectors with nonzero pairing are dense in the product of the orbit with itself, and $[u^2,w^2]$ is a nonzero multiple of $uw+wu$ for such a pair, so $\mathfrak{b}$ contains all $uw+wu$ with $u,w$ in the orbit, and these span $\mathfrak{sp}(V_\C)$.
\end{proof}

\begin{lemma}\label{lem:tests}
Assume $g\ge3$. Let $t\in X^\circ(\Qbar)$, and let $\ell$ be a prime larger than a constant depending only on $g$, not dividing a fixed integer. In each of the following cases there is a test $\mathcal{T}_\ell$, for markings with the given $\sigma$, such that some marking of level $\ell$ lies in $\mathcal{T}_\ell$ and some does not.
\begin{enumerate}
\item\label{lem:tests-a} $a=1$, $\sigma=1$, and $\cA_t$ is not geometrically simple.
\item\label{lem:tests-b} $a\ge2$, $\sigma=2$, and $\End(\cA_{t,\Qbar})\ne\Z$.
\item\label{lem:tests-c} $\sigma=1$, and some endomorphism of $\cA_{t,\Qbar}$ is not fixed by the Rosati involution.
\item\label{lem:tests-d} $\sigma=1$, $\End(\cA_{t,\Qbar})=\Z$, and the Mumford--Tate group of $\cA_t$ is not $\GSp_{2g}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $T=T_\ell(\cA_t)$ and $\bar T=T/\ell T$. At a place of reduction to $P$ the toric part $T^{\mathrm{tor}}$ is preserved by the endomorphisms, defined over $L$, by \cref{lem:toric}\labelcref{lem:toric-b}. Every condition below is stable under $\Gal(\Qbar/L)$ and units.

\labelcref{lem:tests-a} Let $e$ be a nontrivial idempotent of $\End^0(\cA_{t,\Qbar})$, for instance the projection onto a proper abelian subvariety along its complement for the polarization. Let $\mathcal{T}_\ell$ be the set of vectors outside the reductions of the two saturated lattices $T\cap\ker e$ and $T\cap\ker(1-e)$, which do not depend on the denominators of $e$. As $a=1$, $T^{\mathrm{tor}}$ has rank one, and $T^{\mathrm{tor}}\otimes\Q_\ell$ is stable under $e$, so it lies in $\ker e$ or $\ker(1-e)$, and $T^{\mathrm{tor}}$ in one of the two saturated lattices. Both reductions are proper subspaces of $\bar T$, so both outcomes occur.

\labelcref{lem:tests-b} Let $f$ be a nonscalar endomorphism. Subtracting a diagonal entry of its matrix in a $\Z_\ell$-basis of $T$ and dividing by the largest power of $\ell$ dividing all entries gives \mbox{$f_\ell\in(\Q_\ell+\Q_\ell f)\cap\End_{\Z_\ell}(T)$}, nonscalar modulo $\ell$, since it has a diagonal entry $0$ and a unit entry. As $f$ preserves $T^{\mathrm{tor}}\otimes\Q_\ell$, so does $f_\ell$, and $f_\ell(T^{\mathrm{tor}})\subseteq T\cap(T^{\mathrm{tor}}\otimes\Q_\ell)=T^{\mathrm{tor}}$ because $T^{\mathrm{tor}}$ is saturated. Let $\mathcal{T}_\ell$ be the set of markings $(v_1,v_2)$ with $\psi(v_1,f_\ell v_2)\ne0$. As $T^{\mathrm{tor}}$ is isotropic and stable under $f_\ell$, markings with both points in the toric part are not in $\mathcal{T}_\ell$. Choose $v_2$ with $f_\ell v_2\notin\mathbb{F}_\ell v_2$; then $v_1\mapsto\psi(v_1,f_\ell v_2)$ is a nonzero form on $v_2^\perp$ whose kernel and complement both contain vectors independent of $v_2$, as the kernel has dimension $2g-2$.

\labelcref{lem:tests-c} Let $\beta=f-f^\dagger\ne0$ for an endomorphism $f$ and its Rosati adjoint $f^\dagger$. The form $\psi(x,\beta y)$ is symmetric and nonzero, and we divide the quadratic form $\psi(v,\beta v)$ on $T$ by the largest power of $\ell$ dividing its coefficients. Let $\mathcal{T}_\ell$ be the set of $v$ at which it is nonzero modulo $\ell$. It vanishes on $T^{\mathrm{tor}}$, which is isotropic and stable under $\beta$.

\labelcref{lem:tests-d} Let $\mathfrak{m}\subsetneq\mathfrak{gsp}(V)$ be the Lie algebra of the Mumford--Tate group, $V=H_1(\cA_t(\C),\Q)$, and $\mathfrak{b}$ its derived algebra. The trace form is nondegenerate on $\mathfrak{m}$, and we let $P_\mathfrak{m}$ be the trace-orthogonal projection of $\End(V)$ onto $\mathfrak{m}$. For $v\in V$ let $v^2\in\mathfrak{sp}(V)$ be $x\mapsto\psi(v,x)v$, and put $Q(v)=\operatorname{Tr}(P_\mathfrak{m}(v^2)v^2)$. As $\End(\cA_{t,\Qbar})=\Z$, $\mathfrak{b}$ acts irreducibly on $V_\C$ and the center of $\mathfrak{m}$ acts by scalars, so $P_\mathfrak{m}(v^2)$ lies in $\mathfrak{b}$. We show that $Q\ne0$. By \cref{lem:no-square}, $\mathfrak{b}$ contains no $u^2\ne0$. Let $x,y$ be weight vectors of weights $\lambda$ and $-\lambda$ with $\lambda$ highest and $\psi(x,y)=1$. If $2\lambda$ were a root, its root vector would carry $y$ to a multiple of $x$ and kill the other weight spaces, so it would be a multiple of $x^2$. By weights $P_\mathfrak{m}(x^2)=P_\mathfrak{m}(y^2)=0$, and $P_\mathfrak{m}(xy+yx)$ is a nonzero element of a Cartan subalgebra of $\mathfrak{b}$ dual to $-2\lambda$ for the trace form, which is positive definite on the real span of the coroots. Hence $Q(x+y)=\operatorname{Tr}(P_\mathfrak{m}(xy+yx)^2)\ne0$.

Transfer $Q$ to $V_\ell=T\otimes\Q_\ell$. The Mumford--Tate group is the pointwise stabilizer of the Hodge tensors. In each tensor construction separately, the polarization and the Künneth formula identify the Hodge tensors with Hodge classes in a Galois-stable summand of the cohomology of a fixed power of $\cA_{t,\Qbar}$. These are absolute Hodge classes \cite[Main Thm~2.11 and Prop.~2.9(a), (b)]{Deligne82}, so $\Gal(\Qbar/L)$ preserves the set of their $\ell$-adic realizations. Hence it normalizes their common pointwise stabilizer over all constructions, and its Lie algebra $\mathfrak{m}\otimes\Q_\ell$. For $u$ in this Galois group, $(uv)^2=\chi_{\mathrm{cyc}}(u)\,u\,v^2u^{-1}$, where $\chi_{\mathrm{cyc}}$ is the $\ell$-adic cyclotomic character, so the trace is invariant and $Q(uv)=\chi_{\mathrm{cyc}}(u)^2Q(v)$. At a place of reduction to $P$ inertia preserves $\psi$ and $\mathfrak{m}\otimes\Q_\ell$, so $Q(w+jNw)=Q(w)$ for all integers $j$ with $N$ as in \cref{lem:toric}\labelcref{lem:toric-c}, and the coefficient of $j^4$ gives $Q(Nw)=0$, so $Q$ vanishes on $T^{\mathrm{tor}}$. Divide $Q$ on $T$ by the largest power of $\ell$ dividing its coefficients, and let $\mathcal{T}_\ell$ be the set of $v$ at which it is nonzero modulo $\ell$.

In~\labelcref{lem:tests-c,lem:tests-d} the reduced form has a unit coefficient and degree less than $\ell$ in each variable, so it does not vanish on $\bar T$; and in $2g>4$ variables it has a zero other than $0$, by the Chevalley--Warning theorem. Both outcomes therefore occur.
\end{proof}

\section{Codimension and real multiplication}\label{sec:albert}

\begin{lemma}\label{lem:codim}
Let $g\ge3$ and let $s\in\cA_g(\C)$ lie on a proper special subvariety. Then $\codim\langle s\rangle\ge2$.
\end{lemma}

\begin{proof}
The orbit of a period point of $s$ under $M_s(\R)^+$ has tangent space $\mathfrak{m}_s^{-1,1}$ and dimension $\dim\langle s\rangle$, as in the proof of \cref{lem:incidence}\labelcref{lem:incidence-b}. Write $V=H_1(A_s,\Q)$, with the Hodge conventions of \cref{sec:count-siegel}. As $\psi$ pairs $V^{-1,0}$ perfectly with $V^{0,-1}$, an element $X\in\mathfrak{sp}^{-1,1}$ is determined by the symmetric bilinear form $\beta_X(u,w)=\psi(Xu,w)$ on $V^{0,-1}$, and this identifies $\mathfrak{sp}^{-1,1}$ with the space of these forms, of dimension $g(g+1)/2$. Every $X\in\mathfrak{m}_s^{-1,1}$ commutes with $\End^0(A_s)$.

Suppose $\End^0(A_s)$ has a nonscalar element $f$ fixed by the Rosati involution. It is self-adjoint for the positive form $\psi(\cdot,J\cdot)$, $J$ the complex structure, so it is semisimple with real eigenvalues, and $V^{0,-1}=E_1\oplus E_2$ with $E_1,E_2\ne0$ sums of eigenspaces with disjoint sets of eigenvalues. If $X$ commutes with $f$, then $\beta_X(E_1,E_2)=0$, as $\psi$ pairs distinct eigenspaces of $f$ to zero. The codimension is then at least $\dim E_1\dim E_2\ge g-1$, as in \cite[Prop.~1.7(ii)]{DO23} for PEL type. If every Rosati-fixed element is scalar but $\End^0(A_s)\ne\Q$, there is $\beta\ne0$ with $\beta^\dagger=-\beta$, and $\beta^2$ is a negative scalar. Its eigenspaces $E_\pm$ in $V^{0,-1}$ are isotropic for $\beta_X$ when $X$ commutes with $\beta$, so the codimension is at least $g(g+1)/2-\dim E_+\dim E_-\ge2$. Finally let $\End(A_s)=\Z$, and suppose $\codim\langle s\rangle\le1$. The commutant of $M_s$ in $\End(V)$ is $\End^0(A_s)=\Q$, so $V_\C$ is irreducible under $\mathfrak{m}_s$, its center acts by scalars, and the complexification of its derived algebra $\mathfrak{b}$ acts irreducibly on $V_\C$; and $\mathfrak{b}\otimes\C\ne\mathfrak{sp}(V_\C)$, as $s$ lies on a proper special subvariety. The forms of rank one, $\lambda\otimes\lambda$ with $\lambda$ a linear form on $V^{0,-1}$, make up a cone of dimension $g$ in the space of forms. A subspace of codimension at most one is the kernel of a linear form on that space, which restricts to a quadratic form in $\lambda$, and as $g\ge2$ this has a zero $\lambda\ne0$. Then $\mathfrak{m}_s^{-1,1}$ contains some $X$ with $\beta_X$ of rank one. As $V^{-1,0}$ is isotropic and every linear form on $V^{0,-1}$ is $\psi(u,\cdot)$ for some $u\in V^{-1,0}$, this $X$ is $u^2$ for some nonzero $u\in V^{-1,0}$. The decomposition of $\mathfrak{m}_s$ into its center and $\mathfrak{b}$ is one of Hodge structures, and the center lies in $\mathfrak{m}_s^{0,0}$, as it commutes with the Hodge grading; so $\mathfrak{m}_s^{-1,1}\subseteq\mathfrak{b}\otimes\C$, and $u^2\in\mathfrak{b}\otimes\C$ contradicts \cref{lem:no-square}.
\end{proof}

\begin{lemma}\label{lem:albert}
Let $A$ be a simple abelian variety of dimension $g$ over $\Qbar$, every endomorphism of which is fixed by the Rosati involution, with $\End(A)\ne\Z$. Then $\End^0(A)$ is a totally real field of degree $e>1$ dividing $g$.
\end{lemma}

\begin{proof}
As the Rosati involution is trivial on $\End^0(A)$, it is of type~I in Albert's classification, a totally real field whose degree $e$ divides $g$ \cite[\S21]{Mumford74}, and $e>1$ as $\End(A)\ne\Z$.
\end{proof}

\begin{proposition}\label{prop:albert}
Let $g\ge4$ and let $C\subset\cA_g$ be an irreducible curve over $\Qbar$ in no proper special subvariety. Then only finitely many $s\in C$ have $A_s$ simple and $\End^0(A_s)$ a totally real field of degree at least $3$.
\end{proposition}

\begin{proof}
This is the case of totally real fields in \cite[Cor.~1.6]{JasAg}.
\end{proof}

On such a curve, the simple points with a totally real field of degree $e>1$ dividing $g$ that \cref{prop:albert} leaves have $e=2$ with $g$ even. For $g=3$, $e=3$, which \cref{prop:albert} does not cover, and for odd $g\ge5$ none are left.

\section{Proof of Theorem B}\label{sec:proof}

Let $C$ be as in \cref{thm:main}, over a number field $K$, with a Weil height $h$ as in \cref{sec:intro-count}. By \cref{prop:families} there is a family $(X,\cA)$ over a number field $k\supseteq K$ tracing $C$ such that every point of $C$ is the image of a point of $X^\circ$, and as $C$ is not complete it has an end, which is $\varphi(P)$ for a point $P\in X(k)\setminus X^\circ$ of torus rank $a\ge1$. Choose $P$ with $a$ as large as possible. For $t\in X^\circ(\Qbar)$ over $s\in C$, $\cA_{t,\Qbar}\cong A_{s,\Qbar}$; $[k(t):\Q]\le c[K(s):K]$, as the moduli map $X^\circ\to C^\circ=\overline{C}\cap\cA_g$ is finite; and $h(t)\le c\,h(s)+c$ and $h(s)\le c\,h(t)+c$, as both are heights on $X$ attached to ample line bundles.

\begin{proposition}\label{prop:three-classes}
Only finitely many $s\in C(\Qbar)$ are of one of the following kinds. Either $A_s$ is not simple; some endomorphism of $A_s$ is not fixed by the Rosati involution; $\End(A_s)=\Z$ and the Mumford--Tate group of $A_s$ is not $\GSp_{2g}$; or $a\ge2$ and $\End(A_s)\ne\Z$.
\end{proposition}

\begin{proof}
Let $s$ be of one of these kinds and $t$ over it, with $d=[k(t):\Q]$ and $L$ as in \cref{prop:frames}. By \cref{lem:tests}, with $\sigma=2$ if $a\ge2$ and $\End(A_s)\ne\Z$, and $\sigma=1$ otherwise, there is a test with both outcomes at every prime $\ell$ beyond a fixed bound. Let $b=\lceil(A+3)\log_2(2+\log h(t))\rceil$, with $A$ as in~\eqref{eq:degree}, and let $\ell_1<\dots<\ell_b$ be the first $b$ primes beyond the fixed bounds and prime to $m_0$. By Bertrand's postulate $\log m=O(b^2)$ for $m=\ell_1\cdots\ell_b$, so $m\le h(t)^c$ once $h(t)$ is large. For each subset $\Sigma\subseteq\{1,\dots,b\}$ choose markings $y_i$ of level $\ell_i$, where $y_i$ fails if and only if $i\in\Sigma$, and let $y=\sum_i[u_i]y_i$ with integers $u_i$ such that $u_i\,m/\ell_i\equiv1$ modulo $\ell_i$. This is a marking of level $m$, as the pairing $\psi$ of points of coprime orders is trivial, and its $\ell_i$-component is $[m/\ell_i]y=y_i$; so it fails exactly at the $\ell_i$ with $i\in\Sigma$. Failure is stable under $\Gal(\Qbar/L)$ and units, so these markings lie in distinct classes, and the $2^b-b-1$ of them with $\lvert\Sigma\rvert\ge2$ give at most $Cd$ classes by \cref{prop:frames}. As $s$ lies on a proper special subvariety, $\codim\langle s\rangle\ge2$ by \cref{lem:codim}, and~\eqref{eq:degree} gives $d\le c[K(s):K]\le c(1+\log(2+h(t)))^A$. Hence
\[
(2+\log h(t))^{A+3}-b-1\le2^b-b-1\le c\,(1+\log(2+h(t)))^A,
\]
which fails once $h(t)$ is large. So $h(t)$, and then by~\eqref{eq:degree} the degree of $s$, is bounded, and there are finitely many such $s$ by Northcott's theorem.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Let $s\in C$ lie on a proper special subvariety and be of none of the kinds in \cref{prop:three-classes}. Then $A_s$ is simple, every endomorphism is fixed by the Rosati involution, and $\End(A_s)\ne\Z$, since otherwise the Mumford--Tate group would be $\GSp_{2g}$. By \cref{lem:albert}, $\End^0(A_s)$ is a totally real field of degree $e>1$ dividing $g$, and if $a\ge2$ there is no such $s$, which is case~\labelcref{thm:main-a}. By \cref{prop:albert}, for $g\ge4$ only finitely many such $s$ have $e\ge3$; so all but finitely many have $e=2$ and $g$ even, or $e=g=3$. For odd $g\ge5$ every divisor $e>1$ of $g$ is at least $3$, which is case~\labelcref{thm:main-b}.
\end{proof}

\section{Very close conjugates at an end of torus rank one}\label{sec:close}

This section shows that a point with real multiplication has, at each place, only boundedly many conjugates very close to an end of torus rank one (\cref{prop:close}), and deduces a bound for its Galois orbits of cyclic subgroups (\cref{prop:rm-orbits}). Let $g\ge3$, and let $X$ and $\cA$ be as in \cref{sec:intro-orbits}. Throughout this section we assume, as in \cite[\S2.1]{P51}, that the generic fiber of $\cA$ has full symplectic level structures of levels $3$ and $5$ and that $k$ contains the $15$-th roots of unity; the integral models of \cite[\S2.1 and Lemma~2.8]{P51} are built under this assumption, and a finite cover, constructed after \cref{prop:rm-orbits}, makes it hold. Let $P\in X(k)$ be a point at which $\cA_P$ has torus rank one. Fix a uniformizer $x$ of $X$ at $P$, defined over $k$, and a Weil height $h\ge2$ on $X$ attached to an ample line bundle; for $t\in X^\circ(\Qbar)$ put $d=[k(t):\Q]$. For a place $w$ of $k$ let $\C_w$ be $\C$ if $w$ is infinite and the completion of an algebraic closure of $k_w$ otherwise, with a fixed embedding $k\subset\C_w$ and $\lvert p\rvert_w=p^{-1}$ at a finite place above $p$. If $w$ is infinite, let $U_w\subset X(\C)$ be a disc about $P$ on which $x$ is a coordinate and which contains no other point of $X\setminus X^\circ$. If $w$ is finite, take $K_w$, its ring of integers $\cO_w$, the uniformizer $\varpi$, the valuation $v$ with $v(\varpi)=1$, $e_w$, $\mathcal G_w$ and $r_w$ as in \cite[Lemma~2.8]{P51}, and let $U_w\subset X(\C_w)$ be the image of the disc $v(y)>0$ under the germ $x=\varpi^{e_w}y$ of \cite[Lemma~2.8(a)]{P51}.

\begin{proposition}\label{prop:close}
For every place $w$ of $k$ there are $\gamma,C>0$ with the following property. Let $t\in X^\circ(\Qbar)$ have $h(t)\ge C$, and suppose that $\End^0(\cA_{t,\Qbar})$ is a totally real field $F$ of degree $n>1$. Then at most $C$ embeddings $\sigma\colon k(t)\to\C_w$ over $k$ satisfy $\sigma(t)\in U_w$ and $\lvert x(\sigma(t))\rvert_w\le(d\,h(t))^{-\gamma}$.
\end{proposition}

Let $\sigma$ be an embedding counted and $f$ an endomorphism of $\cA_{t,\Qbar}$ with $F=\Q(f)$. In a suitable frame near $P$, the Hodge filtration at $\sigma(t)$ is a Lagrangian stable under the matrix of $\sigma(f)$, and up to a one-parameter unipotent group it is the value at $\sigma(t)$ of an analytic germ at $P$. \Cref{sec:close-count} bounds, uniformly in $T$, the number of points on a disc of radius a negative power of $T$ at which a germ meets, up to such a group, an incidence with a rational parameter of height at most $T$ whose fibers have codimension at least three in the Zariski closure of the germ (\cref{cor:one-log}). \Cref{sec:close-small} finds $f$ of norm polynomial in $d\,h(t)$ and shows that the Lagrangians stable under it have codimension at least three in the Lagrangian Grassmannian. It remains to construct the germ at each place, with $f$ acting by matrices whose coordinates in a fixed basis are integers of absolute value polynomial in $d\,h(t)$, and to show that the germ is Zariski dense in the Lagrangian Grassmannian. At an infinite place the germ is the period map with its monodromy factor removed, and its density comes from the monodromy (\cref{sec:close-dense,sec:close-infinite}). The finite places take most of the section (\cref{sec:close-finite-germ}). There the germ is the Hodge filtration of Madapusi Pera's log Dieudonné crystal in a frame in which Frobenius is constant, twisted by the exponential of the regular part of the sum of the boundary logarithms weighted by the residues of the connection. In the horizontal frame given by the full sum, endomorphisms act by constant matrices, read off from the degeneration data, and a comparison of the connection of the crystal with the Gauss--Manin connection reduces the density to the complex case. \Cref{sec:close-orbits} draws the consequence for Galois orbits.

\subsection{Counting on discs of small power radius}\label{sec:close-count}

In this subsection $K$ is $\C$ or $\C_p$. An \emph{analytic germ} is a vector $\hat z=(\hat z_0,\dots,\hat z_{N_0})$ of power series over $K$ converging on $\lvert x\rvert\le r_0$ and without common zero there; it defines $z(x)=[\hat z(x)]\in\PP^{N_0}(K)$, and the Zariski closure $Z$ of the germ is the zero set of the forms $Q$ with $Q(\hat z)=0$.

\begin{lemma}\label{lem:prep}
Let $\mathcal V$ be a finite-dimensional space of power series over $K$ converging on $\lvert x\rvert\le r_0$. There are $r\in(0,r_0]$, an integer $b$ and $c>0$ such that every nonzero $f\in\mathcal V$ is $f=P_f\,(1+\varepsilon_f)$ on $\lvert x\rvert\le r$, with $P_f\in K[x]$ of degree at most $b$ and $\varepsilon_f$ analytic, $\lvert\varepsilon_f(x)\rvert\le c\lvert x\rvert$ and $\lvert\varepsilon_f(x)\rvert<1$. In particular $f$ has at most $b$ zeros on $\lvert x\rvert\le r$.
\end{lemma}

\begin{proof}
Let $K=\C_p$. Choose a basis $f_1,\dots,f_s$ of $\mathcal V$ with orders $j_1<\dots<j_s$ at $0$ and leading coefficients $1$, and $r\le r_0$ in $\lvert K^\times\rvert$ so small that every coefficient $a_\nu$ of $f_i-x^{j_i}$ has $\lvert a_\nu\rvert r^\nu\le\theta r^{j_i}$, for some $\theta<1$. Fix $\rho\in K$ with $\lvert\rho\rvert=r$, put $X=x/\rho$, and let $\lVert\cdot\rVert$ be the Gauss norm on $\lvert X\rvert\le1$. For $f=\sum c_if_i\ne0$ the terms $c_i\rho^{j_i}X^{j_i}$ have distinct degrees and the rest has norm at most $\theta\max_i\lvert c_i\rvert r^{j_i}$, so $\lVert f\rVert=\max_i\lvert c_i\rvert r^{j_i}$, and the coefficients of $f(\rho X)$ in degrees above $j_s$ have absolute value at most $\theta\lVert f\rVert$. Let $b\le j_s$ be the largest degree whose coefficient $\beta$ has $\lvert\beta\rvert=\lVert f\rVert$, and write $f(\rho X)/\beta=P+E$, with $P$ monic of degree $b$ and $\lVert P\rVert=1$, and $\lVert E\rVert<1$. Long division by $P$ writes each $G$ in the Tate algebra as $\operatorname{quot}(G)P+\operatorname{rem}(G)$ with $\deg\operatorname{rem}(G)<b$ and both terms of norm at most $\lVert G\rVert$, for polynomials and then by continuity. The map $Q\mapsto1-\operatorname{quot}(QE)$ is a contraction of the unit ball, with a fixed point $Q$, $\lVert Q-1\rVert\le\lVert E\rVert<1$, and $Q(P+E)=P+\operatorname{rem}(QE)$ is monic of degree $b$. Write $Q^{-1}=q_0(1+\varepsilon)$ with $q_0=Q^{-1}(0)$; then $\lvert q_0\rvert=1$, $\lVert\varepsilon\rVert<1$ and $\varepsilon(0)=0$, so $\lvert\varepsilon(X)\rvert\le\lvert X\rvert$. This gives the lemma with $P_f(x)=\beta q_0(P+\operatorname{rem}(QE))(x/\rho)$ and $c=1/r$.

Let $K=\C$, and rescale so that $\mathcal V$ converges on a neighborhood of $8\Delta$, $\Delta$ the unit disc. The suprema on $6\Delta$ and on $\Delta/4$ are norms on $\mathcal V$, hence equivalent, so $G_\Delta(f)\le B$ for some $B$ and all nonzero $f\in\mathcal V$. As in the proof of \cref{lem:cover}, $f=g\prod_{i\le7B}(x-a_i)$ with $\lvert a_i\rvert\le4$ and $\lvert g'/g\rvert\le C(1+B)$ on $\lvert x\rvert\le2$. Put $P_f=g(0)\prod(x-a_i)$ and $1+\varepsilon_f=g/g(0)$, so that $\lvert\varepsilon_f(x)\rvert\le c\lvert x\rvert$ on $\lvert x\rvert\le1$, and take $r$ with $cr<1$.
\end{proof}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:disc}
Let $\hat z$ be an analytic germ over $K$ with Zariski closure $Z$, and $I\subseteq Z\times\PP^N$ a constructible set over $K$ with $\dim I_m\le\dim Z-2$ for every $m\in\PP^N(K)$. There are $\beta,C>0$ such that for every $T\ge2$ at most $C$ points $x$ with $\lvert x\rvert\le T^{-\beta}$ satisfy $(z(x),m)\in I$ for some $m\in\PP^N(\Q)$ with $H(m)\le T$.
\end{theorem}

\begin{proof}
We follow the proof of \cref{prop:induction}, with \cref{lem:prep} for its zero counts and a cut of bounded degree for its subspace and determinant lemmas. Fix a presentation of $I$ as in \cref{sec:count-conv}. We show, by induction on $k$, that for every $\delta$ there are $\beta_k(\delta)$ and $C_k(\delta)$ such that for every irreducible closed $W\subseteq\PP^N$ over $K$ of dimension $k$ and degree at most $\delta$, at most $C_k(\delta)$ points $x$ with $\lvert x\rvert\le T^{-\beta_k(\delta)}$ satisfy $(z(x),m)\in I$ for some $m\in W\cap\PP^N(\Q)$ with $H(m)\le T$; the theorem is the case $W=\PP^N$. Form $V$ and the forms $F_\nu$ of bidegree $(d_0,d_0)$ as in that proof, with $d_0$ depending only on $\delta$. If $k\ge1$, form also $L$, $M_L$ and $r$; \eqref{eq:kernel-dim} holds, as its proof is algebraic, and we fix $L>J$, depending only on $\delta$, with $\binom{L+k-1}{k-1}>r$. Let $\mathcal V_a$ be the space of forms of degree $a$ in $\hat z$, and take $r_1$, $b$ and $c$ of \cref{lem:prep} for $\mathcal V_{d_0}$ and, if $k\ge1$, the spaces $\mathcal V_a$ with $a=(n-r)d_0$, $0\le r\le n$; we take $2^{-\beta_k(\delta)}\le r_1$.

If $k=0$, then $W=\{m\}$, some $F_\nu(\hat z,m)$ is a nonzero element of $\mathcal V_{d_0}$, and the points counted are among its at most $b$ zeros. Let $k\ge1$. Choose rows and the Plücker vector $P\in\mathcal V_a^{\binom nr}$ as in the proof of \cref{prop:induction}, and a coordinate $P_0$ of $P$ that is not zero on the germ. Apart from the at most $b$ zeros of $P_0$, a point $x$ that is counted has the vectors $\mu_L(m)$ of its witnesses in the $r$-plane $\Pi(x)$ with Plücker vector $P(\hat z(x))$, that is, $\mu_L(m)\wedge P(\hat z(x))=0$. If $r=0$, which is the case if $k=1$, no other point is counted. Let $k\ge2$ and $r\ge1$. We claim that there are $D_0$ and $\beta^*$, depending only on $\delta$, such that for every $W$ and $T$ the witnesses of the points $x$ with $\lvert x\rvert\le T^{-\beta^*}$ and $P_0(\hat z(x))\ne0$ lie on a hypersurface of degree at most $D_0$ not containing $W$. Its intersection with $W$ has at most $\delta D_0$ components, of dimension $k-1$ and degree at most $\delta D_0$, and the induction hypothesis for them gives the bound with $\beta_k(\delta)\ge\max(\beta^*,\beta_{k-1}(\delta D_0))$ and $C_k(\delta)=b+\delta D_0C_{k-1}(\delta D_0)$.

Suppose the claim fails. Then for every $i\ge1$ there are $W_i$ and $T_i\ge2$ such that the witnesses of the points $x$ with $\lvert x\rvert\le T_i^{-i}$ and $P_0\ne0$, which we call the points of example $i$, lie on no hypersurface of degree at most $i$ not containing $W_i$; the forms $F_\nu$, the plane $\Pi$ and $P$ now depend on $i$, and we pass to a subsequence on which $r$ and the choice of rows are constant. Fix a nonprincipal ultrafilter $\mathcal U$ on the indices. Let $\cO$ be the ring of sequences $(a_i)$ in $K$ with $\lvert a_i\rvert\le T_i^{c}$ for some $c$ and $\mathcal U$-almost all $i$, modulo those vanishing $\mathcal U$-almost everywhere, and $\mathfrak m$ the ideal of those with, for every $c>0$, $\lvert a_i\rvert\le T_i^{-c}$ for $\mathcal U$-almost all $i$. An element of $\cO$ outside $\mathfrak m$ is a unit of $\cO$, so $\cO$ is local with residue field $\kappa\supseteq K$ of characteristic zero. A sequence of points of a projective space has a reduction in it over $\kappa$: divide each by a coordinate of largest absolute value and reduce. It is well defined up to units, and it satisfies every bihomogeneous equation over $\cO$ that the terms satisfy. Let $\Sigma$ be the set of reductions $(\bar P,\bar w)$ of the sequences $(P(\hat z(x_i)),m_i)$, where $x_i$ is a point of example $i$ and $m_i$ one of its witnesses, and $\overline\Sigma$ its Zariski closure over an algebraic closure of $\kappa$.

\emph{The second projection of $\Sigma$ has closure of dimension at least $k$.} Let $D\ge1$. For $i\ge D$ every form of degree $D$ vanishing at the witnesses of example $i$ vanishes on $W_i$, so their Veronese vectors $\mu_D(m)$ span a space of dimension at least $\binom{D+k}{k}$, as a linear projection of $W_i$ onto $\PP^k$ is surjective. Choose that many witnesses with independent Veronese vectors, and a nonzero minor, in rows that are the same for $\mathcal U$-almost all $i$. For primitive integral $m$ with $H(m)\le T_i$ this minor is a nonzero integer of absolute value at most $T_i^{c_D}$, so its absolute value in $K$ is at least $1$ if $K=\C$ and at least $T_i^{-c_D}$ if $K=\C_p$. Dividing the $m$ by a coordinate of largest absolute value changes it by a factor at least $T_i^{-c_D'}$. It stays nonzero in $\kappa$, and the forms of degree $D$ restricted to the second projection span at least $\binom{D+k}k$ dimensions for every $D$.

\emph{The first projection of $\Sigma$ has closure of dimension at most one.} By \cref{lem:prep}, each nonzero coordinate $P_\mu$ of $P$ in example $i$ is $P_\mu^{\mathrm{pol}}(1+\varepsilon_\mu)$ with $\deg P_\mu^{\mathrm{pol}}\le b$ and $\lvert\varepsilon_\mu(x)\rvert\le c\lvert x\rvert$; let $P^{\mathrm{pol}}$ be the vector of these polynomials, with $0$ for the zero coordinates. At a point $x_i$ of example $i$, each coordinate of $P(\hat z(x_i))-P^{\mathrm{pol}}(x_i)$ is at most $cT_i^{-i}$ times the corresponding coordinate of $P^{\mathrm{pol}}(x_i)$. Dividing both vectors by the same largest coordinate of $P^{\mathrm{pol}}(x_i)$, which is nonzero as $P_0\ne0$ at $x_i$, they differ by at most $cT_i^{-i}$, which lies in $\mathfrak m$, so they have the same reduction. For each $D$, the Veronese vectors $\mu_D(P^{\mathrm{pol}}(x))$ at all $x$ lie in a space of dimension at most $bD+1$, so every minor of size $bD+2$ of a matrix of such vectors vanishes, also after rescaling and reduction.

\emph{Each fiber of $\overline\Sigma$ over its first projection has dimension at most $k-2$.} The equations $\mu_L(\bar w)\wedge\bar P=0$ and the Plücker relations for $\bar P$ hold on $\Sigma$, hence on $\overline\Sigma$, and $\bar P\ne0$. The fiber over $\bar P$ lies in the set of $\bar w$ with $\mu_L(\bar w)$ in an $r$-plane. A component of dimension $k-1$ would give a span of dimension at least $\binom{L+k-1}{k-1}$, which exceeds $r$ by the choice of $L$.

Hence $\dim\overline\Sigma\le1+(k-2)<k$, contradicting the claim on the second projection.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:one-log}
Let $\hat z$ and $Z$ be as in \cref{thm:disc}, let $\mathcal T$ be an algebraic group over $K$ of dimension at most one acting on $Z$, and let $I\subseteq Z\times\PP^N$ be constructible with $\dim I_m\le\dim Z-3$ for every $m$. There are $\beta,C>0$ such that for every $T\ge2$ at most $C$ points $x$ with $\lvert x\rvert\le T^{-\beta}$ satisfy $(g\,z(x),m)\in I$ for some $g\in\mathcal T(K)$ and some $m\in\PP^N(\Q)$ with $H(m)\le T$.
\end{corollary}

\begin{proof}
The image $I'$ of $\mathcal T\times I$ under $(g,z,m)\mapsto(g^{-1}z,m)$ is constructible, by Chevalley's theorem, and $\dim I'_m\le\dim I_m+1\le\dim Z-2$. Apply \cref{thm:disc} to $I'$.
\end{proof}

\subsection{A small endomorphism and its incidence}\label{sec:close-small}

\begin{lemma}\label{lem:small-f}
There is $c$ with the following property. Let $t\in X^\circ(\Qbar)$, and suppose that $\End^0(\cA_{t,\Qbar})$ is a totally real field $F$ of degree $n>1$. Then $n$ divides $g$, every element of $F$ is fixed by the Rosati involution, and some $f\in\End(\cA_{t,\Qbar})$, defined over an extension of $k(t)$ of degree at most $c$, has $F=\Q(f)$ and $q(f)\le c\,(d\,h(t))^c$, where $q(u)=\Tr(u^\dagger u)$ on $H_1(\cA_t(\C),\Q)$ for the Rosati adjoint $u^\dagger$. For every field $K\supseteq k(t)$ over which $f$ is defined, $f^*$ on $H^1_{\mathrm{dR}}(\cA_t/k(t))\otimes K$ is self-adjoint for the polarization, with characteristic polynomial $\mu_f^{2g/n}$ and $\mu_f(f^*)=0$, where the minimal polynomial $\mu_f$ of $f$ is separable with the $n$ real roots $\tau(f)$, $\tau\colon F\to\R$, and $\lvert\tau(f)\rvert\le q(f)^{1/2}$. So $f^*$ is semisimple, with $n$ eigenvalues in an algebraic closure of $K$, each of multiplicity $2g/n$.
\end{lemma}

\begin{proof}
As $\End^0(\cA_{t,\Qbar})$ is a field, $\cA_{t,\Qbar}$ is simple, and as the field is totally real, Albert's classification shows that the Rosati involution is trivial on it and that $n$ divides $g$ \cite[\S21]{Mumford74}. Gaudron and Rémond bound the covolume of the lattice $\End(\cA_{t,\Qbar})$, for the form $q$, by a power of $d\max\{1,h_{\mathrm{Fal}}(\cA_t),\log d\}$ \cite[Thm~1.9(3)]{GR23}, and $h_{\mathrm{Fal}}(\cA_t)\le c\,h(t)$ by \cite[Lemma~2.4]{JasMT} at the image of $t$ in $\cA_g$, whose height, pulled back along the moduli map extended to $X$, is a height on $X$ attached to an ample line bundle, hence at most $c\,h(t)+c$. As $q\ge1$ on nonzero integral endomorphisms, Minkowski's second theorem gives a basis $f_1,\dots,f_n$ of $F$ of integral endomorphisms with $q(f_i)\le c(dh(t))^c$, all defined over an extension of $k(t)$ of degree at most $c$ \cite[\S3.2]{P51}. For $\tau\ne\tau'$ the linear form $\sum_ic_i(\tau(f_i)-\tau'(f_i))$ is nonzero, so for some integers $0\le c_i\le n(n-1)/2$ none of these $n(n-1)/2$ forms vanishes, and $f=\sum c_if_i$ has $n$ distinct conjugates; and $q(f)^{1/2}\le\sum c_iq(f_i)^{1/2}$. On $H_1(\cA_t(\C),\Q)$, a free $F$-module of rank $2g/n$, the characteristic polynomial of $f$ is $\mu_f^{2g/n}$, where $\mu_f$, the minimal polynomial, is separable; so the same holds on $H^1_{\mathrm{dR}}\otimes K$, by comparison through an embedding in $\C$ of a number field $K_0\subseteq K$ containing $k(t)$ over which $f$ is defined, and extension of scalars from $K_0$ to $K$, and $\mu_f(f^*)=0$ by functoriality. As $f=f^\dagger$, $f^*$ is self-adjoint and $q(f)=\Tr(f^2)=(2g/n)\sum_\tau\tau(f)^2$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:rm-incidence}
Let $K$ be an algebraically closed field of characteristic zero, $J$ a nondegenerate alternating form on $K^{2g}$, $\LG(J)\subseteq\PP^{N_0}$ its Lagrangian Grassmannian, $n>1$ a divisor of $g$, and $E_0,\dots,E_N\in M_{2g}(K)$. Let $I\subseteq\LG(J)\times\PP^N$ be the set of pairs $(z,[m])$ such that $E(m)=\sum m_jE_j$ is self-adjoint for $J$ and semisimple with $n$ distinct eigenvalues, each of multiplicity $2g/n$, and $E(m)z\subseteq z$. Then $I$ is constructible and $\dim I_m\le\dim\LG(J)-3$ for every $m$.
\end{lemma}

\begin{proof}
The conditions are invariant under scaling $m$; the condition on the eigenvalues is the image of a closed condition on $(m,\lambda_1,\dots,\lambda_n)$ with distinct $\lambda_i$, so $I$ is constructible by Chevalley's theorem. Let $E=E(m)$ satisfy the conditions. Its eigenspaces $V_1,\dots,V_n$ are pairwise orthogonal, as $E$ is self-adjoint, hence nondegenerate of dimension $2g/n$. An $E$-stable Lagrangian $z$ is the sum of the isotropic spaces $z\cap V_i$, each of dimension at most $g/n$, so each is Lagrangian in $V_i$, and $I_m\cong\prod_i\LG(V_i)$. So
\[
\dim\LG(J)-\dim I_m=g(g+1)/2-g(g+n)/(2n)=\frac{g^2}{2}\Bigl(1-\frac1n\Bigr),
\]
which is $3$ if $g=n=3$ and at least $g^2/4\ge4$ if $g\ge4$.
\end{proof}

\subsection{Density of the regular part}\label{sec:close-dense}

\begin{lemma}\label{lem:dense}
Fix an embedding $k\subset\C$. Let $\Omega\subset X^\circ(\C)$ be a simply connected open set on which $x$ has no zero or pole, and let $\Upsilon$ be a frame over $\Omega$ of the local system of first homology of $\cA$, or of the horizontal sections of $H^1_{\mathrm{dR}}(\cA/X^\circ)$, in which the polarization has a constant matrix $J$. Let $\Phi(y)\in\LG(J)$ be the Hodge filtration at $y\in\Omega$ in this frame, $\lambda$ a holomorphic function on $\Omega$ with $d\lambda=a\,dx/x$ for a constant $a$, and $N\in\mathfrak{sp}(J)$. Then the germ of $\exp(-\lambda N)\Phi$ at every point $y_1\in\Omega$ is Zariski dense in $\LG(J)$.
\end{lemma}

\begin{proof}
Let $Q$ be a form vanishing on the germ. Let $\Omega'$ be $X^\circ(\C)$ minus the zeros and poles of $x$, and continue $\Upsilon$, $\lambda$ and $\Phi$ along a loop $\gamma$ in $\Omega'$ based at $y_1$. The frame comes back as $\Upsilon\rho(\gamma)$ with $\rho(\gamma)\in\Sp(J)$, so $\Phi$ comes back as $\rho(\gamma)^{-1}\Phi$, and $\lambda$ as $\lambda+2\pi i\,a\,w(\gamma)$, where $w(\gamma)$ is the winding number of $x\circ\gamma$ about $0$. As $Q(\exp(-\lambda N)\Phi)$ vanishes identically, so does its continuation, and for $\gamma$ in the kernel $\Gamma_0$ of $w$ we get $Q(\exp(-\lambda(y_1)N)\rho(\gamma)^{-1}\Phi(y_1))=0$. The image $H$ of $\pi_1(\Omega',y_1)$ under $\rho$ is the monodromy group, as $\pi_1(\Omega')\to\pi_1(X^\circ(\C))$ is onto, so its Zariski closure is $\Sp(J)$ by \cref{lem:monodromy}. The image of $\Gamma_0$ contains $[H,H]$, whose closure contains $[\Sp(J),\Sp(J)]=\Sp(J)$, by continuity of the commutator map and as $\Sp(J)$ is perfect. So $Q(\exp(-\lambda(y_1)N)g\,\Phi(y_1))=0$ for all $g\in\Sp(J)$, which acts transitively on $\LG(J)$.
\end{proof}

\subsection{The infinite places}\label{sec:close-infinite}

\begin{proof}[Proof of \cref{prop:close} for $w$ infinite]
Take the sector at $P$ of \cref{lem:siegel-charts}, in the variable $v$ with $v^e=x$, with its integral symplectic frame, the matrix $J$ of the polarization, and $\tau(v)=B'\log v/(2\pi i)+H(v)$, $H$ holomorphic at $0$, from the proof of that lemma. The point $z(v)$ is $\hat z(\tau(v))$ for a morphism $\hat z$ from symmetric matrices to the big cell of $\LG(J)$ with $\hat z(\tau+S)=n(-S)\hat z(\tau)$, where $n(S)\in\Sp(J)$ is unipotent and $n(B')$ is the monodromy $T_P$. So
\[
z(v)=\exp\Bigl(\frac{\log v}{2\pi i}N_\infty\Bigr)z_0(v),\qquad N_\infty=T_P^{-1}-1\in\mathfrak{sp}(J),
\]
with $z_0=\hat z\circ H$ an analytic germ at $v=0$. A form vanishing on the germ of $z_0$ vanishes on the punctured disc, and there $z_0=\exp(-\lambda N_\infty)z$ with $\lambda=\log v/(2\pi i)$ on any simply connected part, so by \cref{lem:dense} the Zariski closure of the germ is $\LG(J)$.

Let $t$ be as in the proposition, $f$ as in \cref{lem:small-f}, and $\sigma$ an embedding counted, extended to a field of definition of $f$. Choose $v_\sigma$ in the sector over $\sigma(t)$; distinct $\sigma$ give distinct $\sigma(t)\in U_w$, hence distinct $v_\sigma$. Let $M_\sigma$ be the matrix of $\sigma(f)_*$ in the frame at $v_\sigma$. It is integral, preserves $z(v_\sigma)$, is self-adjoint for $J$, and by \cref{lem:small-f} is semisimple with $n$ eigenvalues of multiplicity $2g/n$. Covering the sector by finitely many sectors of angle less than $2\pi$ in $x$, each in a chart of \cite[\S2.3]{P51}, whose frames differ from ours by fixed integral matrices, \cite[Lemma~2.5]{P51} bounds its entries by $c(dh')^cq(f)^{1/2}\le c(dh)^{c}$. Here $h'$ is the height of \cite[\S2.1]{P51}, two plus the height of a projective embedding of $X$ over $k$, so $h'(\sigma(t))=h'(t)$, and $h'\le c\,h$, as both are heights on $X$ attached to ample line bundles and $h\ge2$. With $E_j$ the matrix units, $(\exp(\frac{\log v_\sigma}{2\pi i}N_\infty)z_0(v_\sigma),[M_\sigma])$ lies in the set $I$ of \cref{lem:rm-incidence}, and $H([M_\sigma])\le T=(dh)^{a'}$ for a fixed $a'$. If $\gamma\ge ea'\beta$, with $\beta$ the largest of the exponents of \cref{cor:one-log} for $z_0$, $\mathcal T=\{\exp(sN_\infty)\}$ and the sets $I$ for the finitely many divisors $n>1$ of $g$, then $\lvert v_\sigma\rvert\le T^{-\beta}$, and \cref{cor:one-log} bounds the number of $\sigma$ by the largest of its constants.
\end{proof}

\subsection{The comparison at a finite place}\label{sec:close-finite-germ}

Let $w$ be a finite place of $k$, of residue characteristic $p$, with $K_w$, $\varpi$, $v$, $e_w$, $\mathcal G_w$ and $r_w$ as above, and $k_0$ the residue field of $\cO_w$. If $r_w=1$, no point is counted. For if $\sigma(t)\in U_w$, then by \cite[Lemma~2.8(c)]{P51} $\cA_{\sigma(t)}$ has semiabelian reduction with a torus of rank one over the ring of integers of a finite extension of $K_w$; its endomorphisms extend to this model \cite[Ch.~I, Prop.~2.7]{FaltingsChai} and act unitally on the character group of the torus, which is impossible for $F$ by the remark after \cref{thm:orbits}. Let $r_w\ge2$.

\emph{The chart.} Let $\ell_0\in\{3,5\}$ be prime to $p$, and let $\mathcal A^{\mathrm{tor}}$ be the toroidal compactification of the moduli space of principally polarized abelian varieties with level-$\ell_0$ structure over $\Z[1/\ell_0,\zeta_{\ell_0}]$ used in \cite[\S2.1]{P51}, with its semiabelian scheme $\mathcal G^{\mathrm{tor}}$ \cite[Ch.~IV, Thm~6.7(1), (3), (6) and Cor.~6.9]{FaltingsChai}. The germ of \cite[Lemma~2.8]{P51} is a morphism from $\operatorname{Spec}\cO_w[[y]]$ to the model $\mathcal X_{\ell_0}$ of \cite[\S2.1]{P51}, which maps to $\mathcal A^{\mathrm{tor}}$, and $\mathcal G_w$ is the pullback of $\mathcal G^{\mathrm{tor}}$ along the composite. Its closed point goes to a point $s_0$ of the boundary over $k_0$, as $r_w\ge1$. The boundary is a relative divisor with normal crossings and $\mathcal A^{\mathrm{tor}}$ is smooth over $\Z[1/\ell_0,\zeta_{\ell_0}]$, so the completed local ring at $s_0$, extended to $W(k_0)$, is
\[
R=W(k_0)[[q_1,\dots,q_a,t_1,\dots,t_b]],
\]
with boundary $q_1\cdots q_a=0$, $a\ge1$. The germ gives a local homomorphism $R\to\cO_w[[y]]$, and the images of the coordinates have constant terms in the maximal ideal of $\cO_w$, the coordinates being centered at $s_0$. As the points of the disc $v(y)>0$ other than $0$ lie over $X^\circ$, the image of $q_i$ is nonzero and has no zero on that disc except possibly $0$, so by Weierstrass preparation
\begin{equation}\label{eq:qi}
q_i\longmapsto\varpi^{\mu_i}y^{\nu_i}\varepsilon_i(y),\qquad\varepsilon_i\in\cO_w[[y]]^\times.
\end{equation}

\emph{The crystal.} Enlarging $K_w$ by a finite unramified extension changes nothing in \cite[Lemmas~2.8 and~2.10]{P51} and none of the embeddings counted. We may therefore assume that the torus of $\mathcal G^{\mathrm{tor}}_{s_0}$ is split, that the lattices $Y$ and $X^*$ of the degeneration data of $\mathcal G^{\mathrm{tor}}$ over $R$ are constant, and that all endomorphisms of the abelian part $B_*$ of $\mathcal G^{\mathrm{tor}}_{s_0}$ over an algebraic closure of $k_0$ are defined over $k_0$. Let $K_0=W(k_0)[1/p]$ and $r=[k_0:\mathbb F_p]$. Write $\underline q$ for all the coordinates of $R$, and let $\varphi$ be the Frobenius lift of $R$ with $q_i\mapsto q_i^p$, $t_j\mapsto t_j^p$ and the Witt vector Frobenius on $W(k_0)$; it acts on matrices of power series entry by entry.

Let $U\subset\operatorname{Spec}R$ be the complement of the boundary. Then $(\operatorname{Spec}R,U)$ is a pair as in \cite[\S1.2]{MP19}, and the restriction of $\mathcal G^{\mathrm{tor}}$ to $U$ is an object of $\mathrm{DEG}(\operatorname{Spec}R,U)$ \cite[1.2.2]{MP19}. The functor $\mathbb D$ of \cite[Prop.~1.3.5]{MP19}, constructed in \cite[App.~A.1]{MP19} and normalized in \cref{app:crystal}, attaches to it a log Dieudonné crystal with a weight filtration. Its evaluation $\mathcal H$ on $\operatorname{Spec}R$ is a free $R$-module of rank $2g$ \cite[1.1.3, 1.1.4, 1.3.4]{MP19} with the following structure: a logarithmic connection $\nabla$ with values in $\mathcal H\otimes\bigl(\bigoplus_iR\,d\log q_i\oplus\bigoplus_jR\,dt_j\bigr)$; a horizontal Frobenius $\Phi\colon\varphi^*\mathcal H\to\mathcal H$ with $p\,\Phi^{-1}$ integral; a direct summand $F^1$, the Hodge filtration; and a weight filtration $0\subseteq\mathcal W_0\subseteq\mathcal W_1\subseteq\mathcal H$ by direct summands stable under $\nabla$ and $\Phi$. By the construction \cite[1.1.4, (A.1.8.1), (A.1.8.2)]{MP19}, see also \cite[(3.2.7.1)]{MP19}, $\mathcal W_0=\operatorname{Hom}(Y,R)$ with $\Phi=\varphi$, the quotient $\mathcal H/\mathcal W_0$ is the Dieudonné crystal of the Raynaud extension, $\mathcal W_1/\mathcal W_0$ is that of its abelian part, and $\mathcal H/\mathcal W_1=X^*\otimes R$ with $\Phi=p\,\varphi$. (In \cite[Prop.~1.3.5(1)]{MP19} the crystal of the Raynaud extension is printed as $\mathcal W_1$; it is the quotient by $\mathcal W_0$.) Let $\lvert\cdot\rvert_\rho$ be the supremum norm on the closed polydisc of radius $\rho<1$.

The sign of the residues $N_i$ below depends on this normalization, and it matters in \cref{lem:germ-dense}. With (N1)--(N4), the arguments of \cite[A.1.5--A.1.10]{MP19} give, for every pair $(S,U)$ and object $A$ as in \cref{app:crystal}, the crystal $\mathbb D(A)$, with its Frobenius, Verschiebung and weight filtration, as in \cite[Prop.~1.3.5(1)]{MP19}; homomorphisms act on it as in \cref{lem:bc} below. The Hodge filtration $F^1\subset\mathbb D(A)(S)$ is the annihilator of the Lie algebra of the vector kernel of $E(Q^{\mathrm{cl}})\to\widetilde G$, for the $1$-motive $Q^{\mathrm{cl}}$ of a presentation.

\begin{lemma}\label{lem:frame}
Let $\mathbf e$ be a basis of $\mathcal H$ adapted to $\mathcal W$, and $\Phi(\underline q)$ the matrix of $\Phi$ in $\mathbf e$.
\begin{enumerate}
\item\label{lem:frame-a} There is a unique matrix $H$ of power series over $K_0$, converging on the open unit polydisc, with
\[
H(0)=1,\qquad H=\Phi\cdot\varphi(H)\cdot\Phi(0)^{-1}.
\]
It is invertible on the open unit polydisc and block upper triangular for $\mathcal W$.
\item\label{lem:frame-b} In the basis $\hat{\mathbf e}=\mathbf eH$ the matrix of $\Phi$ is $\Phi(0)$, and
\[
\nabla=d+\sum_iN_i\,d\log q_i
\]
with constant matrices $N_i$ over $K_0$.
\item\label{lem:frame-c} Let $V=K_0^{2g}$ be the fiber of $\mathcal H$ at the origin, with its filtration $\mathcal W$, and $\Psi=(\Phi(0)\varphi)^r$, a $K_0$-linear map. Then $V=U_0\oplus U_1\oplus U_2$ with $U_0=\mathcal W_0$ and $U_0\oplus U_1=\mathcal W_1$, where $\Psi$ is $1$ on $U_0$ and $\lvert k_0\rvert$ on $U_2$, and on $U_1$ it is the crystalline realization of the Frobenius endomorphism of $B_*$. The projections are polynomials in $\Psi$, and every positive power of $\Psi$ gives the same splitting. Each $N_i$ kills $U_0\oplus U_1$ and maps $U_2$ into $U_0$; in particular $N_iN_j=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{lem:frame-a} The matrix $\Phi$ is block upper triangular with entries in $R$, and $\Phi^{-1}$ has entries in $p^{-1}R$. Put $H_0=1$ and $H_{n+1}=\Phi\,\varphi(H_n)\,\Phi(0)^{-1}$. As $\lvert\varphi(M)\rvert_\rho=\lvert M\rvert_{\rho^p}$ and $H_1-H_0$ vanishes at the origin,
\[
\lvert H_{n+1}-H_n\rvert_\rho\le p\,\lvert H_n-H_{n-1}\rvert_{\rho^p}\le p^{n+1}\rho^{p^n}.
\]
The matrices $G_0=1$, $G_{n+1}=\Phi(0)\,\varphi(G_n)\,\Phi^{-1}$ obey the same bound, and $G_nH_n=1$. So the $H_n$ converge to a matrix $H$ as stated, with inverse the limit of the $G_n$. The difference $\Delta$ of two solutions vanishes at the origin and satisfies $\Delta=\Phi\,\varphi(\Delta)\,\Phi(0)^{-1}$, so $\lvert\Delta\rvert_\rho\le p^n\lvert\Delta\rvert_{\rho^{p^n}}\le p^n\rho^{p^n-1}\lvert\Delta\rvert_\rho$ for every $n$, whence $\Delta=0$.

\labelcref{lem:frame-b} The first assertion is the equation for $H$. Write $\nabla\hat{\mathbf e}=\hat{\mathbf e}\bigl(\sum_iB_i\,d\log q_i+\sum_jC_j\,dt_j\bigr)$. As $\Phi$ is horizontal and $\varphi^*d\log q_i=p\,d\log q_i$, $\varphi^*dt_j=p\,t_j^{p-1}dt_j$,
\[
B_i=p\,\Phi(0)\,\varphi(B_i)\,\Phi(0)^{-1},\qquad C_j=p\,t_j^{p-1}\,\Phi(0)\,\varphi(C_j)\,\Phi(0)^{-1}.
\]
Comparing coefficients, the coefficient of $B_i$ at $\underline q^{\mathbf n}$ vanishes unless $p$ divides $\mathbf n$, and is then determined by the coefficient at $\underline q^{\mathbf n/p}$; writing $\mathbf n=p^m\mathbf n'$ with $p\nmid\mathbf n'$ shows that $B_i$ is a constant $N_i$. A nonzero coefficient of $C_j$ at $\underline q^{\mathbf n}$ needs $p\mid n_j+1$, where $n_j$ is the exponent of $t_j$, and a nonzero coefficient at an exponent $\mathbf n''$ with $n_j''+1=(n_j+1)/p$; this cannot go on, so $C_j=0$, for every $p$.

\labelcref{lem:frame-c} On $\mathcal W_0$ and on $V/\mathcal W_1$ the map $\Psi$ is $1$ and $p^r=\lvert k_0\rvert$, by the description of the graded pieces. On $\mathcal W_1/\mathcal W_0$ it is the crystalline realization of the Frobenius endomorphism of $B_*$, which satisfies its characteristic polynomial on a prime-to-$p$ Tate module, as $\End(B_*)$ acts faithfully there, and the roots have absolute value $\lvert k_0\rvert^{1/2}$ by Weil. The three annihilators, and their analogues for every positive power of $\Psi$, are pairwise coprime, which gives the splitting. The equation for $B_i$ reads $N_i\,\Phi(0)\varphi=p\,\Phi(0)\varphi\,N_i$ on $V$, so $N_i\Psi=\lvert k_0\rvert\,\Psi N_i$ and $(\Psi-\alpha/\lvert k_0\rvert)N_i=\lvert k_0\rvert^{-1}N_i(\Psi-\alpha)$ for every $\alpha$. Hence $N_i$ maps the generalized eigenspace of $\Psi$ for $\alpha$ into the one for $\alpha/\lvert k_0\rvert$. For $\alpha$ of absolute value $1$ or $\lvert k_0\rvert^{1/2}$ the latter is zero, and for $\alpha=\lvert k_0\rvert$ it is $U_0$.
\end{proof}

\emph{The comparison with de Rham cohomology.} On the chart, fix a presentation $z_1$ (\cref{app:crystal}). Let $[Y\xrightarrow{z_1^\natural}E]$ be the universal vector extension of $Q^{\mathrm{cl}}$ over $R$. The group $E$ is an extension of $\widetilde G$ by a vector group; it contains the universal vector extension $E(\widetilde G)$ of $\widetilde G$, and $T\subset E(\widetilde G)$, and $\pi\colon E\to E/E(\widetilde G)=Y\otimes\mathbb G_a$ sends $z_1^\natural(y)$ to $y\otimes1$ \cite[\S\S2.3, 2.4]{ABV05}. By (N1)--(N3), evaluated with the lift $f_0$ of itself, $\mathcal H=(\Lie E)^\vee$, and $F^1$ is the annihilator of the Lie algebra of the vector kernel. Over $U$ the universal vector extension of the $1$-motive $Q_U=[Y\xrightarrow{z}\widetilde G_U]$ is
\begin{equation}\label{eq:EQ}
[Y\xrightarrow{z^\natural}E_U],\qquad z^\natural=z_1^\natural\cdot f_0.
\end{equation}
Multiplying the arrow by a homomorphism $Y\to T$ is a bijection between the vector extensions of the two $1$-motives, natural in the vector group; so it carries the universal one to the universal one. Let $A$ be the restriction of $\mathcal G^{\mathrm{tor}}$ to $U$ and $E_A$ its universal vector extension, so that $H^1_{\mathrm{dR}}(A/U)=(\Lie E_A)^\vee$, with the Hodge filtration the annihilator of the Lie algebra of the vector kernel. We identify $\Lie E_A$ with $\Lie E_U$ through the Poincaré biextension. Let $G$ be the pullback of $\mathcal G^{\mathrm{tor}}$ to $\operatorname{Spec}R$, $G^\vee$ the semiabelian scheme over $R$ extending the dual of $A$, and $\mathcal P$ the biextension of $G\times G^\vee$ extending the Poincaré biextension \cite[Ch.~II, \S2, p.~35]{FaltingsChai}; write $G_1$ for the first-order neighborhood of the zero section of $G$, and likewise for the other groups below. The torsor $E_{\mathcal P}$ of trivializations of $\mathcal P$ over $G\times G^\vee_1$ that are the rigidification over $G\times0$ is a vector extension of $G$, equal to $E_A$ over $U$; and $E$ is the same torsor for the pullback $\widetilde{\mathcal P}$ of the Poincaré biextension of $B\times B^\vee$ to $\widetilde G\times\widetilde G^\vee$, with $z_1^\natural$ given by the action of $Y$ through the trivialization $\tau_1$ attached to $z_1$ as the period trivialization $\tau$ is attached to $z$ \cite[Ch.~III, \S9, pp.~81--83]{FaltingsChai}. The Lie algebras of these torsors, with their vector kernels, depend only on the restrictions of $\mathcal P$ and $\widetilde{\mathcal P}$ to $G_1\times G^\vee_1$ and $\widetilde G_1\times\widetilde G^\vee_1$, with their rigidifications and partial group laws. These are finite over $R$, and the formal completions along the closed fiber of $G$, $G^\vee$ and $\mathcal P$ are those of $\widetilde G$, $\widetilde G^\vee$ and $\widetilde{\mathcal P}$ \cite[Ch.~II, \S\S1, 2, pp.~34--35]{FaltingsChai}; as $R$ is complete, this identifies the two restrictions over $R$, hence $\Lie E_{\mathcal P}$ with $\Lie E$, compatibly with the vector kernels and with $\Lie G=\Lie\widetilde G$. Over $U$ this is an isomorphism $\Lie E_A\cong\Lie E_U$; over the generic point it is the comparison of \cite[Ch.~III, Thm~9.4 and its proof]{FaltingsChai}. Dualizing gives an isomorphism
\begin{equation}\label{eq:c}
\varkappa\colon\mathcal H\otimes_R\cO(U)\xrightarrow{\ \sim\ }H^1_{\mathrm{dR}}(A/U)
\end{equation}
which maps $F^1$ onto the Hodge filtration. It does not depend on the presentation, as a change of presentation is the identity on the universal vector extension~\eqref{eq:EQ}. The same construction applies to every pair $(S,U)$ as in \cref{app:crystal}; it is natural for homomorphisms and commutes with the base changes of \cref{lem:bc}, as $G^\vee$, $\mathcal P$ and its descent to the abelian parts pull back.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:gm}
\begin{enumerate}
\item\label{lem:gm-a} For each of the derivations $D=q_i\,\partial/\partial q_i$ and $D=\partial/\partial t_j$ of $R$, the isomorphism $\varkappa$ of~\eqref{eq:c} carries $\nabla_D$ to the Gauss--Manin connection contracted with $D$.
\item\label{lem:gm-b} In the basis $\hat{\mathbf e}$ of \cref{lem:frame}, the polarization form of $H^1_{\mathrm{dR}}(A/U)$ transported by $\varkappa$ has a constant matrix $J'$, and $N_i\in\mathfrak{sp}(J')$ for every $i$.
\end{enumerate}
\end{lemma}

The reduction of \cite[Prop.~1.3.5(3)]{MP19} to \cite[Ch.~III, Thm~9.4]{FaltingsChai} compares the Kodaira--Spencer maps of the two connections, so we give a proof.

\begin{proof}
\labelcref{lem:gm-a} Let $\epsilon^2=0$ and $j_1(a)=a$, $j_2(a)=a+\epsilon Da$; these are maps of log rings $R\to R[\epsilon]$, as $D\log q_i\in R$. For a smooth group scheme $H$ over a ring with a derivation $D$, an isomorphism $\tau\colon j_1^*H\to j_2^*H$ of groups that is the identity modulo $\epsilon$ is the same as a derivation $D_H$ of $\cO_H$ over $D$ that commutes with the group law, by $\tau^\sharp(b\otimes1)=b+\epsilon D_H(b)$; and $\tau$ carries $j_1^*P$ to $j_2^*P$ for a point $P$ if and only if $D_H$ commutes with the evaluation at $P$. Two such derivations differ by a vector field which is a homomorphism from $H$ to the vector group of $\Lie H$. The connection $s\mapsto(j_2^*s-\eta(j_1^*s))/\epsilon$ on $(\Lie H)^\vee$, with $\eta$ the inverse transpose of the Lie map of $\tau$ \cite[1.1.3]{MP19}, is the action of $D_H$ on the cotangent space at the origin.

\emph{Step 1: the $1$-motive.} Let $K$ be the fraction field of $R$. By \cite[Lemma~3.4]{BP10}, $E(\widetilde G)_K$ has a unique derivation over $D$ commuting with the group law. As a group, $E=E(\widetilde G)\times(Y\otimes\mathbb G_a)$, with $z_1^\natural(y)=(\psi(y),y\otimes1)$ for a homomorphism $\psi$ \cite[\S2.3]{ABV05}. So there is a derivation $D_{\mathrm{cl}}$ of $\cO_{E_K}$ over $D$ that commutes with the group law and with the evaluation at the points $z_1^\natural(y)$: its isomorphism is $\tau_{\mathrm{cl}}(e,a)=(\tau_{\widetilde G}(e)\,\delta(a),a)$, where $\tau_{\widetilde G}$ is that of $E(\widetilde G)$ and $\delta$ is the linear map from $Y\otimes\mathbb G_a$ to the kernel of the reduction modulo $\epsilon$ with $\delta(y\otimes1)=j_2^*\psi(y)\,\tau_{\widetilde G}(j_1^*\psi(y))^{-1}$. It is unique: a homomorphism from $E_K$ to a vector group vanishes on $E(\widetilde G)_K$, so it is a linear map on $Y\otimes\mathbb G_a$, determined by its values at the $y\otimes1$. Let $L=D\log f_0\colon Y\to\operatorname{Hom}(X^*,R)=\Lie T$, that is $L(y)(\chi)=D(f_0(y)(\chi))/f_0(y)(\chi)$, extended linearly to $Y\otimes\mathbb G_a$, and let $\partial_L$ be the vector field $e\mapsto L(\pi(e))\in\Lie T\subset\Lie E$. Then
\[
D_Q=D_{\mathrm{cl}}+\partial_L
\]
commutes with the group law, and with the evaluation at the points $z^\natural(y)$ of~\eqref{eq:EQ}: its isomorphism is $e\mapsto\tau_{\mathrm{cl}}(e)\cdot(1+\epsilon L(\pi(e)))$, the restriction of $\tau_{\mathrm{cl}}$ to the torus $T$ is the identity, and $\chi(j_2^*f_0(y))=\chi(j_1^*f_0(y))\,(1+\epsilon L(y)(\chi))$. So $D_Q$ is the derivation of the universal vector extension~\eqref{eq:EQ} of $Q_U$.

\emph{Step 2: the crystal.} We claim that $\nabla_D$ on $\mathcal H=(\Lie E)^\vee$ is the action of $D_Q$. The connection $\nabla_D$ is the limit over $m$ of the transition maps of $\mathbb D(A)$ between the two lifts $j_1^*$, $j_2^*$ of the presentation to $(R/p^m)[\epsilon]$, where $(\epsilon)$ has the divided powers with $\epsilon^{[n]}=0$ for $n\ge2$. Here $j_2^*f_0=j_1^*f_0\cdot h$ with $h=1+\epsilon L$ and $\ell(h)=\epsilon L$, so by (N1)--(N3) of \cref{app:crystal} and the rule of (N2) the transition map is, on $\Lie E\otimes(R/p^m)[\epsilon]$,
\[
\Lie\zeta_m+\epsilon\,L\circ\pi,
\]
where $\zeta_m\colon j_1^*E\to j_2^*E$ is the isomorphism of (N1) over $(R/p^m)[\epsilon]$. By Step~1 it suffices to show that $\lim_m\Lie\zeta_m=\Lie\tau_{\mathrm{cl}}$. Let $\widehat R_{(p)}$ be the $p$-adic completion of the localization of $R$ at the prime $(p)$, a complete discrete valuation ring with uniformizer $p$ containing $R$, and $F\supset K$ its fraction field; $D$ extends to $\widehat R_{(p)}$, by the quotient rule and by continuity. By (N1) the $\zeta_m$ are compatible with each other and with base change to $\widehat R_{(p)}$, and they respect the arrows. So they define a continuous derivation $\widehat D$ over $D$ of the structure sheaf of the $p$-adic completion of $E$ over $\widehat R_{(p)}$, commuting with the group law and with the evaluation at the points $z_1^\natural(y)\in E(\widehat R_{(p)})$. On an affine open subscheme $\operatorname{Spec}\Lambda$ of $E$ over $\widehat R_{(p)}$, the derivation $D_{\mathrm{cl}}$ maps $\Lambda$ into $p^{-N}\Lambda$ for some $N$, as $\Lambda$ is finitely generated; so it extends to $\widehat\Lambda[1/p]$, and $\widehat D-D_{\mathrm{cl}}$ is an $F$-linear derivation of $\widehat\Lambda[1/p]$. These glue to an analytic vector field on the rigid generic fiber $E^\circ$ of the completion, an open subgroup of $E_F^{\mathrm{an}}$, compatible with the group law. Contracting it with invariant differentials gives analytic functions $\theta$ on $E^\circ$ with $\theta(ee')=\theta(e)+\theta(e')$ and $\theta(z_1^\natural(y))=0$, and we show that such a function is zero. On $T^\circ$, the unit polycircle, $\theta$ is a Laurent series with $\theta(st)=\theta(s)+\theta(t)$, so it vanishes; hence $\theta$ on $E(\widetilde G)^\circ$ descends to $E(B)^\circ$, as $E(\widetilde G)\to E(B)$ is a Zariski locally trivial $T$-torsor. Here $E(B)=E(\widetilde G)/T$ is the universal vector extension of $B$. On the kernel of $E(B)^\circ\to B^{\mathrm{an}}$, a closed polydisc in the vector kernel of $E(B)$, $\theta$ is an additive convergent power series in characteristic zero, so a linear form $\lambda$. The push-out $E_\lambda$ of $E(B)_F$ along $\lambda$ is an extension of $B_F$ by $\mathbb G_a$. As $B$ is proper, $E(B)^\circ$ maps onto $B^{\mathrm{an}}$, and $(e,a)\mapsto\theta(e)+a$ on $E(B)^\circ\times\mathbb G_a^{\mathrm{an}}$ descends to an analytic homomorphism $E_\lambda^{\mathrm{an}}\to\mathbb G_a^{\mathrm{an}}$ which is the identity on $\mathbb G_a$. So the $\mathbb G_a$-torsor $E_\lambda$ over $B_F$ is analytically trivial, hence trivial, as $H^1(B_F,\cO)\to H^1(B_F^{\mathrm{an}},\cO)$ is an isomorphism \cite[(A.1.1), p.~1114]{Conrad06}; a section through the origin is a homomorphism, as regular functions on $B_F\times B_F$ are constant, so the extension $E_\lambda$ splits, and $\lambda=0$ by the universal property of $E(B)$. Now $\theta$ factors through the proper connected $B^{\mathrm{an}}$, so it is constant, hence zero. So $\theta$ vanishes on $E(\widetilde G)^\circ$ and descends to the closed polydisc $(Y\otimes\mathbb G_a)^\circ$, where it is linear and vanishes at the points $y\otimes1$; so $\theta=0$. Hence $\widehat D=D_{\mathrm{cl}}$ on $\widehat\Lambda[1/p]$ for a neighborhood $\operatorname{Spec}\Lambda$ of the origin, the two derivations act in the same way on the cotangent space at the origin, and the claim follows.

\emph{Step 3: the quotient.} By Steps~1 and~2 it remains to show that $\varkappa$ carries the action of $D_Q$ on $(\Lie E_U)^\vee$ to the Gauss--Manin connection. We work after base change to $K$, without changing the notation. Let $\tau_Q\colon j_1^*E_U\to j_2^*E_U$ be the isomorphism of $D_Q$. The Gauss--Manin connection is the derivative of the unique isomorphism $\tau_A\colon j_1^*E_A\to j_2^*E_A$ lifting the identity \cite[Facts~H.1, H.2 and Cor.~H.5(i)]{BP10}; this is an identity of algebraic connections on the moduli space of principally polarized abelian varieties with a level structure, which may be tested on complex curves. So we have to show that $\tau_Q$ induces $\tau_A$. Let $L_0$ be the completion of $K$ for the absolute value $\lvert\sum a_{\mathbf n}\underline q^{\mathbf n}\rvert=\max\lvert a_{\mathbf n}\rvert p^{-\lvert\mathbf n\rvert}$, a complete discretely valued field. It contains $R[1/q_1\cdots q_a]$, its ring of integers contains $R$, the map from $R$ to it is local, and $D$ extends to $L_0$ with $\lvert Da\rvert\le p\lvert a\rvert$. So it suffices to compare $\tau_Q$ and $\tau_A$ over $L_0$, where $j_2$ is an isometry into $L_0[\epsilon]$ with the norm $\max(\lvert a\rvert,p^{-1}\lvert b\rvert)$ of $a+\epsilon b$. By \cref{lem:bc}\labelcref{lem:bc-i} below, applied to $R$ and the ring of integers of $L_0$, the degeneration datum of $A_{L_0}$ is the base change of $Q_U$. So $A_{L_0}^{\mathrm{an}}$ is the quotient of $\widetilde G_{L_0}^{\mathrm{an}}$ by the closed discrete subgroup $z(Y)$, by \cref{lem:unif}. We check the comparison on universal vector extensions (compare \cite[Prop.~4.2 and Thms~4.6, 4.11]{Maculan24}). Work over the ring of integers of $L_0$ and put $H=\widetilde G^\vee_1=G^\vee_1$, using the canonical identification. In the proof of \cite[Ch.~III, Thm~9.4, p.~85]{FaltingsChai} one takes a relatively complete model $\widetilde P'$ of $\widetilde G$ and a $Y$-equivariant line bundle on $\widetilde P'\times H$ extending $\widetilde{\mathcal P}|_{\widetilde G\times H}$. Its formal quotient algebraizes on $P'\times H$, where $P'$ is the corresponding projective model, and restricts on $G\times H$ to $\mathcal P|_{G\times H}$. On the generic fiber the action of $y$ on rigidified trivializations is translation by $z^\natural(y)$ \cite[Ch.~III, \S6, p.~73, and \S9, pp.~82--83]{FaltingsChai}. Indeed, replacing $z_1(y)$ by $z_1(y)f_0(y)$ adds the canonical torus translation on the bundle pulled back from the abelian parts.

Write $u$ for the map of \cref{lem:unif} and suppress the base change to $L_0$. Applying its proof with $\widetilde P'$ gives the same $u$, since the maps coincide on the generic fiber of the formal completion of $\widetilde G$. Thus on $\widetilde G^{\mathrm{an}}\times H^{\mathrm{an}}$ we have a $Y$-equivariant identification of $\widetilde{\mathcal P}^{\mathrm{an}}$ with $(u\times1)^*\mathcal P^{\mathrm{an}}$, both restricted to this neighborhood. Indeed, the transition functions in local frames pass to the generic fiber on the same affinoid domains, and $P'\times H$ is proper. On $\widetilde G^{\mathrm{an}}\times0$ the rigidifications differ by a $Y$-invariant unit, hence by a constant as $A$ is proper and geometrically connected. Normalizing along $0\times H^{\mathrm{an}}$ by a unit pulled back from $H^{\mathrm{an}}$ therefore respects both rigidifications and preserves equivariance.

Taking trivializations equal to the rigidification at the dual origin gives an isomorphism of torsors under the common vector kernel $V$ from $E^{\mathrm{an}}$ to $u^*E_A^{\mathrm{an}}$. Its composite $\psi'$ with projection to $E_A^{\mathrm{an}}$ sends $0$ to $0$ and is invariant under translation by $z^\natural(Y)$. Its defect of additivity has values in $V$ and, by equivariance for $V$ in each argument, factors through $\widetilde G^{\mathrm{an}}\times\widetilde G^{\mathrm{an}}$. It descends by $Y\times Y$-invariance to $A^{\mathrm{an}}\times A^{\mathrm{an}}$, so is constant and hence zero. As a base change of $u$, the homomorphism $\psi'$ is surjective and a local isomorphism with kernel $z^\natural(Y)$. On the generic fiber of the completion of $E$ it differs from the formal comparison underlying~\eqref{eq:c} by a homomorphism to $V$ vanishing on the vector kernel. This factors through the generic fiber of the completion of $\widetilde G$ and vanishes by the Laurent series argument on the unit torus and properness of $B$, as in Step~2. As $j_2$ is an isometry, the pullback along $j_2$ commutes with analytification and with this quotient. Now $\tau_Q$ carries $j_1^*z^\natural$ to $j_2^*z^\natural$, so its analytification induces an isomorphism $\tau'\colon j_1^*E_{A_{L_0}}^{\mathrm{an}}\to j_2^*E_{A_{L_0}}^{\mathrm{an}}$ of analytic groups lifting the identity. Then $\tau_A^{-1}\tau'=1+\epsilon\,\eta$ for a homomorphism $\eta$ of analytic groups from $E_{A_{L_0}}^{\mathrm{an}}$ to the vector group of $\Lie E_{A_{L_0}}$. Every analytic function on $E_{A_{L_0}}^{\mathrm{an}}$ is constant \cite[Thm~D]{Maculan22}, so $\eta=0$. Hence $\tau'=\tau_A$, and the two connections agree on Lie algebras.

\labelcref{lem:gm-b} The polarization form is horizontal for the Gauss--Manin connection. So by \labelcref{lem:gm-a} and \cref{lem:frame}\labelcref{lem:frame-b} its matrix $J''$ in $\hat{\mathbf e}$, whose entries are power series over $K_0$ converging on the open unit polydisc divided by a monomial in the $q_i$, satisfies
\[
q_i\,\partial J''/\partial q_i=N_i^{\mathsf t}J''+J''N_i,\qquad\partial J''/\partial t_j=0.
\]
The operator $\mathcal N_i\colon C\mapsto N_i^{\mathsf t}C+CN_i$ is nilpotent, and the coefficient $C_{\mathbf n}$ of $\underline q^{\mathbf n}$ in $J''$ satisfies $(n_i-\mathcal N_i)C_{\mathbf n}=0$ for the exponent $n_i$ of $q_i$, and vanishes if the exponent of some $t_j$ is not zero. So $C_{\mathbf n}=0$ for $\mathbf n\ne0$, and $J'=C_0$ satisfies $N_i^{\mathsf t}J'+J'N_i=0$.
\end{proof}

\emph{Base change.} The degeneration data and the functor $\mathbb D$ behave as follows under base change.

\begin{lemma}\label{lem:bc}
Let $(S,U)$ and $(S',U')$ be pairs as in \cite[\S1.2]{MP19}: $S=\operatorname{Spec}R$ and $S'=\operatorname{Spec}R'$ with $R$, $R'$ normal complete noetherian local rings, and $U$, $U'$ the complements of effective Cartier divisors, with the associated log structures \cite[1.3.1]{MP19}. Let $\alpha\colon S'\to S$ be induced by a local homomorphism $R\to R'$ with $\alpha(U')\subseteq U$; it is then a morphism of log schemes. Let $A$ be an object of $\mathrm{DEG}(S,U)$ with semiabelian model $G$ over $S$, and put $A'=(\alpha^*G)|_{U'}$, an object of $\mathrm{DEG}(S',U')$.
\begin{enumerate}
\item\label{lem:bc-i} The degeneration datum of $A'$ over $(S',U')$ is the pullback of that of $A$: the abelian part, $X^*$, $Y$, $c$, $c^\vee$ and the period trivialization $\tau$ of $A'$, equivalently the period homomorphism $z$, are the pullbacks of those of $A$, with no ambiguity by units, compatibly with any polarization of $A$ and its pullback; and so is the trivialization $\psi$ attached to the pullback of an invertible sheaf $\mathcal L$ on $G$, rigidified along the zero section, whose restriction to the generic fiber is ample, for the pullback of a cubical descent of $\mathcal L$.
\item\label{lem:bc-ii} Suppose that $p$ lies in the maximal ideals of $R$ and $R'$, and let $\mathbb D$ be normalized as in \cref{app:crystal}. There is a canonical isomorphism $\mathbb D(A')\cong\alpha^*\mathbb D(A)$ of log Dieudonné crystals with weight filtrations over $(S',U')$, compatible with Frobenius, Verschiebung, the Hodge filtrations and the comparison isomorphisms~\eqref{eq:c} over $U'$; in particular it is horizontal on evaluations. Every homomorphism $f\colon A_1\to A_2$ in $\mathrm{DEG}(S,U)$ gives a morphism $\mathbb D(f)\colon\mathbb D(A_2)\to\mathbb D(A_1)$ of such crystals, compatible with this isomorphism, and with $\varkappa\circ\mathbb D(f)=f^*\circ\varkappa$ over $U$.
\end{enumerate}
\end{lemma}

\begin{proof}
After a finite étale base change of $S$, pulled back to $S'$ and undone by descent at the end, the tori below are split; we work on each local component. Fix an invertible sheaf $\mathcal L$ on $G$, rigidified along the zero section, whose restriction $\mathcal L_\eta$ to the generic fiber is ample; such sheaves exist by Raynaud \cite[Ch.~III, \S2, p.~56]{FaltingsChai}. Let $\mathfrak q$ be the kernel of $R\to R'$, $D=R_{\mathfrak q}$, and $F'$ the fraction field of $R'$. The generic point of $S'$ lies in $U'$, so $\mathfrak q\in U$, and $\operatorname{Spec}D\subseteq U$, as $U$ is open. Hence $G_D$ is an abelian scheme, and $\mathcal L_D$ is ample, as the ample locus is open and closed \cite[Ch.~I, 1.10(b)]{FaltingsChai}.

\labelcref{lem:bc-i} As $R\to R'$ is local and continuous, the formal completion of $G$ along its closed fiber pulls back to that of $\alpha^*G$. So do its torus and the lifts of the torus to all infinitesimal levels \cite[Exp.~IX, Thm~3.6]{SGA3II}, which are unique as $G$ is commutative, and hence the formal abelian quotient and the formal extension. The abelian part $B$ is the algebraization of the formal abelian quotient, unique as $B$ is proper \cite[Thm~5.4.1]{EGAIII1}. The Raynaud extension is the algebraization of the formal extension, and is given by $X^*$ and $c\colon X^*\to B^\vee$, where $c(\chi)$ is the negative of the class of the algebraization of the push-out of the formal extension along $\chi$ \cite[Ch.~II, \S1, p.~34]{FaltingsChai}, with the sign of \cite[Ch.~II, \S5, p.~43, and Thm~6.2(1)]{FaltingsChai}; so $B$, $X^*$, $c$ and the Raynaud extension pull back. The semiabelian scheme $G^\vee$ of \cite[Ch.~II, \S2, p.~35]{FaltingsChai} restricts over $U$ to the dual of $A$, so $\alpha^*G^\vee$ restricts over $U'$ to the dual of $A'$ and is the semiabelian scheme attached to $A'$, by the uniqueness of semiabelian extensions over a normal base \cite[Ch.~I, Prop.~2.7]{FaltingsChai}. The biextension of \cite[Ch.~II, \S2, p.~35]{FaltingsChai} on $G\times G^\vee$ pulls back to a biextension that restricts over $U'$ to the Poincaré biextension of $A'$, hence to the one attached to $A'$, which is the unique such extension; so its descent to the abelian parts pulls back as well. Applying the first step to $G^\vee$ gives $Y$ and $c^\vee$, with the same sign, and the identification of the abelian part of $G^\vee$ with the dual of $B$. A polarization extends to a homomorphism $G\to G^\vee$ \cite[Ch.~I, Prop.~2.7]{FaltingsChai}, and the extension of the pullback is the pullback.

Pull back a cubical descent of the formal completion $\mathcal L_{\mathrm{for}}$ of $\mathcal L$ along the closed fiber to the formal abelian quotient \cite[Ch.~II, \S3, p.~36, (i), and \S5, p.~43]{FaltingsChai}. The Fourier projections $\sigma_\chi$ from $\Gamma(G,\mathcal L)$ to $\Gamma(B,\mathcal M_\chi)$ then satisfy $\sigma'_\chi\circ\alpha^*=\alpha^*\circ\sigma_\chi$. Each $\Gamma(B,\mathcal M_\chi)$ is free of finite rank, and its formation commutes with base change. By flat base change to $D$ and base change for the ample sheaf $\mathcal L_D$, the image of $\Gamma(G,\mathcal L)$ spans $\Gamma(G_{F'},\mathcal L_{F'})$. Since $\sigma'_\chi\ne0$ \cite[Ch.~II, Thm~5.1(i)]{FaltingsChai} and its target is torsion free, for every $\chi$ there is $s\in\Gamma(G,\mathcal L)$ such that $\sigma_\chi(s)$ has a coordinate outside $\mathfrak q$. Let $\phi_{\mathcal L}\colon Y\to X^*$ be the homomorphism attached to $\mathcal L$. In integral frames, \cite[Ch.~II, Thm~5.1(ii)]{FaltingsChai} reads $\sigma_{\chi+\phi_{\mathcal L}(y)}(s)=m(y,\chi)\,C_{y,\chi}\,\sigma_\chi(s)$, with $m(y,\chi)=\psi(y)\tau(y,\chi)$ and $C_{y,\chi}$ an integral isomorphism. Choosing $s$ as above for $\chi$, resp.\ for $\chi+\phi_{\mathcal L}(y)$, gives $m(y,\chi)\in D$, resp.\ $m(y,\chi)^{-1}\in D$. The relation holds over $D$ and specializes to $F'$, where it is the relation for $(\alpha^*G,\alpha^*\mathcal L)$ evaluated on $\alpha^*s$. Since $\sigma'_\chi(\alpha^*s)\ne0$ for a suitable $s$, the uniqueness in \cite[Ch.~II, 5.2(a)]{FaltingsChai} gives $m'(y,\chi)=\alpha^*m(y,\chi)$. For $\chi=0$ this is $\psi'=\alpha^*\psi$; dividing gives $\tau'=\alpha^*\tau$ at the generic point of $S'$, hence on the integral scheme $U'$. The result for $\tau$ does not depend on $\mathcal L$ \cite[Ch.~III, Cor.~7.2]{FaltingsChai}.

\labelcref{lem:bc-ii} \emph{The site and the values.} Both crystals are evaluated on the test objects $Z\hookrightarrow\widetilde Z$ of \cref{app:crystal} over $(S',M_{S'})$, and $\alpha^*\mathbb D(A)$ assigns to such an object the value of $\mathbb D(A)$ on the same closed immersion, viewed over $(S,M_S)$ through $\alpha$. After a finite étale base change of $S$ the torus is split; the construction below is canonical, so it descends. Let $z_1$ be a presentation of $A$. By \labelcref{lem:bc-i}, $\alpha^*z_1$ is a presentation of $A'$, with $1$-motive $\alpha^*Q^{\mathrm{cl}}$ and $f_0'=\alpha^*f_0$. Let $Z\hookrightarrow\widetilde Z$ be a test object, with ideal $I$; we work locally, where $p^m=0$. The lift module of (N2) of \cref{app:crystal} involves only $Y$, $X^*$, the restriction $f_0|_Z$ and the surjection $M^{\mathrm{gp}}_{\widetilde Z}\to M^{\mathrm{gp}}_Z$ with kernel $1+I$; the logarithm $\ell$ is a finite sum, as $(n-1)!$ is divisible by $p^m$ for large $n$, also for $p=2$, and it is additive by the identities of divided powers. Lifting $f_0|_Z$ on a basis of $Y$ gives local splittings, which differ on overlaps by the coordinate changes of (N2). Then $\mathbb D(f_0')$ and $\alpha^*\mathbb D(f_0)$ have the same values, with the same transition maps and the same maps (N4). The classical summand is the Dieudonné crystal of the $p$-divisible group of $Q^{\mathrm{cl}}$, as an extension of that of $\widetilde G$ by $\operatorname{Hom}(Y,\mathbf 1)$; its value is computed from the kernel of $p^m$, a finite locally free group scheme, and commutes with base change \cite[Thm~3.3.3(ii), Prop.~2.3.6]{BBM82}; in the normalization (N1), a lift of $H|_Z$ and its universal extension are the same over $S$ and over $S'$. Hence the Baer sums (N3) agree, with their weight filtrations, Frobenius and Verschiebung. The identification of the sums for two presentations $z_1$ and $z_1u$ in \cref{app:crystal} uses the $1$-motive with the arrow $(z_1,u)$, the unit comparison on the same test object, and the multiplication of lift modules. All three commute with $\alpha^*$, and the identifications compose; so the isomorphism does not depend on the presentation. It is compatible with the morphisms of test objects, in particular with those of the logarithmic first-order neighborhood of the diagonal, so it is horizontal on evaluations.

\emph{The Hodge filtration and the comparison.} The universal vector extension $E$ of $Q^{\mathrm{cl}}$ and its vector kernel commute with base change, and $F^1$ is the annihilator of the Lie algebra of this kernel on both sides; so the Hodge filtrations agree. Over $U'$ the complex~\eqref{eq:EQ} of $A'$ is the pullback of that of $A$, by \labelcref{lem:bc-i}; so are $G^\vee$, the biextension $\mathcal P$ and its descent to the abelian parts, by the proof of \labelcref{lem:bc-i}, and with them the restrictions to first-order neighborhoods that define~\eqref{eq:c}; so the isomorphisms $\varkappa$ of $A$ and $A'$ correspond, also when $R\to R'$ is not injective.

\emph{Homomorphisms.} An isomorphism $\phi\colon A_1\to A_2$ in $\mathrm{DEG}(S,U)$ is an isomorphism of degeneration data \cite[Ch.~III, Thm~7.1]{FaltingsChai} and carries a presentation of $A_1$ to one of $A_2$. The independence of the presentation (\cref{app:crystal}) gives an isomorphism $\mathbb D(\phi)\colon\mathbb D(A_2)\to\mathbb D(A_1)$, compatible with composition, Frobenius, Verschiebung, the filtrations, $\alpha^*$ and $\varkappa$ \cite[A.1.10]{MP19}; on the graded pieces of $\mathcal W$ it is given by the maps of $Y$, of the abelian parts and of $X^*$. For a product $A_1\times A_2$ and the product of two presentations, all of (N1)--(N4) and $\varkappa$ are direct sums. Now let $f\colon A_1\to A_2$ be a homomorphism, and $\sigma_f$ the automorphism $(a,b)\mapsto(a,b+f(a))$ of $A_1\times A_2$. We let $\mathbb D(f)\colon\mathbb D(A_2)\to\mathbb D(A_1)$ be the component of $\mathbb D(\sigma_f)$ from the second summand to the first. It is a morphism of crystals with the compatibilities just listed; as $H^1_{\mathrm{dR}}(\sigma_f)$ has the component $f^*$, we get $\varkappa\circ\mathbb D(f)=f^*\circ\varkappa$ over $U$; on the graded pieces of $\mathcal W$ it is the transpose of $f_Y$, the map of the crystals of the abelian parts, and $f_{X^*}$, where $(\tilde f,f_Y)$ is the homomorphism of degeneration data of $f$ and $f_{X^*}(\chi)=\chi\circ\tilde f$.
\end{proof}

\emph{The crystal at a point.} Let $t$ be as in \cref{prop:close} and $\sigma$ an embedding counted; we write $t$ for $\sigma(t)$. Let $K'\subset\C_w$ be a finite extension of $K_w$ containing $k(t)$ over which the endomorphisms of $\cA_t$ considered are defined, with ring of integers $\cO'$, uniformizer $\pi$, residue field $k'\supseteq k_0$ and absolute ramification index $e$. Write $x(t)=\varpi^{e_w}\xi$, $v(\xi)>0$. The point is the composite $R\to\cO_w[[y]]\to\cO'$, $y\mapsto\xi$; let $a_i=\operatorname{ord}_\pi q_i(t)\ge1$. Expanding $q_i(t)/\pi^{a_i}$ and $t_j(t)$ in powers of $\pi$ with Teichmüller digits gives a continuous homomorphism
\[
\tilde t\colon R\to W(k')[[u]],\qquad q_i\mapsto u^{a_i}b_i(u),\quad t_j\mapsto\tau_j(u)\in uW(k')[[u]],
\]
with $b_i(0)$ a Teichmüller unit, whose composite with $u\mapsto\pi$ is the point. It carries the complement of $u=0$ into $U$, as it sends each $q_i$ to a unit times a power of $u$. Let $\mathcal E(u)$ be the Eisenstein polynomial of $\pi$ over $W(k')$, of degree $e$, and $S_\pi$ the $p$-adic completion of the subring of $W(k')[1/p][u]$ generated by $W(k')[u]$ and the $\mathcal E^{[n]}=\mathcal E(u)^n/n!$. Before completion this subring is free over $W(k')$ on the $u^i\mathcal E^{[n]}$ with $0\le i<e$ and $n\ge0$; the map $u\mapsto\pi$ kills those with $n\ge1$ and gives $S_\pi\to\cO'$, whose kernel has divided powers. As $\mathcal E^n=n!\,\mathcal E^{[n]}$ and $u^e\in(\mathcal E,p)$, the element $u$ is topologically nilpotent in $S_\pi$, so $W(k')[[u]]$ maps to $S_\pi$. With the log structure of $u$, which maps to that of $\pi$, each $\operatorname{Spec}\cO'/p^m\hookrightarrow\operatorname{Spec}S_\pi/p^m$ is a test object over $\operatorname{Spec}\cO'$ in the sense of \cref{app:crystal}; its ideal is nil, and it is not nilpotent, as $\mathcal E^{[1]}\mathcal E^{[p]}\cdots\mathcal E^{[p^j]}$ is $\mathcal E^{[1+p+\dots+p^j]}$ times a multinomial coefficient prime to $p$, there being no carries in the base-$p$ sum $1+p+\dots+p^j$. The semiabelian model of $\cA_t$ over $\cO'$ gives an object of $\mathrm{DEG}(\operatorname{Spec}\cO',\operatorname{Spec}K')$, with crystal $\mathbb D(\cA_t)$, on which the endomorphisms of $\cA_t$ over $K'$ act by \cref{lem:bc}\labelcref{lem:bc-ii}. We write $\mathbb D(\cA_t)(S_\pi)$ for the inverse limit over $m$ of its values on these test objects, as in \cite[1.4.6]{MP19}. It has a connection along $u\,\partial/\partial u$: the transition map of the crystal for the two maps $S_\pi\to S_\pi[\epsilon]$, $\epsilon^2=0$, with $u\mapsto u$ and $u\mapsto u(1+\epsilon)$. The second is defined, as $u\,\partial_u\mathcal E^{[n]}=(u\,\partial_u\mathcal E)\,\mathcal E^{[n-1]}$, and both are morphisms of test objects when $S_\pi[\epsilon]$ is given the ideal generated by $\epsilon$ and the kernel of $S_\pi\to\cO'$, with $\epsilon^{[n]}=0$ for $n\ge2$. Morphisms of crystals commute with this connection. Let $\Delta_\pi$ be the closed disc $\lvert u\rvert\le\lvert\pi\rvert=p^{-1/e}$, and $\cO(\Delta_\pi)$ the ring of power series over $W(k')[1/p]$ converging on it, with the supremum norm, whose unit ball is $p$-adically complete. Let $\log_0$ be the branch of the logarithm on $\C_w^\times$ with $\log_0p=0$, and put
\[
N_w=\sum_i\nu_iN_i,\qquad z_w(y)=\exp\Bigl(\sum_iN_i\bigl(\mu_i\log_0\varpi+\log_0\varepsilon_i(y)\bigr)\Bigr)H(y)^{-1}F^1_{\mathbf e}(y),
\]
with $\mu_i$, $\nu_i$, $\varepsilon_i$ of~\eqref{eq:qi}, and $H$ and the coordinates $F^1_{\mathbf e}$ of $F^1$ in $\mathbf e$ pulled back along $R\to\cO_w[[y]]$. Then $z_w$ is an analytic germ on $\lvert y\rvert<1$ with values in $\LG(J')$, for the matrix $J'$ of \cref{lem:gm}\labelcref{lem:gm-b}, and Plücker vector nonzero at $0$. As $\varkappa$ maps $F^1$ onto the Hodge filtration, which is Lagrangian for the polarization form, $H^{-1}F^1_{\mathbf e}$ is Lagrangian for $J'$ off the boundary, and $z_w(y)\in\LG(J')$ for $y\ne0$, as the $N_i$ lie in $\mathfrak{sp}(J')$, and by continuity for $y=0$.

\begin{lemma}\label{lem:Rf}
For every endomorphism $f$ of $\cA_t$ defined over $K'$ there is a matrix $R_f$ over $W(k')[1/p]$ with the following properties.
\begin{enumerate}
\item\label{lem:Rf-a} In the basis $\hat{\mathbf e}(t)\exp(-\sum_iN_i\log_0q_i(t))$ of $\mathcal H\otimes_RK'=\mathbb D(\cA_t)(\cO')\otimes K'$, the endomorphism $f$ acts by $R_f$. So $R_f$ preserves the Hodge filtration in this basis, which is
\begin{equation}\label{eq:finite-germ}
\exp(\log_0(\xi)N_w)\,z_w(\xi).
\end{equation}
\item\label{lem:Rf-b} $R_f$ commutes with $\Phi(0)\varphi$ on $W(k')[1/p]^{2g}$, hence with $\Psi^{[k':k_0]}$, and is block diagonal for $U_0\oplus U_1\oplus U_2$.
\item\label{lem:Rf-c} The map $f\mapsto R_f$ is additive and unital and reverses products, and the Rosati adjoint of $f$ goes to the adjoint of $R_f$ for $J'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cref{lem:bc} to $\tilde t$ and then to $W(k')[[u]]\to\cO'$, $u\mapsto\pi$. Modulo $p^m$, for every $m$, the maps $R\to W(k')[[u]]\to S_\pi$ are morphisms of test objects from \mbox{$\operatorname{Spec}\cO'/p^m\hookrightarrow\operatorname{Spec}S_\pi/p^m$} to $\operatorname{Spec}W(k')[[u]]/p^m$ and from there to $\operatorname{Spec}R/p^m$, the last two with the identity as closed immersion. With the transition maps of the crystals, in the limit over $m$, this gives, as in the proof of \cite[Prop.~1.4.8]{MP19}, parallel isomorphisms
\[
S_\pi\otimes_{\tilde t,R}\mathcal H\cong S_\pi\otimes_{W(k')[[u]]}\mathbb D(\mathcal G_{\tilde t})(W(k')[[u]])\cong\mathbb D(\cA_t)(S_\pi),
\]
compatible, at $u=\pi$, with the isomorphisms $\varkappa$ of~\eqref{eq:c}, where $\mathcal G_{\tilde t}$ is the pullback of $\mathcal G^{\mathrm{tor}}$ along $\tilde t$. Where the Frobenius lifts do not commute with $\tilde t$, the Frobenius is transported through the crystal. Guo and Yang evaluate a crystal at a point over a ramified extension on formal schemes of topologically finite type with the standard log structure, for a local system on the whole generic fiber \cite[Thm~5.3]{GY24}; this chart is not of topologically finite type, its log structure is the horizontal one of the boundary, and its local system lives only off the boundary. On $\Delta_\pi$, $\lvert\mathcal E(u)\rvert\le p^{-1}$, so $\lvert\mathcal E(u)^n/n!\rvert\le p^{-n+v_p(n!)}\le1$, and $S_\pi$ maps into the unit ball of $\cO(\Delta_\pi)$. Evaluation at $\pi$ on $\cO(\Delta_\pi)$ restricts on $S_\pi$ to the structural map $S_\pi\to\cO'$. The basis $\hat{\mathbf e}$ pulls back to $\Delta_\pi$, as all the coordinates have norm less than one there. Let $A_f$ be the matrix of $f$ in the basis $\tilde t^*\hat{\mathbf e}$, with entries in $\cO(\Delta_\pi)$. Let $\lambda$ be a formal variable, and extend $u\,\partial_u$ from the coefficients to $\cO(\Delta_\pi)[\lambda]$ by $D=u\,\partial_u+\partial_\lambda$, so that $D\lambda=1$. Put $\beta_i(u)=\log(b_i(u)/b_i(0))$, which converges on $\Delta_\pi$ and vanishes at $0$, $\Omega=\sum_iN_i(a_i+u\,\partial_u\beta_i)$, and
\[
\Xi(u,\lambda)=\exp\Bigl(-\sum_iN_i\bigl(a_i\lambda+\beta_i(u)\bigr)\Bigr).
\]
As $N_iN_j=0$, $\Xi$ is a polynomial in $\lambda$ of degree at most one, and $D\Xi=-\Omega\Xi$. In $\tilde t^*\hat{\mathbf e}$ the connection along $u\,\partial_u$ is $u\,\partial_u+\Omega$, since $\tilde t^*\nabla=d+\sum_iN_i(a_i\,du/u+d\beta_i)$. As $f$ commutes with the connection, $u\,\partial_uA_f=A_f\Omega-\Omega A_f$, and $\Theta=\Xi^{-1}A_f\Xi$, with entries in $\cO(\Delta_\pi)[\lambda]$, satisfies $D\Theta=0$. Writing $\Theta=\sum_{n\ge0}\Theta_n(\lambda)u^n$ gives $(n+\partial_\lambda)\Theta_n=0$. For $n>0$ the operator $n+\partial_\lambda$ is invertible on polynomials in $\lambda$, so $\Theta_n=0$; and $\partial_\lambda\Theta_0=0$. So $\Theta$ is a constant matrix $R_f$ over $W(k')[1/p]$. The same argument shows that a matrix over $\cO(\Delta_\pi)$ that commutes with the connection and vanishes at $u=\pi$ is zero.

\labelcref{lem:Rf-a} At $u=\pi$, evaluation is the structural map, so $A_f(\pi)$ is the matrix of $f$ on \mbox{$\mathbb D(\cA_t)(\cO')\otimes K'$} in the basis $\hat{\mathbf e}(t)$; by \cref{lem:bc}\labelcref{lem:bc-ii} it is the matrix of $f^*$ on $H^1_{\mathrm{dR}}(\cA_t/K')$ in the basis $\varkappa(\hat{\mathbf e}(t))$, so $f$ preserves the Hodge filtration there. Specialize $\lambda$ to $\log_0\pi$. As $b_i(0)$ is a root of unity, $a_i\log_0\pi+\beta_i(\pi)=\log_0q_i(t)$, so $f$ acts by $R_f$ in the basis $\hat{\mathbf e}(t)\exp(-\sum_iN_i\log_0q_i(t))$. By~\eqref{eq:qi}, $\log_0q_i(t)=\mu_i\log_0\varpi+\nu_i\log_0\xi+\log_0\varepsilon_i(\xi)$, and a change of basis acts on coordinates by its inverse; so the Hodge filtration in this basis is~\eqref{eq:finite-germ}.

\labelcref{lem:Rf-b} At $u=0$ and $\lambda=0$ we have $\Xi=1$, so $R_f=A_f(0)$ is the action of $f$ on the fiber at $u=0$. The map $S_\pi\to W(k')$, $u\mapsto0$, is a divided power map: $\mathcal E(0)^n/n!\in pW(k')$, since $v_p(p^n/n!)\ge1$ for every $p$. Modulo $p^m$ it is then a morphism of test objects to $\operatorname{Spec}\cO'/p^m\hookrightarrow\operatorname{Spec}S_\pi/p^m$ from $\operatorname{Spec}k'\hookrightarrow\operatorname{Spec}W(k')/p^m$ with the log structure whose generator maps to $0$, and the fiber is the evaluation on this log point over $W(k')$, which the log map of the chart with $q_i\mapsto u^{a_i}b_i(0)$ identifies with the fiber of $\mathcal H$ at the origin; this map respects the Frobenius lifts, as $\varphi(b_i(0))=b_i(0)^p$ and the log generator goes to its $p$-th power. Hence $R_f$ commutes with $\Phi(0)\varphi$, and with its power $\Psi^{[k':k_0]}$, whose splitting is that of \cref{lem:frame}\labelcref{lem:frame-c}.

\labelcref{lem:Rf-c} By \labelcref{lem:Rf-a}, $A_f(\pi)$ is the matrix of $f^*$ on $H^1_{\mathrm{dR}}(\cA_t/K')$, which is additive and unital in $f$ and reverses products. Then $A_{f+g}-A_f-A_g$, $A_{fg}-A_gA_f$ and $A_1-1$ commute with the connection and vanish at $u=\pi$; hence they are zero, and $f\mapsto R_f$ is additive and unital and reverses products. In the basis $\varkappa(\hat{\mathbf e}(t))$ the polarization form of $H^1_{\mathrm{dR}}(\cA_t/K')$ has the matrix $J'$ of \cref{lem:gm}\labelcref{lem:gm-b}, as $\varkappa$ and the polarization form commute with base change (\cref{lem:bc}\labelcref{lem:bc-ii}) and $J'$ is constant; and for the Rosati adjoint $f^\dagger$ of $f$, $(f^\dagger)^*$ is the adjoint of $f^*$ for this form, as the Rosati involution is the adjoint for the Riemann form on $H_1(\cA_t(\C),\Q)$; this passes to de Rham cohomology by comparison through an embedding in $\C$ of a number field of definition, as in the proof of \cref{lem:small-f}. The adjoint of $A_f(\pi)$ for $J'$ is $A_{f^\dagger}(\pi)$. As the $N_i$ lie in $\mathfrak{sp}(J')$ and $N_iN_j=0$, $\Xi$ is symplectic for $J'$; and $R_f=\Xi^{-1}A_f\Xi$ at $u=\pi$, $\lambda=\log_0\pi$. This gives the second.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:Rf-size}
There are $c$ and matrices $E_j$ over $K_0$, block diagonal for $U_0\oplus U_1\oplus U_2$, with the following property. Let $t$ and $\sigma$ be as above, with $d=[k(t):\Q]$ and $h=h(t)$ large, and $f$ as in \cref{lem:small-f}. Then $R_f=\sum_jm_jE_j$ with integers $m_j$ of absolute value at most $c\,(dh)^c$, and $R_f$ is self-adjoint for $J'$ and semisimple with $n$ eigenvalues, each of multiplicity $2g/n$.
\end{lemma}

\begin{proof}
By \cref{lem:Rf}\labelcref{lem:Rf-b}, $R_f$ is block diagonal, with blocks the actions of $f$ on the graded pieces of $\mathcal W$. By the description of these pieces and \cref{lem:bc}, they are the transpose of $f_Y$ on $U_0=\operatorname{Hom}(Y,K_0)$, the map $f_{X^*}$ on $U_2=X^*\otimes K_0$, and the crystalline realization of the reduction $f_{B_*}$ of the abelian part of $f$ on $U_1$. Here $(\tilde f,f_Y)$ is the morphism of degeneration data over $\cO'$ with $f=M(\tilde f,f_Y)$, unique by \cite[Ch.~III, Thm~7.1, Cor.~7.2]{FaltingsChai}, $f_{X^*}$ is the map $\chi\mapsto\chi\circ\tilde f$ on the characters of the torus, and $g\mapsto g_Y$ respects composition.

Let $z\colon Y\to\widetilde G(K')$ be the period homomorphism of $\cA_t$. The degeneration data of $\cA_t^\vee$ are $(\widetilde G^\vee,z^\vee\colon X^*\to\widetilde G^\vee(K'))$ \cite[Ch.~III, \S6]{FaltingsChai}, and by the proof of \cite[Ch.~III, Thm~7.1]{FaltingsChai} $g_Y$ is the map on character groups induced by $g^\vee$ on the tori of the duals. Hence, for the principal polarization $\lambda_t$, $(\lambda_t)_Y=\phi\colon Y\to X^*$ is the isomorphism of \cite[Ch.~III, \S2]{FaltingsChai}, and $(f^\vee)_Y=f_{X^*}$. The Rosati adjoint $f^\dagger=\lambda_t^{-1}f^\vee\lambda_t$ has $(f^\dagger)_Y=\phi^{-1}f_{X^*}\phi$, and as $f=f^\dagger$, $f_{X^*}=\phi f_Y\phi^{-1}$.

We define $b(y,\chi)$ for $y\in Y$ and $\chi\in X^*$. The push-out of $\widetilde G$ along $\chi$ is a $\mathbb G_m$-torsor over the abelian part, over $\cO'$; its fiber over the point $c^\vee(y)$, the image of $z(y)$ in the abelian part \cite[Ch.~III, \S2, (5)]{FaltingsChai}, is the set of generators of a free $\cO'$-module of rank one, and the image of $z(y)$ in the push-out is a nonzero point of this module over $K'$. Let $b(y,\chi)\in K'^\times$ be its coordinate for a generator. It is defined up to a unit of $\cO'$, so $v(b(y,\chi))$ is well defined, and it is additive in $y$ and in $\chi$, as the period datum is bimultiplicative. In an integral frame, $b(y,\chi)$ represents the specialized period datum of \cite[\S2.5]{P51}: if its divisor on $\operatorname{Spec}\cO'$ has the coefficient $d(y,\chi)$ at the closed point, then $v(b(y,\chi))=d(y,\chi)/\operatorname{ord}_\pi(\varpi)$, which is the normalization $v(\varpi)=1$ of \cite[Lemma~2.10]{P51}. The map $\tilde f$ induces a map from the push-out along $f_{X^*}\chi$ to the push-out along $\chi$, defined over $\cO'$ and equivariant for the identity of $\mathbb G_m$, which carries the image of $z(y)$ to that of $\tilde fz(y)=z(f_Yy)$, so $v(b(f_Yy,\chi))=v(b(y,f_{X^*}\chi))$. In the basis of $Y$ of \cite[Lemma~2.10]{P51}, which has $r_w$ elements, the valuation form is $V(s)(y,y')=v(b(y,\phi y'))$, with matrix $A_0+m_0\,s\,\ell\otimes\ell$, where $s=v(\xi)$, $A_0$ is integral, positive semidefinite and positive definite on $\ker\ell$, and $m_0\ge1$. Hence $V(s)(f_Yy,y')=V(s)(y,\phi^{-1}f_{X^*}\phi y')=V(s)(y,f_Yy')$: $f_Y$ is self-adjoint for $V(s)$. As $\lvert\xi\rvert\le\lvert\varpi\rvert^{-e_w}(dh)^{-\gamma}$, we have $s\ge1$ once $h$ is large; then $V(s)\ge V(1)$, which is positive definite, the largest eigenvalue of $V(s)$ is $O(1+s)$, and $s\le c\,dh$ by the product formula for $x(t)$. By \cref{lem:Rf}\labelcref{lem:Rf-c}, $R_f$ is annihilated by the minimal polynomial $\mu_f$ of $f$, so the eigenvalues of $f_Y$ are among the $\tau(f)$, and by \cref{lem:small-f} the entries of $f_Y$ and of $f_{X^*}$ are at most $c(1+s)^{1/2}q(f)^{1/2}\le c(dh)^c$. The abelian part $f_B$ of $f$ is fixed by the Rosati involution of the polarization induced on the abelian part $B$ \cite[Ch.~III, \S2, Cor.~7.2]{FaltingsChai}, which reduces to a fixed polarization $\lambda_*$ of $B_*$, and $\mu_f(f_B)=0$. The reduction $f_{B_*}=\sum_jc_j\omega_j$, in a fixed $\Z$-basis $(\omega_j)$ of $\End(B_*)$, has $\Tr(f_{B_*}f_{B_*}^\dagger)=\Tr(f_{B_*}^2)\le2\dim B_*\,q(f)$ on a prime-to-$p$ Tate module, and as this trace form is positive definite, $\lvert c_j\rvert\le c(dh)^c$; if $B_*=0$ there is nothing to bound.

So $R_f=\sum_jm_jE_j$, where the $E_j$ are given in the splitting $U_0\oplus U_1\oplus U_2$ by matrix units on $U_0$ and $U_2$ in fixed bases of $Y$ and $X^*$ and by the crystalline realizations of the $\omega_j$ on $U_1$, and $\lvert m_j\rvert\le c(dh)^c$. By \cref{lem:Rf}\labelcref{lem:Rf-c}, $R_f$ is self-adjoint for $J'$ and $\mu_f(R_f)=0$, so $R_f$ is semisimple with eigenvalues among the $\tau(f)$. By \cref{lem:Rf}\labelcref{lem:Rf-a} and its proof, $R_f$ is conjugate to the matrix of $f^*$ on $H^1_{\mathrm{dR}}(\cA_t/K')$, so by \cref{lem:small-f} each $\tau(f)$ has multiplicity $2g/n$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:germ-dense}
The Zariski closure of the germ $z_w$ is $\LG(J')$.
\end{lemma}

\begin{proof}
A form vanishing on the germ at $0$ vanishes on $\lvert y\rvert<1$. Choose $t_1\in U_w$ with $x(t_1)\in\Qbar$ and $y_1=x(t_1)/\varpi^{e_w}\ne0$; then $t_1\in X^\circ(\Qbar)$. On $\lvert y-y_1\rvert<\lvert y_1\rvert$ the basis
\[
\Upsilon(y)=\hat{\mathbf e}(y)\exp\Bigl(-\sum_iN_i\log_0q_i(y)\Bigr)
\]
is horizontal for the pullback of $\nabla$ along $R\to\cO_w[[y]]$. In it the polarization form of $H^1_{\mathrm{dR}}$, transported by $\varkappa$, has the constant matrix $J'$ of \cref{lem:gm}\labelcref{lem:gm-b}, as the $N_i$ lie in $\mathfrak{sp}(J')$. The derivative along $y$ of a pulled-back section is the combination of its derivatives along the $q_i\,\partial/\partial q_i$ and $\partial/\partial t_j$ with coefficients the logarithmic derivatives of the $q_i(y)$ and the derivatives of the $t_j(y)$, and the Gauss--Manin connection commutes with base change; so by \cref{lem:gm}\labelcref{lem:gm-a} $\varkappa(\Upsilon)$, which we again write $\Upsilon$, is a horizontal basis of $H^1_{\mathrm{dR}}(\cA/X^\circ)$ on this disc for the Gauss--Manin connection, and $z_w=\exp(-\lambda N_w)F^1_\Upsilon$, where $F^1_\Upsilon$ is the Hodge filtration in $\Upsilon$ and $\lambda=\log_0y=\log_0y_1+\log(x/x(t_1))$. Let $\mathbf e_{\mathrm{alg}}$ be a basis of $H^1_{\mathrm{dR}}(\cA/X^\circ)$ over $k$ near $t_1$, with $\nabla\mathbf e_{\mathrm{alg}}=\mathbf e_{\mathrm{alg}}\Gamma$. Then $\Upsilon=\mathbf e_{\mathrm{alg}}M$ with $dM=-\Gamma M$ and $M(t_1)=M_1$, and the Hodge filtration in $\mathbf e_{\mathrm{alg}}$ is algebraic over $k$. For a form $Q$ of degree $D$ the Taylor coefficients of $Q(z_w)$ at $t_1$ in $x-x(t_1)$ are linear forms in the coefficients of $Q$ with coefficients in the field $K_1'$ generated by $k(t_1)$, the entries of $M_1$ and $N_w$, and $\log_0y_1$; it contains the entries of $J'$, the matrix of the polarization form in $\mathbf e_{\mathrm{alg}}M_1$. The forms of degree $D$ vanishing on the germ are the solutions of these linear equations, so they have a basis of forms with coefficients in $K_1'$. Embed $K_1'$ in $\C$ by some $\iota$. The series $\iota(M)$ solves $dM=-\Gamma^\iota M$ with value $\iota(M_1)$ at $\iota(t_1)$ and converges near $\iota(t_1)$, so $\mathbf e_{\mathrm{alg}}^\iota\iota(M)$ is a horizontal basis of the family over $X^\circ$ conjugate by $\iota|_k$, in which the polarization form has the matrix $\iota(J')$; and $\lambda^\iota=\iota(\log_0y_1)+\log(x/\iota(x(t_1)))$ has $d\lambda^\iota=dx/x$, and $\iota(N_w)\in\mathfrak{sp}(\iota(J'))$. By \cref{lem:dense} for the embedding $\iota|_k$, the transported germ is Zariski dense in $\LG(\iota(J'))$. A form over $K_1'$ vanishing on the germ of $z_w$ has image under $\iota$ vanishing on $\LG(\iota(J'))$, and by the Nullstellensatz over $K_1'$ for the equations of $\LG(J')$ it vanishes on $\LG(J')$. As $z_w$ takes values in $\LG(J')$, its Zariski closure is $\LG(J')$.
\end{proof}

\begin{proof}[Proof of \cref{prop:close} for $w$ finite]
For each embedding $\sigma$ counted, $\xi_\sigma=x(\sigma(t))/\varpi^{e_w}$ has $\lvert\xi_\sigma\rvert\le\lvert\varpi\rvert^{-e_w}(dh)^{-\gamma}$, and $\sigma\mapsto\xi_\sigma$ is injective. Let $f$ be as in \cref{lem:small-f}, and $K'$ a finite extension of $K_w$ containing $\sigma(k(t))$ over which $f$ is defined. By \cref{lem:Rf,lem:Rf-size}, $(\exp(\log_0(\xi_\sigma)N_w)z_w(\xi_\sigma),[m_\sigma])$ lies in the set $I$ of \cref{lem:rm-incidence} for $J'$, the $E_j$ and the number $n$ of eigenvalues of $f$, over $\C_w$, with $H([m_\sigma])\le T=(dh)^{a'}$ for a fixed $a'$; here $m_\sigma\ne0$, as $R_f$ has $n>1$ eigenvalues. By \cref{lem:germ-dense} the Zariski closure of the germ $z_w$ is $\LG(J')$, and \cref{cor:one-log} applies, with $\mathcal T=\{\exp(sN_w)\}=\{1+sN_w\}$, for each of the finitely many divisors $n>1$ of $g$; let $\beta$ and $C$ be the largest of its constants. If $\gamma>a'\beta$, then $\lvert\xi_\sigma\rvert\le\lvert\varpi\rvert^{-e_w}(dh)^{-\gamma}\le T^{-\beta}$ once $h$ is large, and at most $C$ embeddings $\sigma$ are counted.
\end{proof}

\subsection{Galois orbits}\label{sec:close-orbits}

\begin{proposition}\label{prop:rm-orbits}
There are a finite set $S_0$ of primes and $c_2,C_2>0$ with the following property. For all but finitely many $t\in X^\circ(\Qbar)$ such that $\End^0(\cA_{t,\Qbar})$ is a totally real field of degree $n>1$, and for every $m\le h(t)^{c_2}$ prime to $S_0$, the cyclic subgroups of order $m$ of $\cA_t$ fall into at most $C_2$ orbits under $\Gal(\Qbar/L)$, where $L\supseteq k(t)$ is the field of definition of the endomorphisms of $\cA_t$.
\end{proposition}

\begin{proof}
As at the end of the proof of \cref{thm:orbits}, we may assume that the torus of $\cA_P$ is split over $k$, since a finite extension of $k$ that splits it keeps the assumptions of this section. Take $S$, $m_0$ and $c_1$ of \cref{sec:orbits-proof} at $P$, with $a=\sigma=1$, the uniformizer $x$ being one of the coordinates of the chart of $X$ at $P$, and let $S_0$ be the set of primes dividing $m_0$ and $c_2=c_1$. Let $t$ be as in the proposition. As $\End(\cA_{t,\Qbar})\ne\Z$, the Mumford--Tate group of $\cA_t$ is smaller than $\GSp_{2g}$, so the image $s$ of $t$ in $\cA_g$ lies on a proper special subvariety, and $\codim\langle s\rangle\ge2$ by \cref{lem:codim}. The image of $X^\circ$ in $\cA_g$ is a Hodge-generic curve defined and geometrically irreducible over $k$, and the moduli map extends to a finite morphism from $X$ onto its closure in $\cA_g^*$. The fibers of $X^\circ$ over its image have at most $c$ points, $d\le c\,[k(s):k]$, and the height of $s$, for a height on that closure as in \cref{sec:intro-count}, is at most $c\,h(t)+c$. Hence~\eqref{eq:degree} for this curve over $k$ gives $d\le c\,(1+\log(2+h(t)))^A$. Then $d<h(t)$ once $h(t)$ is large, and for every $H$ the $t$ with $h(t)\le H$ have bounded degree and are finitely many by Northcott's theorem. We discard them, and let $d<h(t)=h$, with $h$ large. Let $m\le h^{c_1}$ be prime to $m_0$. By the remark after \cref{thm:orbits}, $t$ reduces to $P$ at no finite place above a place outside $S$, so no point of exact order $m$ of $\cA_t$ reduces to a central marking at such a place. By \cref{prop:proximity}, applied to the set of all points of exact order $m$ of $\cA_t$, the cyclic subgroups of order $m$ fall into at most $C'+N_S$ orbits under $\Gal(\Qbar/L)$, where $C'$ is the constant of that proposition and $N_S$ is the number of places $w$ of $L$ above $S$ with $\lvert z(t)-z(P)\rvert_w\le\exp(-h^{1/2}/2)$ for every coordinate $z$ of the chart. Let $w$ be such a place, above $w_0\in S$, and $\sigma\colon k(t)\to\C_{w_0}$ an embedding over $k$ that induces the restriction of $w$ to $k(t)$. As $x$ is a local coordinate of $X$ at $P$ at the place $w_0$, the points of the chart close enough to $P$ form a disc in $x$ that lies in $U_{w_0}$. Then $\sigma(t)\in U_{w_0}$ once $h$ is large, and $\lvert x(\sigma(t))\rvert_{w_0}\le\exp(-h^{1/2}/2)\le(dh)^{-\gamma}$, as $d<h$, with $\gamma$ of \cref{prop:close} for the places of $S$. By \cref{prop:close} there are at most $C$ such embeddings for each $w_0\in S$. The restrictions of these places $w$ to $k(t)$ number at most $C\lvert S\rvert$, and $N_S\le C\lvert S\rvert[L:k(t)]$, which is bounded as in the proof of \cref{thm:orbits}.
\end{proof}

\Cref{prop:rm-orbits}, and with it \cref{cor:one-place}, holds without the assumption made at the start of this section, for every $X$, $\cA$ and $P$ as in \cref{sec:intro-orbits} with $\cA_P$ of torus rank one. As in \cite[\S2.1]{P51}, let $X_1$ be the normalization of $X$ in the extension of $k(X)$ generated by the coordinates of the $15$-torsion points of the generic fiber of $\cA$, taken as a curve over its field of constants and then over a finite extension $k_1$ of that field over which the points above $X\setminus X^\circ$ are rational, let $\pi\colon X_1\to X$ be the projection, and $\cA_1=\pi^*\cA$. Then $\cA_1$ is semiabelian, its generic fiber has full symplectic level structures of levels $3$ and $5$, and $k_1$ contains the $15$-th roots of unity, by the Weil pairing, so the assumption holds for $(X_1,\cA_1)$. The preimage $X_1^\circ$ of $X^\circ$ is finite over $X^\circ$ and maps onto it, and the fiber of $\cA_1$ at a point above $Q\in X\setminus X^\circ$ is $\cA_Q$ after extension of scalars. Take a point $P_1\in X_1(k_1)$ above $P$, at which $\cA_{1,P_1}$ has torus rank one, and the height $h\circ\pi$, attached to an ample line bundle as $\pi$ is finite. For $t_1\in X_1^\circ(\Qbar)$ above $t$, $\cA_{1,t_1}=\cA_t\otimes_{k(t)}k_1(t_1)$ has the same cyclic subgroups and the same endomorphisms over $\Qbar$, defined over $L\,k_1(t_1)\supseteq L$, so its orbits under $\Gal(\Qbar/L\,k_1(t_1))$ are at least as many as those of $\cA_t$ under $\Gal(\Qbar/L)$; and $h(\pi(t_1))=h(t)$. The finitely many exceptions for $X_1$ lie above finitely many points of $X$.

\needspace{4\baselineskip}
\begin{corollary}\label{cor:one-place}
There are $\eta>0$ and a finite set $S_0$ of primes with the following property. For all but finitely many $t\in X^\circ(\Qbar)$ such that $\End^0(\cA_{t,\Qbar})$ is a totally real field $F$ of degree $n>1$, every prime $\ell\notin S_0$ with $\ell\le h(t)^\eta$ has only one place in $F$.
\end{corollary}

\begin{proof}
Take $S_0$, $c_2$ and $C_2$ of \cref{prop:rm-orbits}, choose an integer $j\ge1$ with $j+1>C_2$, and put $\eta=c_2/j$. Let $\ell\notin S_0$, $\ell\le h(t)^\eta$, and suppose that $F\otimes\Q_\ell$ is not a field. Fix an idempotent of $F\otimes\Q_\ell$ other than $0$ and $1$. It cuts out a nonzero proper summand of $T_\ell(\cA_t)\otimes\Q_\ell$, stable under $\Gal(\Qbar/L)$, whose intersection $\Lambda_1$ with $T=T_\ell(\cA_t)$ is saturated; so $T=\Lambda_1\oplus\Lambda_2$. For a cyclic subgroup of order $\ell^j$, generated by the image of a primitive $u\in T$, the largest $i\le j$ with $u\in\Lambda_1+\ell^iT$ is independent of the generator and its lift for this fixed idempotent, and it is invariant under $\Gal(\Qbar/L)$. For primitive $u_1\in\Lambda_1$ and $u_2\in\Lambda_2$, the vectors $u_1+\ell^iu_2$, $0\le i\le j$, give the values $i$. So there are at least $j+1>C_2$ orbits of cyclic subgroups of order $\ell^j\le h(t)^{c_2}$, which contradicts \cref{prop:rm-orbits}.
\end{proof}

\section{A prime with at least two places}\label{sec:prime}

\subsection{The zero-free half-plane}\label{sec:prime-lean}

$H(1/2)$ follows from a preprint of OpenAI, whose Theorem~1.1 says that for every number field $K$ every zero of $\zeta_K(s)$ with $0<\operatorname{Re}s<1$ lies on $\operatorname{Re}s=1/2$ \cite[Thm~1.1]{OpenAIERH}; its proof uses \cite[Thm~A.1]{OpenAIadelic} and results of \cite{OpenAItensor} and \cite{OpenAIEuclid}. An even primitive character $\chi$ of exact order two is the character of a real quadratic field $F$, with $\zeta_F(s)=\zeta(s)L(s,\chi)$, and a primitive character $\chi$ of exact order three is even and belongs to a cyclic cubic field $F$, with $\zeta_F(s)=\zeta(s)L(s,\chi)L(s,\bar\chi)$. As $\zeta$ is holomorphic on $0<\operatorname{Re}s<1$, a zero of $L(s,\chi)$ there is a zero of $\zeta_F$ and lies on $\operatorname{Re}s=1/2$, and $L(s,\chi)\ne0$ for $\operatorname{Re}s\ge1$.

$H(1/2)$ is also a case of the theorem of Alp\"oge's Lean archive, formalized with Claude \cite[p.~1 and n.~1]{AlpogeNote} and checked independently by Sutherland \cite{Sutherland26}, that for every modulus $N\ge1$, every Dirichlet character $\chi$ modulo $N$ and every $s$ with $\operatorname{Re}s>1/2$, $L(s,\chi)\ne0$ unless $\chi$ is principal and $s=1$ \cite{AlpogeLean}. Its $L$-function is Mathlib's, which agrees with the Dirichlet series for $\operatorname{Re}s>1$ and is entire for $\chi$ nonprincipal \cite{Mathlib}, so for the primitive nonprincipal characters of $H(1/2)$ it is the classical $L(s,\chi)$.

\subsection{A small prime with at least two places}\label{sec:prime-least}

\begin{proposition}\label{prop:least-prime}
Suppose that $H(\theta)$ holds for some $\theta<1$, let $A>1/(1-\theta)$, and let $S_0$ be a finite set of primes. There is $c$ such that every real quadratic or totally real cubic field $F$, of discriminant $D$, has a prime $\ell\notin S_0$ not dividing $2D$ with at least two places in $F$ and $\ell\le c\,(\log 2D)^A$.
\end{proposition}

\begin{proof}
We attach to $F$ one or two primitive even characters $\xi$ of exact order two or three, of conductor $q\le4D$, and an indicator $\epsilon(\ell)$, a linear combination of $1$ and the $\xi(\ell)$, such that for every prime $\ell\nmid2D$, $\epsilon(\ell)\in\{0,1\}$, and $\epsilon(\ell)=1$ only if $\ell$ has at least two places in $F$.

If $F$ is real quadratic, let $\chi$ be its quadratic character. Its conductor is $D$ \cite[Ch.~V, Ex.~3.11, Thm~3.27]{MilneCFT}, it is even as $F$ is real, and for $\ell\nmid D$, $\chi(\ell)=1$ exactly when $\ell$ splits. Take $\xi=\chi$ and $\epsilon=(1+\chi)/2$. If $F$ is a cyclic cubic field, then $F$ lies in a cyclotomic field \cite[Ch.~I, Thm~4.16]{MilneCFT}, and a generator of the characters of $\Gal(F/\Q)$ gives a primitive Dirichlet character $\chi$ of exact order three. Both $\chi$ and $\bar\chi$ are injective on $\Gal(F/\Q)$, so both have conductor the conductor $q$ of $F$, and $D=q^2$ \cite[Ch.~V, Thm~3.27, Rem.~3.28]{MilneCFT}. As $F$ is real, $\chi$ is even, and for $\ell\nmid D$, $\chi(\ell)$ is the value at the Frobenius of $\ell$, which is $1$ exactly when $\ell$ splits completely. Take $\xi\in\{\chi,\bar\chi\}$ and $\epsilon=(1+\chi+\bar\chi)/3$. If $F$ is a cubic field that is not Galois, the Galois group of its normal closure is the symmetric group on its three embeddings. The determinant $\delta$ of the embeddings of an integral basis has $\delta^2=D$ and is multiplied by the sign of each permutation, so the fixed field of the alternating group is $\Q(\sqrt D)$. Let $\chi$ be the character of this real quadratic field; it is even, and its conductor $q$ divides $4D$ \cite[Ch.~V, Ex.~3.11, Thm~3.27]{MilneCFT}. A prime $\ell\nmid D$ is unramified in the normal closure, and its places in $F$ correspond to the orbits on the embeddings of the decomposition group, which the Frobenius generates. If $\chi(\ell)=-1$, the Frobenius is odd, hence a transposition, with two orbits, and $\ell$ has two places in $F$. Take $\xi=\chi$ and $\epsilon=(1-\chi)/2$.

Let $\xi$ be one of these characters, of conductor $q$, and $\psi(x,\xi)=\sum_{n\le x}\Lambda(n)\xi(n)$. The zeros of $L(s,\xi)$ with $0<\operatorname{Re}s<1$ are infinitely many \cite[Cor.~14.7]{MV07} and symmetric about $\operatorname{Re}s=1/2$ \cite[\S10.1]{MV07}, so $H(\theta)$ forces $\theta\ge1/2$, and each of them, $\rho=\beta+i\gamma$, has $1-\theta\le\beta\le\theta$. Once $q$ is larger than a constant depending on $\theta$, $L(s,\xi)$ therefore has no exceptional zero \cite[Thm~11.3]{MV07}, and the constant term of the explicit formula \cite[Thm~12.10]{MV07} is $O(\log q)$ \cite[p.~405]{MV07}; for the finitely many smaller $q$ it is bounded. Take $T=x$ in that formula. As $\lvert\rho\rvert\ge1-\theta$ and at most $c\log(q(j+2))$ zeros have $j\le\lvert\gamma\rvert\le j+1$ \cite[Thm~10.17]{MV07}, the sum over the zeros is $O_\theta(x^\theta(\log x)\log(qx))$. The other terms are $O(\log^2(qx))$, which is smaller once $x\ge(\log q)^2$, and for smaller $x$, $\lvert\psi(x,\xi)\rvert\le\psi(x)\ll x\le x^{1/2}\log q$ by Chebyshev's bound. So, as in the proof of \cite[Thm~13.7]{MV07}, which is the case $\theta=1/2$,
\[
\psi(x,\xi)\ll_\theta x^\theta(\log x)\log(qx)\qquad(x\ge2).
\]
The powers $p^j$, $j\ge2$, contribute $O(\sqrt x\log^2x)$ to $\psi(x,\xi)$, since for each $j\le\log_2x$ there are at most $\sqrt x$ of them, each of weight at most $\log x$, and $\sum_{p\le x}\log p\ge x/2$ for large $x$ by the prime number theorem \cite[Thm~6.9]{MV07}. In $\epsilon$ the coefficient of $1$ is at least $1/3$ and those of the characters have absolute values summing to at most $2/3$, and $0\le\epsilon(p)\le1$ for every prime $p$; so removing the primes dividing $2D$ and those in $S_0$ changes the sum below by at most $\log2D+\sum_{p\in S_0}\log p$. Hence, as $q\le4D$,
\[
\sum_{\substack{p\le x,\ p\nmid2D\\ p\notin S_0}}\epsilon(p)\log p\ge\frac x6-c_3\bigl(x^\theta(\log x)\log(4Dx)+\sqrt x\log^2x+\log2D\bigr)
\]
for large $x$, with $c_3$ depending on $\theta$ and $S_0$. Take $x=c_4(\log2D)^A$. As $A(1-\theta)>1$, the right side is positive for every $D$ once $c_4$ is large. As $\epsilon(p)\in\{0,1\}$ for $p\nmid2D$, some prime $\ell\le x$ with $\ell\nmid2D$ and $\ell\notin S_0$ has $\epsilon(\ell)=1$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:C}}{Theorem C}}\label{sec:prime-proof}

\begin{proof}[Proof of \cref{thm:C}]
Let $C$ be as in \cref{thm:C}, over a number field $K$, with a Weil height $h$ as in \cref{sec:intro-count}. If an end of $C$ has torus rank at least two, \cref{thm:main}\labelcref{thm:main-a} gives the finiteness. Otherwise take $(X,\cA)$ over $k\supseteq K$ as in \cref{sec:proof}, and replace it by the cover $(X_1,\cA_1)$ over $k_1$ constructed after \cref{prop:rm-orbits}. As $X_1^\circ$ is finite over $X^\circ$ and maps onto it, the new family traces $C$, every point of $C$ is the image of a point of $X_1^\circ$, and the comparisons of $[k(t):\Q]$ and $h(t)$ with $[K(s):K]$ and $h(s)$ in \cref{sec:proof} hold for it with other constants. We write $(X,\cA)$ for the new family and $k$ for its field, so that the assumption of \cref{sec:close} holds, and take a point $P\in X(k)\setminus X^\circ$, at which $\cA_P$ has torus rank one. Take $\eta$ and $S_0$ of \cref{cor:one-place} at $P$, fix $A>1/(1-\theta)$, and let $c_5$ be the constant of \cref{prop:least-prime} for $S_0$.

Let $s\in C(\Qbar)$ have $F=\End(A_s)\otimes\Q$ a real quadratic or totally real cubic field, of discriminant $D$, and let $t\in X^\circ(\Qbar)$ lie over $s$, with $d=[k(t):\Q]$ and $h=h(t)$. Apart from finitely many $s$, we may assume that $t$ is not among the exceptions of \cref{cor:one-place}, and that $d<h$. The point $s$ lies on a proper special subvariety, as $\End(A_s)\ne\Z$, so $\codim\langle s\rangle\ge2$ by \cref{lem:codim}, and~\eqref{eq:degree} with the comparisons of \cref{sec:proof} bounds $d\le c[K(s):K]$ by a power of $1+\log(2+h)$. Then $d<h$ once $h$ is large, and the $s$ over which some $t$ has $h(t)$ below a given bound have bounded height and degree, and are finitely many by Northcott's theorem. Let $f$ be as in \cref{lem:small-f}. As $\Z[f]\subseteq\End(\cA_{t,\Qbar})$ is an order of $F$, $D$ divides $\disc\Z[f]=\prod_{\tau<\tau'}(\tau(f)-\tau'(f))^2$, and $\lvert\tau(f)\rvert\le q(f)^{1/2}\le c(dh)^c$, so $D\le h^{c_6}$ for a constant $c_6$, as $d<h$. By \cref{prop:least-prime} some prime $\ell\notin S_0$ with at least two places in $F$ has
\[
\ell\le c_5\,(\log 2D)^A\le c_5\,(\log 2h^{c_6})^A,
\]
which is less than $h^\eta$ once $h$ is large. This contradicts \cref{cor:one-place}. So $h(t)$ is bounded, and then so are $h(s)$ and $[K(s):K]\le d<h(t)$, and only finitely many $s$ remain, by Northcott's theorem.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:A}}{Theorem A}}\label{sec:prime-A}

\begin{proof}[Proof of \cref{thm:A}]
By \cref{thm:main}, all but finitely many points of $C$ on proper special subvarieties have small real multiplication. By \cref{sec:prime-lean}, $H(1/2)$ holds, and \cref{thm:C} with $\theta=1/2$ leaves only finitely many of these points.
\end{proof}

\appendix

\section{The crystal of a degenerating abelian scheme}\label{app:crystal}

Madapusi Pera attaches to every object of $\mathrm{DEG}(S,U)$, for $(S,U)$ as below, a log Dieudonné crystal with a weight filtration \cite[Prop.~1.3.5]{MP19}, built in \cite[App.~A.1]{MP19} from the Dieudonné crystal of a $1$-motive over $S$ and a crystal of the part of the period homomorphism with values in the log structure. We fix a normalization of this construction, as the formulas printed in \cite[A.1.1--A.1.4]{MP19} do not all carry the same sign: in A.1.1 the arrow attached to a pairing $\tau$ is its inverse, and the transport printed in A.1.4 is the inverse of the ratio computed just before it. The normalization uses the arrows of the complexes and never $\tau$.

Let $(S,U)$ be a pair as in \cite[\S1.2]{MP19}, with its log structure $M_S$ and with $p$ in the maximal ideal, and $A$ an object of $\mathrm{DEG}(S,U)$ whose torus is split. Its degeneration datum consists of the Raynaud extension $0\to T\to\widetilde G\to B\to0$ over $S$, where $T$ has character group $X^*$, of the lattice $Y$, and of the period homomorphism $z\colon Y\to\widetilde G(U)$ \cite[Ch.~II, Thm~6.2(5); Ch.~III, Cor.~7.2]{FaltingsChai}. A \emph{test object} is an exact closed immersion $Z\hookrightarrow\widetilde Z$ of log schemes with $Z$ over $(S,M_S)$, such that $p$ is locally nilpotent on $\widetilde Z$ and the ideal $I$ of $Z$ has divided powers compatible with those of $p$ \cite{Kato89}, \cite[1.3.2]{MP19}. As $x^n=n!\,x^{[n]}$, the ideal $I$ is nil; it need not be nilpotent. Units lift from $Z$ to $\widetilde Z$, and $M^{\mathrm{gp}}_{\widetilde Z}\to M^{\mathrm{gp}}_Z$ is locally onto with kernel $1+I$. A log crystal assigns to each test object a locally free $\cO_{\widetilde Z}$-module, with transitive isomorphisms for the morphisms of test objects.

A \emph{presentation} of $A$ is a homomorphism $z_1\colon Y\to\widetilde G(S)$ with the same image in $B$ as $z$; one exists, as $S$ is local and $T$ is split. It gives the $1$-motive $Q^{\mathrm{cl}}=[Y\xrightarrow{z_1}\widetilde G]$ over $S$ and $f_0=z/z_1\colon Y\to T(U)$, with $f_0(y)(\chi)\in M_S^{\mathrm{gp}}$ for $\chi\in X^*$.
\begin{enumerate}
\item[(N1)] $\mathbb D(Q^{\mathrm{cl}})$ is the Dieudonné crystal of the $p$-divisible group $H$ of $Q^{\mathrm{cl}}$ \cite[1.1.4]{MP19}, an extension of $\mathbb D(\widetilde G)$ by $\operatorname{Hom}(Y,\mathbf 1)$, normalized through universal extensions \cite[Ch.~IV, (2.5)]{Messing72}, \cite[Ch.~II, \S9]{MM74}, \cite[\S2.5, Remark~3.5.1]{ABV05}. If $H|_Z$ lifts to a $p$-divisible group $\widetilde H$ over $\widetilde Z$, its value on the test object is the dual of $\Lie E(\widetilde H)$, where $E(\widetilde H)$ is the universal extension of $\widetilde H$ by a vector group, naturally in the lift. If moreover the divided powers are nilpotent, the transition map between two lifts is the dual of the Lie map of the isomorphism $c\colon E(\widetilde H_1)\to E(\widetilde H_2)$ of \cite[Ch.~IV, Thm~2.2]{Messing72}: the only homomorphism that is the identity on $Z$ and whose restriction to the vector group differs from a linear lift of the identity by an exponential, that is, by $\exp\circ\theta$ with $\theta$ linear with values in $I\cdot\Lie E(\widetilde H_2)$. It is functorial in $H|_Z$ and compatible with base change \cite[Ch.~IV, (2.4.1)--(2.4.4)]{Messing72}. The last condition cannot be dropped: over $\mathbb F_p[\epsilon]$, the automorphism $(a,t)\mapsto(a,t(1+\epsilon(a^p-a)))$ of $\mathbb G_a\times\mathbb G_m$ is the identity modulo $\epsilon$ and fixes the points $(n,u^n)$.

We justify the normalization and the description of the transition. Write $H^*$ for the Cartier dual. By \cite[(5.3.3.1), (1.4.6.3), Cor.~1.4.7]{BBM82}, $\mathbb D(H)^\vee$ is the crystal of crystalline extensions of $H^*$ by $\mathbb G_a$ of \cite[Ch.~II, (9.2)]{MM74}. Its identification on lifts with $\Lie E(\widetilde H)$ is \cite[Ch.~II, (7.13), (8.7)]{MM74}. For nilpotent divided powers its transition is the Lie map of the group transport $v$ of \cite[Ch.~II, (12.8)]{MM74}, by (12.9) and (11.13)--(11.16) there, with the same tangent identification via $1+\epsilon a$ as in \cite[Ch.~II, \S8]{MM74}. We check the exponential condition of \cite[Ch.~IV, (2.2)]{Messing72}.

Work over an affine divided power thickening with ring $\Lambda$, ideal $I$ with nilpotent divided powers and $p^N\Lambda=0$, and let $H_0$ be a $p$-divisible group over $\Lambda/I$. For a lift $H'$ of $H_0$, the kernel of $E(H')(\Lambda)\to H_0(\Lambda/I)$ has a scalar operation $[t]$ for $t\in\Lambda$ independent of the lift. Indeed, in the triples of \cite[Ch.~II, (12.2)--(12.6)]{MM74} for $H_0^*$ the point is zero, leaving a crystalline extension by $\mathbb G_m$ on the nilpotent site with a trivialization of the underlying ordinary extension. On each test of $H_0^*[p^n]$ with divided power ideal $J$, take local frames lifting this trivialization. Apply $h\mapsto\exp(t\log h)$ to the transition units in $1+J$, including those for addition and changes of test. Multiplicativity and divided power functoriality preserve all identities and changes of frame. This gives an additive operation commuting with transport and base change.

On the vector kernel this is multiplication by $t$. In the description by extensions with connection of \cite[Ch.~II, (7.6.2), (11.7), (12.4)]{MM74} the extension is trivial and the first diagonal multiplier $1+\eta$ of the invariant form becomes $1+t\eta$. Here one evaluates on high enough finite levels of the lifted dual and the first neighborhood of their relative diagonal. The latter is split square-zero by the first projection with locally free differential module. Give the diagonal summand trivial higher divided powers together with the extended base divided powers. The total divided powers are still nilpotent.

On the smaller kernel of reduction to $E(H_0)$ the operation is multiplication by $t$ in exponential coordinates. Indeed, the group and first diagonal data in frames lifting the trivialization are then $1$ modulo the extended base ideal, and remain so. Fix $H'$ over $\Lambda$ and vary the $\Lambda$-algebra $C$ with nilpotent divided powers on an ideal $K$, using the construction for $H'_C$ relative to $C/K$. By \cite[Ch.~III, (2.2.5), (2.4); Ch.~IV, (1.19)]{Messing72} on the formal completion we get a natural additive operation on $K\otimes_\Lambda\Lie E(H')$. Locally in a basis it is linear. Evaluate on the universal tuple in the free divided power polynomial algebra truncated above total divided degree $r$. For $\alpha=\beta+\gamma$ with both parts nonzero, the coefficient of $X^{[\beta]}Y^{[\gamma]}$ in the value at $X+Y$ with the same total truncation is the coefficient of $X^{[\alpha]}$ in the value at $X$, hence zero by additivity. Every tuple comes from such a truncation. On dual numbers with trivial higher divided powers the group and first diagonal data $1+\epsilon b$ become $1+\epsilon tb$, precisely base change by $\epsilon\mapsto t\epsilon$, determining the linear term. Thus for any linear lift $w$ on vector kernels, with $V_1$ the source vector kernel and $i$ the target inclusion, $d=iw-v|_{V_1}$ satisfies $\log d(tx)=t\log d(x)$, also over polynomial rings. By additivity, $\log d$ is linear, as required.

The crystal is additive in $H$, and exact: a short complex of finite locally free modules on $\widetilde Z$, with zeros at the ends, is exact if it is so on $Z$, where the values are the $(\Lie E(H))^\vee$, and $\Lie H$ and the vector group of $E(H)$ are exact in $H$.

If $Q^{\mathrm{cl}}|_Z$ lifts to a $1$-motive $\widetilde Q$ over $\widetilde Z$, with universal vector extension $[Y\xrightarrow{s}E(\widetilde Q)]$, then $\Lie E(\widetilde Q[p^\infty])=\Lie E(\widetilde Q)$ \cite[Prop.~2.8.1]{ABV05}; and for nilpotent divided powers and two lifts, $c$ is induced by an isomorphism of groups
\[
\zeta\colon E(\widetilde Q_1)\longrightarrow E(\widetilde Q_2),\qquad\zeta|_Z=1,\qquad\zeta\circ s_1=s_2,
\]
compatible with base change and functorial for homomorphisms of $1$-motives given with their lifts. Indeed, the assertion is local on $\widetilde Z$, as $\zeta$ is unique (see below); so we may let $p^N$ kill $\cO_{\widetilde Z}$, and then it kills the kernels of the reduction to $Z$ of the groups $E_i=E(\widetilde Q_i)$, which are isomorphic to $I\otimes\Lie E_i$ by the exponential \cite[Ch.~III, (2.5.7.1)]{Messing72}. Let $\widetilde H_i=\widetilde Q_i[p^\infty]$, and let $P_i\subset E_i$ be the preimage of the $p$-power torsion of the semiabelian part. Then $E(\widetilde H_i)$ is the union over $n$ of the groups of pairs $(y,e)\in Y\times E_i$ with $p^ne-s_i(y)$ in the vector group, modulo the pairs $(p^ny,s_i(y))$, where $(y,e)$ at level $n$ is $(py,e)$ at level $n+1$; it maps to $Y\otimes\mathbb Q_p/\mathbb Z_p$ by $(y,e)\mapsto y/p^n$, with kernel $P_i$, the pairs $(0,e)$. Indeed, with $W_i$ the vector group of $E_i$ and $\bar e$ the image of $e$ in the semiabelian part, $(y,e)\mapsto(y,\bar e)$ maps this union onto $\widetilde H_i$, described as in \cite[\S2.8]{ABV05}, with kernel $W_i$, the pairs $(0,w)$. Multiplying a lift by $p^N$ gives on $\widetilde H_i[p^N]$ the map $(y,\bar e)\mapsto p^Ne-s_i(y)$ to $W_i$, which is the universal map of \cite[\S2.7]{ABV05} at $(-y,\bar e)$; so the union is the push-out of $0\to\widetilde H_i[p^N]\to\widetilde H_i\xrightarrow{p^N}\widetilde H_i\to0$ along the universal map, that is, $E(\widetilde H_i)$ \cite[\S2.5]{ABV05}. By functoriality $c$ commutes with the maps to $Y\otimes\mathbb Q_p/\mathbb Z_p$, so it maps $P_1$ to $P_2$. Locally for the flat topology a section of $E_1$ is $x+p^Nb$ with $x$ in the vector group, and
\[
\zeta(x+p^Nb)=c(x)+p^Nb',\qquad b'\text{ any lift of }b|_Z,
\]
is well defined: if $x+p^Nb=x_1+p^Nb_1$, then $b-b_1\in P_1$ and $c(x_1-x)=p^Nc(b-b_1)=p^N(b'-b_1')$ for a lift $b_1'$ of $b_1|_Z$, as $c$ is the identity on $Z$ and $p^N$ kills the kernels of reduction; it is the only homomorphism that is $c$ on $P_1$ and the identity on $Z$, and its Lie map is that of $c$, as $P_i$ contains the formal completion of $E_i$ at the origin. For the arrows, let $p^Ne_1-s_1(y)$ lie in the vector group. Then $c$ maps $(y,e_1)$ to some $(p^ry,e_2)$ at the level $N+r$, with $e_2$ lifting $e_1|_Z$. As $p^N(y,e_1)=(0,p^Ne_1-s_1(y))$ and $p^N(p^ry,e_2)=(0,p^Ne_2-s_2(y))$, we get $\zeta(s_1(y))=p^Ne_2-c(p^Ne_1-s_1(y))=s_2(y)$.
\item[(N2)] The \emph{lift module} $E(f_0,\widetilde Z)$ is the group of pairs $(y,\tilde t)$ with $y\in Y$ and $\tilde t\in\operatorname{Hom}(X^*,M^{\mathrm{gp}}_{\widetilde Z})$ lifting $f_0(y)|_Z$; it is an extension of $Y$ by $\operatorname{Hom}(X^*,1+I)$. Let $\ell\colon1+I\to I$ be the divided power logarithm
\[
\ell(1+x)=\sum_{n\ge1}(-1)^{n-1}(n-1)!\,x^{[n]}
\]
of \cite[(3.2.7.3), p.~129]{BBM82}, locally a finite sum, and a homomorphism. Let $F(f_0,\widetilde Z)$ be the push-out of $E(f_0,\widetilde Z)\otimes\cO_{\widetilde Z}$ along $-\ell\otimes1$, which has values in $\operatorname{Hom}(X^*,\cO_{\widetilde Z})=\Lie T$; so the class of $(y,\tilde th)$ is that of $(y,\tilde t)$ minus $\ell(h)$. Then $\mathbb D(f_0)(\widetilde Z)$ is the dual of $F(f_0,\widetilde Z)$, an extension of $X^*\otimes\cO_{\widetilde Z}$ by $\operatorname{Hom}(Y,\cO_{\widetilde Z})$. A lift $\tilde f$ of $f_0|_Z$ splits it, and for two lifts $\tilde f_2=\tilde f_1h$ the element with coordinates $(\phi,\chi)$ for $\tilde f_1$ has the coordinates $(\phi-\chi\circ\ell(h),\chi)$ for $\tilde f_2$, where $(\chi\circ\ell(h))(y)=\ell(h(y)(\chi))$.
\item[(N3)] $\mathbb D(A)$ is the Baer sum of $\mathbb D(Q^{\mathrm{cl}})$ and of the pullback of $\mathbb D(f_0)$ along $\mathbb D(\widetilde G)\to\mathbb D(T)$, where $\mathbb D(T)=X^*\otimes\mathbf 1(-1)$, as extensions of $\mathbb D(\widetilde G)$ by $\operatorname{Hom}(Y,\mathbf 1)$ \cite[A.1.8]{MP19}.
\item[(N4)] On $\mathbb D(f_0)$, Frobenius and Verschiebung are induced by $(y,\tilde t)\mapsto(y,\tilde t^{\,p})$ and $(y,\tilde t)\mapsto(py,\tilde t)$ \cite[A.1.6]{MP19}.
\end{enumerate}
The coordinate changes of (N2) are transitive, as $\ell$ is a homomorphism.

\emph{The unit comparison.} Let $u\colon Y\to T(S)$ be a homomorphism and $K_u=[Y\xrightarrow{u}T]$. Then $\mathbb D(K_u)$, taken as in (N1), is the crystal $\mathbb D(u)$ of (N2), as an extension of $X^*\otimes\mathbf 1(-1)$ by $\operatorname{Hom}(Y,\mathbf 1)$, with the maps of (N4). Indeed, for a lift $\tilde u$ of $u|_Z$ the universal vector extension of $K_{\tilde u}$ is $[Y\to(Y\otimes\mathbb G_a)\times T]$, $y\mapsto(y\otimes1,\tilde u(y))$ \cite[A.1.3]{MP19}, so both values are the dual of $(Y\otimes\cO_{\widetilde Z})\oplus\Lie T$, and we compare the transition maps for two lifts $\tilde u_2=\tilde u_1k$. Suppose first that the divided powers are nilpotent. By functoriality for $[0\to T]\to K_{\tilde u_i}\to[Y\to0]$, the isomorphism $\zeta$ of (N1) is the identity on $T$ and on the quotient $Y\otimes\mathbb G_a$; so $\zeta(a,t)=(a,t\,\chi(a))$ for a homomorphism $\chi\colon Y\otimes\mathbb G_a\to T$. By the exponential condition of (N1), $\chi=\exp\circ\theta$ with $\theta$ linear, and $\chi(y\otimes1)=k(y)$ as $\zeta s_1=s_2$. Hence $\theta=\ell(k)$ and
\[
\Lie\zeta\colon(a,v)\longmapsto(a,v+\ell(k)(a)),
\]
whose dual is the coordinate change of (N2) for $h=k$. In general, $K_u$ and both crystals are pulled back from the torus $\mathbb T=\operatorname{Hom}(Y\otimes X^*,\mathbb G_m)$ over $\mathbb Z_p$, and the two lifts define a map from $\widetilde Z$ to the divided power envelope $\mathcal D$ of the diagonal of $\mathbb T\times\mathbb T$ modulo $p^m$. This is a divided power polynomial algebra over $\cO_{\mathbb T}/p^m$; its ideal $J$ has nilpotent divided powers modulo each $J^{[n]}$, and $\bigcap_nJ^{[n]}=0$. So the two transition maps over $\mathcal D$, maps of free modules of finite rank that agree modulo every $J^{[n]}$, are equal. On both sides Frobenius and Verschiebung are induced by the homomorphisms $(1,p)$ and $(p,1)$ of $[Y\to T]$ over the Frobenius lift $u\mapsto u^p$ of $\mathbb T$; on a test object they are evaluated after replacing $Z$ by $Z\otimes\mathbb F_p$ and $I$ by $I+(p)$.

\emph{Independence of the presentation.} The sum (N3) does not depend on the presentation. Let $z_1'=z_1u$ with $u\colon Y\to T(S)$, so $f_0'=f_0/u$, and let $Q'$ be the $1$-motive with the arrow $z_1u$. The $1$-motive $[Y\to\widetilde G\times T]$ with the arrow $(z_1,u)$ maps to $Q^{\mathrm{cl}}$ by the first projection, to $K_u$ by the second, and to $Q'$ by the product $\widetilde G\times T\to\widetilde G$. As $\mathbb D$ is additive and exact, its crystal is an extension of $\mathbb D(\widetilde G)\oplus\mathbb D(T)$ by $\operatorname{Hom}(Y,\mathbf 1)$, and $\mathbb D(Q^{\mathrm{cl}})$, $\mathbb D(K_u)$ and $\mathbb D(Q')$ are its pullbacks along $(1,0)$, $(0,1)$ and $(1,\rho)$, where $\rho\colon\mathbb D(\widetilde G)\to\mathbb D(T)$ is the restriction. Hence $\mathbb D(Q')$ is the Baer sum of $\mathbb D(Q^{\mathrm{cl}})$ and of the pullback of $\mathbb D(K_u)=\mathbb D(u)$ along $\rho$; this uses no lift of $Q^{\mathrm{cl}}$ and commutes with pullback. On the other side, $(y,\tilde t),(y,\tilde t')\mapsto(y,\tilde t\tilde t')$ identifies $\mathbb D(f_0)$ with the Baer sum of $\mathbb D(f_0/u)$ and $\mathbb D(u)$. So the sums (N3) for $z_1$ and for $z_1u$ are identified, compatibly with pullback, with Frobenius and Verschiebung, and with composition in $u$; compare \cite[(A.1.10.1)]{MP19} and \cite[proof of Lemma~4.3.5]{deJong95}. (With the push-out along $+\ell\otimes1$ in (N2), $\mathbb D(u)$ would be $\mathbb D(K_{u^{-1}})$, and the two changes would add up instead of cancelling.)

\emph{The analytic quotient.} Over a complete discrete valuation ring, Raynaud stated that the open immersion into the abelian variety of the generic fiber of the formal completion of its semiabelian model extends uniquely to a surjective rigid analytic homomorphism from an extension of an abeloid variety with good reduction by a torus, with discrete torsion-free kernel of rank the dimension of the torus \cite[Thm~1]{Raynaud71}. Bosch and Lütkebohmert proved this, with the kernel a lattice \cite[Thm~1.2]{BL91}, after the case of complete algebraically closed fields \cite[Thm~8.8]{BL84}. Raynaud later stated it for the canonical algebraization of the completion: the generic fiber of the canonical isomorphism of formal completions extends to an étale surjection whose kernel is a lattice \cite[\S4.2, (iii)--(iv), p.~303]{Raynaud94}. For constant $Y$ over a complete discrete valuation ring, Faltings and Chai state that the abelian variety is the rigid analytic quotient of $\widetilde G$ by $z(Y)$, and prove the equality on points over the fraction field \cite[Ch.~III, \S8, p.~77, and Prop.~8.1]{FaltingsChai}. Step~3 of the proof of \cref{lem:gm} needs that the kernel of the map extending the canonical isomorphism is $z(Y)$; Bosch and Lütkebohmert discuss how the two constructions find the lattice \cite[\S7]{BL91}. We include a proof, for Berkovich spaces.

\begin{lemma}\label{lem:unif}
Let $\mathcal O$ be a complete discrete valuation ring with fraction field $L$, and $A$ an object of $\mathrm{DEG}(\operatorname{Spec}\mathcal O,\operatorname{Spec}L)$ with semiabelian model $G$ over $\mathcal O$, split torus and degeneration datum $(\widetilde G,Y,z)$. Then $z(Y)$ is a closed discrete subgroup of $\widetilde G_L^{\mathrm{an}}$, and there is a homomorphism of $L$-analytic groups $\widetilde G_L^{\mathrm{an}}\to A^{\mathrm{an}}$, surjective and a local isomorphism, whose fibers are the cosets of $z(Y)$, so that $\widetilde G_L^{\mathrm{an}}/z(Y)\cong A^{\mathrm{an}}$; on the generic fiber of the formal completion of $\widetilde G$ along its closed fiber it is the generic fiber of the canonical isomorphism with the formal completion of $G$.
\end{lemma}

\begin{proof}
We use generic fibers of formal schemes in the sense of Berkovich \cite[\S1]{Berkovich94}, write $\mathcal H(x)$ for the completed residue field of a point $x$, and $F^\circ$ and $\mathcal M(F)$ for the ring of integers and the Berkovich spectrum of a complete valued field $F$. Let $\pi$ be a uniformizer of $\mathcal O$, and write $X_n=X\otimes\mathcal O/\pi^n$ for an $\mathcal O$-scheme $X$. Fix $\mathcal L$ on $G$ as in the proof of \cref{lem:bc}, and replace it by $\mathcal L^{N+1}\otimes[-1]^*\mathcal L^N$ for large $N$, which changes neither $\widetilde G$ nor $z$; then the Proj $\widetilde P$ of \cite[Ch.~III, Prop.~3.3]{FaltingsChai}, separated over $B$, is a relatively complete model \cite[Ch.~III, Def.~3.1, Lemma~3.2]{FaltingsChai}. It carries an action $y\mapsto S_y$ of $Y$, which on $\widetilde P_L=\widetilde G_L$ is the translation by $z(y)$, and contains an open subscheme $U$ of finite type with $\widetilde P=\bigcup_yS_y(U)$ \cite[Ch.~III, 3.1(d), 3.1(1), 4.2]{FaltingsChai}. Mumford's construction gives a projective model $P$ of $A$ and étale surjective maps $\widetilde P_n\to P_n$ which make $P_n$ the fpqc quotient of $\widetilde P_n$ by $Y$ \cite[Ch.~III, 4.8, 4.12, Thm~7.1]{FaltingsChai}. The action is free on points with values in any nonempty scheme: a point fixed by $S_y$ with $y\ne0$ would lie in $S_{y_0}(\bar U_0)\cap S_{y_0+my}(\bar U_0)$ for some $y_0\in Y$ and every $m\in\Z$, where $\bar U_0$ is the closure of the closed fiber of $U$ in that of $\widetilde P$, against \cite[Ch.~III, 4.5]{FaltingsChai}. So $(y,x)\mapsto(x,S_yx)$ is an isomorphism from $\coprod_Y\widetilde P_n$ onto $\widetilde P_n\times_{P_n}\widetilde P_n$, for every $n$.

Let $W$ and $h\colon W\to A^{\mathrm{an}}$ be the generic fibers of the formal completions of $\widetilde P$ and $P$ and of the map between them; the second is $A^{\mathrm{an}}$, as $P$ is proper \cite[\S5, p.~553]{Berkovich94}. As generic fibers commute with fiber products \cite[\S1, p.~542]{Berkovich94}, the isomorphisms above give an isomorphism
\begin{equation}\label{eq:unif-torsor}
Y\times W\xrightarrow{\ \sim\ }W\times_{A^{\mathrm{an}}}W,\qquad(y,w)\longmapsto(w,S_yw),
\end{equation}
and $h$ is quasi-étale, as the map of completions is étale \cite[\S\S2--3, pp.~542--543]{Berkovich94}.

The space $W$ maps injectively to $\widetilde G_L^{\mathrm{an}}$, onto the points $x$ whose point $\operatorname{Spec}\mathcal H(x)\to\widetilde G_L$ extends to $\widetilde P$ over $\mathcal H(x)^\circ$; every point does, by the completeness condition, as in \cite[Ch.~III, \S8, p.~77]{FaltingsChai} with $\mathcal H(x)$ in place of $L$. Let $\operatorname{trop}(x)(\chi)=-\log\lvert\chi(x)\rvert$, for $\chi\in X^*$, computed in local trivializations over $\mathcal O$ of the $T$-torsor $\widetilde G\to B$. The generic fiber of the completion of $U$ is compact, with compact image $\Sigma$ under $\operatorname{trop}$, and the image of its translate by $z(y)$ is $\Sigma+b(y)$, with $b(y)=\operatorname{trop}(z(y))$. The form $(y,y')\mapsto b(y)(\phi_{\mathcal L}(y'))$, with $\phi_{\mathcal L}\colon Y\to X^*$ as in the proof of \cref{lem:bc}, has values in the discrete group $\log\lvert L^\times\rvert$ and is positive at $y=y'\ne0$ \cite[Ch.~II, Thm~6.2, p.~52]{FaltingsChai}, so it is positive definite and $b$ is injective with discrete image. So the translates are locally finite, and $z(Y)$ is closed and discrete. Moreover $W=\widetilde G_L^{\mathrm{an}}$ as analytic spaces: cover $U$ by finitely many affine opens $U_k$; the generic fiber of the completion of $S_y(U_k)$ maps isomorphically onto the affinoid domain of $(S_y(U_k)_L)^{\mathrm{an}}$ where the functions on $S_y(U_k)$ have absolute value at most~$1$; these domains form a locally finite covering of $\widetilde G_L^{\mathrm{an}}$ by compact analytic domains, hence a quasinet, and as $\widetilde P$ is separated the inverse isomorphisms agree on overlaps, so they glue to an inverse of $W\to\widetilde G_L^{\mathrm{an}}$ \cite[Prop.~1.3.2]{Berkovich93}.

Let $x\in A^{\mathrm{an}}$, $F=\mathcal H(x)$, and $\kappa$ the residue field of $F^\circ$. The point $x$ lies in the generic fiber of an affine open $\operatorname{Spf}D$ of the completion of $P$, and its character maps $D$ into $F^\circ$ \cite[\S1, p.~541]{Berkovich94}; this gives compatible points $c_n\in P_n(F^\circ/\pi^nF^\circ)$. As $F^\circ/\pi^nF^\circ$ is local with nil maximal ideal, $\operatorname{Spec}\kappa\to\operatorname{Spec}(F^\circ/\pi^nF^\circ)$ is a closed immersion with the same underlying space. The base change $\mathcal F$ of $\widetilde P_1\to P_1$ along the restriction of $c_1$ to $\operatorname{Spec}\kappa$ is a nonempty étale $\kappa$-scheme with $Y\times \mathcal F\cong \mathcal F\times_\kappa \mathcal F$. So $Y$ acts simply transitively on $\mathcal F(\kappa^s)$, for a separable closure $\kappa^s$ of $\kappa$, and for $e\in \mathcal F(\kappa^s)$ the Galois group acts by $\sigma(e)=S_{\xi(\sigma)}e$, with $\xi$ a continuous homomorphism to the discrete torsion-free group $Y$; so $\xi=0$, and $e$ is a $\kappa$-point of $\mathcal F$. By \cite[Cor.~18.1.3]{EGAIV4} each $c_n$ has a unique lift to $\widetilde P_n$ through $e$, and these lifts are compatible. They define a homomorphism $C\to F^\circ$ over $D\to F^\circ$, for an affine open $\operatorname{Spf}C$ of the completion of $\widetilde P$, hence a point $w\in W$ with $h(w)=x$ and an isometric embedding of $\mathcal H(w)$ into $F$ that is the identity on $\mathcal H(x)=F$; so $\mathcal H(w)=\mathcal H(x)$. Base change of~\eqref{eq:unif-torsor} to $F$ and pullback along the $F$-point defined by $w$ identify the fiber of $h$ at $x$ with $Y\times\mathcal M(F)$, the copy of $y$ mapping to $S_yw$. As this fiber is homeomorphic to $h^{-1}(x)$ \cite[\S1.4, p.~30]{Berkovich93}, $h^{-1}(x)=\{S_yw\}_{y\in Y}$, and $\mathcal H(S_yw)=\mathcal H(x)$ for every $y$.

As $W=\widetilde G_L^{\mathrm{an}}$ and $A^{\mathrm{an}}$ are analytifications, they have no boundary \cite[Prop.~2.6.1]{Berkovich93}; so neither has $h$ \cite[1.3.21(3)]{Ducros18}, and the quasi-étale map $h$ is étale \cite[Lemma~5.4.11 and Rem.~5.4.9]{Ducros18}. An étale map is a local isomorphism at every point $w$ with $\mathcal H(w)=\mathcal H(h(w))$, by \cite[Thm~3.4.1]{Berkovich93}, as in the proof of \cite[Lemma~3.7.7]{Berkovich93}. Hence $\widetilde G_L^{\mathrm{an}}\to A^{\mathrm{an}}$ is surjective, a local isomorphism, and its fibers are the cosets of $z(Y)$. On the generic fiber of the completion of $\widetilde G$ it is that of the canonical isomorphism \cite[Ch.~III, 4.9(1)]{FaltingsChai}, a homomorphism; as $\widetilde G_L^{\mathrm{an}}$ is connected and normal, it is a homomorphism.
\end{proof}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.3 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result. The system also searched the literature and checked the citations against reliable sources. The author read the paper and takes full responsibility for all of the paper's contents.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}